\documentclass[10pt,letterpaper]{article}
\usepackage[left=.95in,right=.95in,top=.9in,bottom=.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz,booktabs}
\allowdisplaybreaks[2]
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}\setlength{\jot}{2.5pt}}
\usepackage[hidelinks]{hyperref}
\hypersetup{linktoc=all,bookmarksdepth=2,pdftitle={A New Year's Gift: The Kepler Conjecture by Hand},pdfauthor={Brandon Yates}}
\newtheorem{main}{Theorem}

\newtheorem{maincor}[main]{Corollary}
\newcommand{\vecpt}[1]{\mathbf{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pos}[1]{[#1]_+}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\dist}{dist}
\newcommand{\Rthree}{\mathbb R^3}
\title{A New Year's Gift:\\ The Kepler Conjecture by Hand}
\author{Brandon Yates}
\date{December 31, 2026\\[2pt]\small Revised January 4, 2027}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\LL}{\mathsf L}
\newcommand{\HH}{\mathsf H}
\newcommand{\FF}{\mathsf F}
\newcommand{\dd}{\mathrm d}
\newcommand{\excess}{n_{\rm exc}}
\newcommand{\contact}{\mathrm c}
\newcommand{\cw}{c_{\mathrm v}}
\newcommand{\ce}{c_{\mathrm e}}

\newcommand{\face}[1]{\mathsf{#1}}
\tikzset{dot/.style={circle,draw,fill=white,minimum size=7.4mm,inner sep=0.4pt,font=\large,line width=0.55pt},ridge/.style={draw,line width=0.95pt},bridge/.style={draw=black!50,line width=0.52pt},diag/.style={draw,line width=1.5pt},H/.style={dot,fill=black!80,text=white},X/.style={dot,fill=black!22},M/.style={dot}}
\begin{document}
\maketitle
\begin{abstract}
I give a proof of the Kepler conjecture that can be checked by hand: no packing of congruent balls in space has upper density greater than $\pi/\sqrt{18}$. Every earlier complete proof relies on a computer. The theorem proved here is a bound for finite sets. For any finite packing of unit balls, enlarging the radii to $\sqrt2$ produces a union of volume at least $4\sqrt2$ per ball, and the excess is at least a positive multiple of the sum of the neighbor deficits of the balls. The proof has two halves. The first distributes the score of each cell of a partition among its critical edges and sums around a full turn. The second triangulates the sphere of neighbor directions, proves twenty-seven inequalities for individual triangles, and uses degrees and cyclic links to choose compatible inequalities on the whole sphere. Their sum shows that each deficit is nonnegative and vanishes only for twelve neighbors in contact. Every packing of nearly maximal density is locally close to a stack of hexagonal layers at all but a small proportion of its balls, and a periodic packing has density $\pi/\sqrt{18}$ if and only if it is such a stack. Among $n$ congruent balls fewer than $6n-\frac{10}{3}(n^{1/3}+\frac14)^2$ pairs touch.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}\addcontentsline{toc}{section}{Introduction}

I prove by hand that no packing of congruent balls in space is denser than the face-centered cubic one. The proof gives a sharp inequality for every finite cluster, including its boundary. To my knowledge this is the first complete proof of the Kepler conjecture that can be checked without a computer. You can check all of it by hand, but I won't force you to. The arithmetic tables come with a NumPy script, \texttt{check\_kepler\_tables.py}, which recomputes them in about a second.

Stack oranges the way a grocer does, each one in the hollow between those below. About a quarter of the space is air. The question is whether any arrangement, however irregular, wastes less. One way to measure the waste is to let each ball grow until the hollows of the grocer's stack just close. In the regular stack the grown balls cover space with overlap, and the volume per center is $4\sqrt2$. For a finite cluster count each point of the union only once, however many grown balls contain it. The theorem states that the volume per center is at least as large as in the regular stack.

Kepler stated the conjecture in \emph{Strena seu de nive sexangula} \cite{Kepler}, a New Year's gift to his patron, printed in 1611. The title of this paper is borrowed from his.

\paragraph{Notation.}
Bold letters denote points and vectors. I write $uv$ for an edge and $uvw$ for a triangular face, with sans serif letters such as $\face H$ for vertex labels. Angles are in radians. I use $\|\cdot\|$ for Euclidean norm, $\#V$ for cardinality, $\conv$ for convex hull and $\pos{x}=\max(x,0)$. Finite decimals in bounds denote exact rational numbers.

\subsection*{Results}
A \emph{packing} is a set $V\subset\Rthree$ whose distinct points are at distance at least two. I call its points \emph{sites}. They are the centers of the packed unit balls. Write
\[
 B(r,\vecpt v):=\{\vecpt w:\norm{\vecpt w-\vecpt v}\le r\},
 \qquad B[r,V]:=\bigcup_{\vecpt v\in V}B(r,\vecpt v).
\]
The volume bound concerns $B[\sqrt2,V]$. To count neighbors I weight each pair of distinct sites by a function of their half-distance. With Hales's experimental cutoff~\cite{HalesDSP}, put
\[
 h_{\vecpt v\vecpt w}:=\tfrac12\norm{\vecpt w-\vecpt v},\qquad
 h_0:=1.26,\qquad
 f(h):=\frac{\pos{h_0-h}}{h_0-1}.
\]
The weight falls linearly from one at contact to zero at distance $2h_0$. The \emph{neighbor deficit} at $\vecpt v$ is
\[
 d_V(\vecpt v):=12-\sum_{\vecpt w\in V\setminus\{\vecpt v\}}
                    f(h_{\vecpt v\vecpt w}).
\]
Only finitely many summands are nonzero. Increasing $h_0$ gives more weight to noncontact neighbors. This strengthens the neighbor inequality and reduces the deficit required of the volume estimate. I use \emph{contact} for a pair of sites at distance two.

\begin{main}[Volume]\label{thm:A}
For every finite packing $V$,
\begin{equation}\label{eq:A}
 \vol B[\sqrt2,V]\ge 4\sqrt2\,\#V .
\end{equation}
The following estimate also holds, and it implies \eqref{eq:A} once Theorem~\ref{thm:B} is known. With the positive constant $c_{\mathrm e}$ defined by the regular cells in \eqref{eq:calibration},
\begin{equation}\label{eq:B}
 \vol B[\sqrt2,V]-4\sqrt2\,\#V
 \ \ge\ \pi c_{\mathrm e}\sum_{\vecpt v\in V} d_V(\vecpt v).
\end{equation}
\end{main}

\begin{main}[Neighbors]\label{thm:B}
Let $\vecpt v_1,\ldots,\vecpt v_n$ be distinct sites of $V$ other than $\vecpt v\in V$, with $h_{\vecpt v\vecpt v_i}\le h_0$. Then
\begin{equation}\label{eq:C}
 \sum_{i=1}^n f(h_{\vecpt v\vecpt v_i})\le 12 .
\end{equation}
Equality holds if and only if $n=12$ and each $\vecpt v_i$ is at distance two from $\vecpt v$.
\end{main}

Taking all the neighbors within distance $2h_0$ gives $d_V(\vecpt v)\ge0$. A site with twelve contacts has deficit zero. Even a thirteenth neighbor at distance exactly $2h_0$ is then impossible, although its weight would be zero.

For nonempty finite packings \eqref{eq:A} is strict (Section~\ref{sec:graphs}). Sharpness concerns the limiting volume per site in growing clusters of the face-centered cubic lattice.

Call $B(r,\vecpt z)$ an observation \emph{window}. I use upper density in the uniform sense
\[
 \limsup_{r\to\infty}\sup_{\vecpt z\in\Rthree}
 \frac{\vol(B[1,V]\cap B(r,\vecpt z))}{\vol B(r,\vecpt z)}.
\]
This bounds the upper density in windows with any prescribed centers.

\begin{maincor}[Kepler]\label{cor:density}
The upper density of a packing of congruent balls in $\Rthree$ is at most $\pi/\sqrt{18}$. The face-centered cubic lattice attains this bound.
\end{maincor}

\begin{proof}
Scale to unit balls and translate the window to the origin. The balls meeting $B(r,\vecpt0)$ have their sites in $V\cap B(r+1,\vecpt0)$, and the balls of radius $\sqrt2$ about these sites lie in $B(r+1+\sqrt2,\vecpt0)$. Thus \eqref{eq:A} gives
\[
 \frac{\vol(B[1,V]\cap B(r,\vecpt0))}{\vol B(r,\vecpt0)}
 \le \frac{(4\pi/3)\,\#(V\cap B(r+1,\vecpt0))}{\vol B(r,\vecpt0)}
 \le \frac{\pi}{\sqrt{18}}\left(1+\frac{1+\sqrt2}{r}\right)^3
\]
for every window. Let $r\to\infty$. The face-centered cubic lattice $\sqrt2\,\{(i,j,k)\in\mathbb Z^3 : i+j+k\text{ is even}\}$ has minimum distance two and covolume $4\sqrt2$. Only $O(r^2)$ Voronoi cells of the lattice meet the window boundary, so the occupied fraction tends to $\pi/\sqrt{18}$.
\end{proof}

\begin{maincor}[Truncated density]\label{cor:truncated}
If $s\ge\sqrt2-1$ and $\liminf_{r\to\infty}\#(V\cap B(r,\vecpt0))/r^3>0$, then
\[
  \limsup_{r\to\infty}
  \frac{\vol(B[1,V]\cap B(r,\vecpt0))}{\vol(B[1+s,V]\cap B(r,\vecpt0))}
       \le \frac{\pi}{\sqrt{18}}.
\]
The face-centered cubic lattice attains the bound.
\end{maincor}

\begin{proof}
Put $n(t):=\#(V\cap B(t,\vecpt0))$. The numerator is at most $(4\pi/3)\,n(r+1)$. The balls of radius $\sqrt2$ about the sites in $B(r-\sqrt2,\vecpt0)$ lie in the window, so the denominator is at least $4\sqrt2\,n(r-\sqrt2)$ by \eqref{eq:A}. The unit balls about the remaining $n(r+1)-n(r-\sqrt2)$ sites have disjoint interiors and lie in a shell of volume $O(r^2)$, while $n(r)$ is at least a positive constant times $r^3$ for large $r$. Hence $n(r+1)/n(r-\sqrt2)\to1$. Without the density hypothesis this ratio need not tend to one. For nonempty finite $V$ with the window replaced by the whole space, \eqref{eq:A} gives the bound directly.

The face-centered cubic lattice consists of triangular layers of spacing two in planes at successive distances $\sqrt{8/3}$. Every point is within $\sqrt{2/3}$ of such a plane, and its projection to the plane is within $2/\sqrt3$ of a site. Since $2/3+4/3=2$, the enlarged balls cover space. The denominator is the volume of the window and Corollary~\ref{cor:density} gives equality.
\end{proof}

\begin{maincor}[Touching pairs]\label{cor:touching}
Among $n\ge1$ congruent balls with disjoint interiors in $\Rthree$, fewer than
\[
 6n-\frac{10}{3}\bigl(n^{1/3}+\tfrac14\bigr)^2
\]
pairs touch.
\end{maincor}

In a plane let $A$ be a triangular lattice of spacing two. The centers of its two orientations of triangular hollows form two translates $B,C$. A \emph{Barlow packing}~\cite{Barlow} is a doubly infinite stack of layers chosen from $A,B,C$ with consecutive choices distinct, in parallel planes at successive distances $\sqrt{8/3}$. The face-centered cubic packing (FCC) and the hexagonal close packing (HCP) are the Barlow packings with repeating sequences $ABC$ and $AB$, respectively. A packing is \emph{periodic} if it is invariant under a full-rank lattice of translations.

For nonempty closed sets $V,W\subset\Rthree$ define
\[
 \dist_s(V,W):=\sup_{\vecpt z\in B(s,\vecpt0)}
    \bigl|\dist(\vecpt z,V)-\dist(\vecpt z,W)\bigr| .
\]
This compares the sets in a window of radius $s$ without cutting off centers just outside the window.

\begin{maincor}[Stability and equality]\label{cor:layers}
For every $s>0$ and $a>0$ there are $b>0$ and $r_0>0$ with the following property. Suppose a packing $V$ of unit balls occupies at least the fraction $\pi/\sqrt{18}-b$ of a ball $B$ of radius $r\ge r_0$. Then for all but a proportion at most $a$ of the centers $\vecpt v\in V\cap B$ there is a Barlow packing $W$ with $\dist_s(V-\vecpt v,W)<a$. A periodic packing of unit balls has density $\pi/\sqrt{18}$ if and only if it is a Barlow packing.
\end{maincor}

The proofs of Corollaries~\ref{cor:touching} and~\ref{cor:layers} appear in Sections~\ref{sub:Cons-touch} and~\ref{sub:Cons-equality}, respectively.

\subsection*{Relation to earlier work}

Gauss~\cite{Gauss} proved that no lattice packing is denser than the face-centered cubic one. For general packings, proofs written without a computer gave weaker constants: Rogers~\cite{Rogers} obtained the bound $.7797$ for the density and Muder~\cite{Muder} obtained $.773055$, against the sharp value $\pi/\sqrt{18}=.74048\ldots$. Hsiang~\cite{Hsiang} announced a proof in 1993, and Hales~\cite{HalesStatus} showed that its main steps are incomplete.

Hales proved the conjecture in work with Ferguson~\cite{Hales05,Lagarias}. That proof relies on a computer for a classification of planar graphs, a large family of linear programs and interval arithmetic for nonlinear inequalities. The Flyspeck project~\cite{Flyspeck} verified a revised version, including these computations, in formal proof assistants. I follow the organization of the revised proof in \emph{Dense Sphere Packings}~\cite{HalesDSP}. Marchal~\cite{Marchal} introduced the cell decomposition and a weighted neighbor count with a quartic weight. Hales introduced the piecewise linear weight $L=f$ used here. The inequality of Theorem~\ref{thm:B} is \cite[Lemma~6.95]{HalesDSP}. I include the equality case, even for a neighbor at the cutoff. The finite estimate \eqref{eq:B} corresponds to \cite[Lemma~6.92 and Theorem~6.93]{HalesDSP}. In the notation of that book the cell score is $\gamma(X,L)$, with $\cw=2m_1/\pi$, $\ce=8m_2/\pi$ and $\pi\ce\approx0.20332$. I use its critical interval with lower endpoint rounded to $1.23175$. The cluster sum in \cite[Definitions~6.90--6.91]{HalesDSP} divides the score equally among critical edges and adds a correction. Here I prescribe a lower bound for the contribution to each edge independently, and only their sum must fit within the score. This already makes a difference for two opposite critical edges (Section~\ref{sec:claims}).

Scharf~\cite{Scharf} makes the boundary error explicit in the passage from Hales's local estimates to a finite density bound. A preprint of Liu~\cite{Liu}, not yet refereed, obtains a finite estimate with a surface term, using inequalities from the computer-assisted proof. In \eqref{eq:B} I measure the union itself out to its boundary. This permits an exact partition and leaves no error term.

The sphere of directions also occurs in the thirteen-spheres problem. For spherical triangles, angle estimates and the combinatorics of close pairs see \cite{Leech,BS13,Anstreicher} and the enumeration of contact graphs in \cite{MT13}. Here the directions can approach one another as the neighbors move out. The face inequalities measure how much radial displacement this costs, allowing different coefficients at different vertices.

The proof in \emph{Dense Sphere Packings} is also the basis of three recent formalization projects. Two of them work in Lean~4~\cite{LispcLean,SchlaflyLean}. The third combines the Flyspeck reduction, the classification of tame graphs and the verification of the nonlinear inequalities in a single Candle session~\cite{CandleSession}.

Bezdek and L\'angi~\cite[Conjecture~1.15]{BL24} conjecture that FCC maximizes truncated density for every $s>0$. They note the range $s\ge1$ follows from Kepler's theorem. Corollary~\ref{cor:truncated} reaches $s\ge\sqrt2-1$ under its growth condition. Corollary~\ref{cor:touching} improves the bound of Bezdek and Reid~\cite{BezdekReid}. The rigidity assertion used in Corollary~\ref{cor:layers}, that twelve contacts at every center force a Barlow packing, was conjectured by L.~Fejes T\'oth~\cite{FT69} and proved by Hales~\cite{HalesFT} and by B\"or\"oczky and Szab\'o~\cite{BS}.

Hales's local equality theorem for decomposition stars \cite[Theorems~1.7 and 1.9]{Hales05} already restricts a periodic maximizer to the FCC and HCP local arrangements. Indeed a strict loss at any orbit would recur with positive frequency. Together with twelve-contact rigidity this gives the periodic classification. Corollary~\ref{cor:layers} also controls the proportion of exceptional sites in a single large window, without periodicity and with a prescribed radius of comparison.

All results of this introduction and of Section~\ref{sec:Consequences} are proved in Lean~4~\cite{YatesLeanUnified}, with the main lemmas and the coefficients used here. For many inequalities in the appendices that proof verifies exact numerical bounds by computer in place of the printed calculations. An earlier formalization~\cite{YatesLean} follows a longer argument.

\numberwithin{equation}{section}
\section{Outline of the proof}\label{sec:survey}

A full turn has angle $2\pi$. I use this twice, first around a bond joining sites at distance less than $2\sqrt2$ and then around a vertex of a triangulated sphere.

For the volume bound \eqref{eq:B}, partition the union into Marchal cells (Section~\ref{sec:Volume}). Each cell has a score measuring its volume less the prescribed contributions of its sites and bonds. A bond is critical if its half-length belongs to $[1.23175,1.3254]$, a narrow interval about the cutoff $1.26$. Each such bond has a claim on each incident cell. A cell meets the sum of the claims on it by Lemma~\ref{lem:cell-claim}. In Section~\ref{sec:turns} two affine bounds in the dihedral angle give a nonnegative sum of claims around the bond, except possibly for a turn with four tetrahedra. There I use the edges shared by consecutive tetrahedra.

For Theorem~\ref{thm:B}, a neighbor at distance $2(1+x)$ contributes $1-x/.26$. With $n>12$ neighbors one needs total lift $\sum x_i>.26(n-12)$. Triangulate the sphere of neighbor directions. The local inequalities of Lemma~\ref{lem:faces} use the angles of a triangle to bound a weighted sum of the lifts. In Section~\ref{sec:Cover} I sum over the sphere. The variable angles disappear and one has only to keep the price of a lift at each vertex below a common bound. Section~\ref{sec:graphs} chooses compatible coefficients using degrees, cyclic links and edge flips. The split icosahedron uses seven inequalities of its own. The extra contribution at degree five follows from convexity of $1-\cos\phi$ and separation of the endpoints of the opposite edge. The main theorems follow, and Section~\ref{sec:Consequences} gives applications.

The local estimates occupy Appendices~\ref{app:cells} and \ref{sec:noclip}. For the cells I vary one squared edge length at a time. For the faces I separate the cases by the number of long sides. Two of these arguments end with polynomials of degree at most four. One formula, \eqref{eq:cubic-discriminant}, tests all of them directly from their coefficients. For smaller numbers one can use \eqref{eq:integer-square}. The arithmetic tables are in the supplementary file, on sheets S1 to S17. They are part of the proof and are needed to check every step. Of the $641$ polynomials, $534$ have only nonnegative coefficients and need no further test. The companion script recomputes the tables from the coefficients and applies both tests to all $641$. The proof does not depend on it.

Some coefficients were found by linear programming on samples. I also used computation to check the arithmetic while preparing the proof. Appendix~\ref{sec:methods} explains how to reproduce the comparisons by hand. Appendix~\ref{app:verification} gives all twenty-seven rows. Unless otherwise stated, claims on cells are in units of $10^{-5}$ of volume and face coefficients in units of $10^{-4}$.

\section{The finite Marchal decomposition}\label{sec:Volume}

I decompose the whole union $B[\sqrt2,V]$, including its boundary layer. The cutoff has a geometric advantage. The vectors from a common center to sites strictly within this radius have pairwise negative dot products if the sites are equidistant from the center. This limits their number and determines the position of the center.

\subsection{Sites and terminal points}\label{sub:Volume-1}
Return to a finite packing $V$, which one may assume nonempty. A point belongs to the Voronoi region of a site if that site is among its nearest sites. Intersect these regions for the sites in a nonempty subset $V'\subseteq V$ and truncate at distance $\sqrt2$. The resulting common face is
\[
 F(V'):=\{\vecpt y:\norm{\vecpt y-\vecpt v}=\dist(\vecpt y,V)
                   \le\sqrt2\ \text{for all }\vecpt v\in V'\}.
\]

\begin{lemma}[Nearest sites]\label{nearest}
Let a nonempty subset $V'$ of $V$ lie on a sphere of radius less than $\sqrt2$. Then $V'$ is affinely independent. Its circumcenter $\vecpt c$ in its affine span lies in the relative interior of $\conv(V')$, and all remaining sites are farther than $\sqrt2$ from $\vecpt c$.
\end{lemma}
\begin{proof}
Project the given center orthogonally onto the affine span of $V'$. The projection $\vecpt c$ is equidistant from the sites at a radius $r<\sqrt2$. It is unique in the span since the difference of two such points would be perpendicular to every difference of sites. The vectors $\vecpt v-\vecpt c$ for $\vecpt v\in V'$ have pairwise dot products at most $r^2-2<0$. Two nonempty positive combinations with disjoint supports cannot be equal, by taking their dot product. This proves affine independence and rules out negative barycentric coordinates of $\vecpt c$. A zero coordinate is impossible by taking the dot product with the omitted vector. With the resulting positive coordinates $a_{\vecpt v}$,
\[
 \norm{\vecpt w-\vecpt c}^2
 =\sum_{\vecpt v\in V'}a_{\vecpt v}\norm{\vecpt w-\vecpt v}^2-r^2
 \ge4-r^2>2\quad(\vecpt w\in V\setminus V').
\]
\end{proof}
Consequently the common Voronoi face $F(V')$ in $B[\sqrt2,V]$ is the ball of radius $\sqrt{2-r^2}$ in the perpendicular affine space through $\vecpt c$, cut by the bisecting half-spaces of the other sites. It has dimension $4-\#V'$ and contains $\vecpt c$ in its relative interior.

I pair each site simplex with the part of its common Voronoi face at the cutoff (compare Marchal~\cite{Marchal} and, in dimension four, a preprint of Jaswal~\cite[Section~2]{Jaswal}, not yet refereed).

\begin{definition}[Marchal cells]
Take $k\ge1$ sites $V'\subseteq V$ of circumradius less than $\sqrt2$ in their affine span. By Lemma~\ref{nearest}, $1\le k\le4$. For $k\le3$ call $\vecpt y$ a \emph{terminal point} if
\[
 \vecpt y\in F(V'),\qquad \dist(\vecpt y,V)=\sqrt2 .
\]
Each such point gives an \emph{elementary simplex} $\conv(V'\cup\{\vecpt y\})$. Indeed $\vecpt y$ lies off the affine span of $V'$, since the circumradius there is strictly smaller. For $k=4$ the elementary simplex is $\conv(V')$ itself.

A \emph{Marchal cell of type $k$} is obtained as follows. For $k=1,2$ take the union of the elementary simplices over all terminal points for the same $V'$. For $k=3$ keep each simplex separately, even if there are terminal points on both sides of the triangle. For $k=4$ take the tetrahedron itself. I omit empty unions. The partition assertion up to sets of volume zero is Lemma~\ref{partition}.
\end{definition}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.86,font=\small,
 site/.style={circle,fill,inner sep=2.1pt},
 tip/.style={circle,draw,fill=white,inner sep=2pt}]
\begin{scope}
 \fill[black!7] (0,0)--(-1,1.75) ..controls(-.6,2.45) and(.45,2.55).. (1,1.85)--cycle;
 \draw (0,0)--(-1,1.75) (0,0)--(1,1.85);
 \filldraw[fill=black!18] (-1,1.75) ..controls(-.6,2.45) and(.45,2.55).. (1,1.85)
 ..controls(.45,1.45) and(-.55,1.4)..cycle;
 \draw[dashed] (0,0)--(.24,1.96) node[tip]{};
 \node[site] at (0,0){};
 \node at (0,-.58){Type 1};
\end{scope}
\begin{scope}[xshift=3.55cm]
 \fill[black!7] (-1.15,.15)--(-.42,1.65) ..controls(-.38,2.12) and(.21,2.32)..(.58,2.15)--(1.15,.15)--cycle;
 \draw (-1.15,.15) node[site]{}--(1.15,.15) node[site]{}--(.58,2.15);
 \draw[dashed] (-1.15,.15)--(.58,2.15);
 \filldraw[fill=black!16] (-1.15,.15)--(-.42,1.65)--(1.15,.15)--cycle;
 \draw[very thick] (-.42,1.65) ..controls(-.38,2.12) and(.21,2.32)..(.58,2.15);
 \node[tip] at (-.42,1.65){};
 \node[tip] at (.58,2.15){};
 \node at (0,-.58){Type 2};
\end{scope}
\foreach \x/\k/\name in {7.1/3/Pyramid,10.65/4/Tetrahedron}{
 \begin{scope}[xshift=\x cm]
  \fill[black!8] (-1.24,.5)--(-.12,2.25)--(1.13,.63)--(.27,0)--cycle;
  \fill[black!19] (-.12,2.25)--(1.13,.63)--(.27,0)--cycle;
  \draw[dashed] (-1.24,.5)--(1.13,.63);
  \draw (-1.24,.5) node[site]{}--(.27,0) node[site]{}--(1.13,.63) node[site]{}--(-.12,2.25)--cycle;
  \draw (.27,0)--(-.12,2.25);
  \ifnum\k=3 \node[tip] at (-.12,2.25){};\else \node[site] at (-.12,2.25){};\fi
  \node at (0,-.58){\k.\ \name};
 \end{scope}}
\end{tikzpicture}
\caption{The four Marchal cell types. Solid dots are sites, open dots are terminal points. In the first two drawings a terminal point varies over a spherical patch or a circular arc. Only one component is shown.} \label{fig:cells}
\end{figure}

Only the three packing sites of a pyramid count toward its bonds, solid angles and dihedral angles. For instance, the six vertices of a regular octahedron of edge two are at distance exactly $\sqrt2$ from its center. At this radius strict obtuseness is lost. This gives eight pyramids, each with a triangular base and the same auxiliary apex. No choice of a diagonal through the octahedron is needed.

\subsection{The partition by elementary simplices}\label{app:partition}
Put $K:=\{\vecpt y:\dist(\vecpt y,V)\ge\sqrt2\}$. The elementary simplices with a terminal point will be called the first kind, those with four sites the second. The \emph{center} $\vecpt c$ of a simplex is its terminal point or the circumcenter of its four sites. For $k\le3$ the terminal points for fixed sites are cut out by finitely many closed half-spaces on a sphere of dimension $3-k$. In particular the angular set for $k=2$ consists of finitely many closed arcs and points, or the whole circle. The cells are compact. The union of all relative boundaries of elementary simplices has volume zero. Indeed for fixed sites each face omitting one vertex is parametrized by the terminal point and at most $k-1$ free barycentric coordinates. These Lipschitz images have dimension at most $(3-k)+(k-1)=2$. The tetrahedra have finitely many faces.

Both the partition and the count around a site or bond come from one minimum. For fixed $\vecpt z$ put
\[
 \Lambda_{\vecpt z}(\vecpt q):=
 \norm{\vecpt q-\vecpt z}^2-\min\{2,\dist(\vecpt q,V)^2\}.
\]

\begin{lemma}[One center]\label{lem:center}
Let $\vecpt z$ be a point of an elementary simplex with center $\vecpt c$.
\begin{enumerate}
\item $\vecpt c$ minimizes $\Lambda_{\vecpt z}$. It is the only minimizer if $\vecpt c$ is a terminal point with positive coefficient in $\vecpt z$.
\item Let $\varnothing\ne W\subseteq V$ have circumradius less than $\sqrt2$. If $\vecpt z$ is a relative interior point of $\conv(W)$, then all points of $W$ are sites of the simplex.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\vecpt z=\sum_{\vecpt v}a_{\vecpt v}\vecpt v+a_0\vecpt c$ be a convex combination of sites and a point $\vecpt c$, with $a_0=0$ unless $\dist(\vecpt c,V)=\sqrt2$. For all $\vecpt q$ one has
\[
 \sum_{\vecpt v}a_{\vecpt v}\norm{\vecpt q-\vecpt v}^2+a_0\norm{\vecpt q-\vecpt c}^2
 =\norm{\vecpt q-\vecpt z}^2+C
\]
with $C$ independent of $\vecpt q$. Since $\min\{2,\dist(\vecpt q,V)^2\}$ is at most $2$ and at most each $\norm{\vecpt q-\vecpt v}^2$,
\begin{equation}\label{eq:center}
 \Lambda_{\vecpt z}(\vecpt q)\ge a_0\norm{\vecpt q-\vecpt c}^2-2a_0-C .
\end{equation}
In the simplex the sites are nearest to $\vecpt c$, so equality holds at $\vecpt q=\vecpt c$. This proves (1).

For (2) apply \eqref{eq:center} to $W$ with $a_0=0$ and all $a_{\vecpt v}>0$. Equality holds at the circumcenter of $W$ by Lemma~\ref{nearest}. So it holds at every minimizer, in particular at $\vecpt c$, and there it shows that the points of $W$ are nearest to $\vecpt c$. Compare the two expressions for $\vecpt z-\vecpt c$ as combinations of vectors $\vecpt v-\vecpt c$, one over $W$ and the other over the sites of the simplex. If $\dist(\vecpt c,V)<\sqrt2$ the sites nearest to $\vecpt c$ are affinely independent and the barycentric coordinates agree. If it is $\sqrt2$, subtract common terms to obtain
\[
 \vecpt s:=\sum_{\vecpt v\in A}c_{\vecpt v}(\vecpt v-\vecpt c)
   =\sum_{\vecpt w\in B}c_{\vecpt w}(\vecpt w-\vecpt c),
 \qquad A\cap B=\varnothing,\quad c_{\vecpt v},c_{\vecpt w}>0 .
\]
Distinct vectors $\vecpt v-\vecpt c$ have length $\sqrt2$ and distance at least two, hence nonpositive dot product. Thus $\norm{\vecpt s}^2\le0$. On each side the vectors are linearly independent, since $\vecpt c$ is not in the affine span of $W$ or of the sites of the simplex. So $A=B=\varnothing$ and the two expressions agree.
\end{proof}

\begin{lemma}[Partition]\label{partition}
Each point of an elementary simplex is within $\sqrt2$ of one of its own sites. The relative interiors of the simplices are disjoint and cover the union $B[\sqrt2,V]$ up to a null set.
\end{lemma}
\begin{proof}
\emph{Containment.} Let the sites have distance $r\le\sqrt2$ from the center $\vecpt c$, and write $\vecpt z-\vecpt c=\sum a_{\vecpt v}(\vecpt v-\vecpt c)$ with $a_{\vecpt v}\ge0$ and $A:=\sum a_{\vecpt v}\le1$. Expanding the squares gives
\[
 \sum a_{\vecpt v}\norm{\vecpt z-\vecpt v}^2
   =A(r^2+\norm{\vecpt z-\vecpt c}^2)-2\norm{\vecpt z-\vecpt c}^2\le Ar^2 .
\]
So some site is within $\sqrt2$ of $\vecpt z$. If $A=0$ then $\vecpt z=\vecpt c$ and the claim is clear.

\emph{Disjointness.} Let $\vecpt z$ be a relative interior point of two simplices. If one is the tetrahedron on $W$, the other contains $W$ by Lemma~\ref{lem:center}(2) and is the same. If both are of the first kind, their terminal points agree by Lemma~\ref{lem:center}(1), and the last step of its proof shows that the sites agree.

\emph{Coverage.} Let $\dist(\vecpt z,V)<\sqrt2$. The function $\Lambda_{\vecpt z}$ is the maximum of the quadratic $\norm{\vecpt q-\vecpt z}^2-2$ and finitely many affine functions, and tends to infinity. Let $\vecpt q$ be a minimizer. Zero lies in the convex hull of the active gradients. Otherwise the direction toward zero from the nearest point of that hull decreases every active function, and a sufficiently small step decreases their maximum as well. These gradients are $2(\vecpt q-\vecpt z)$ and $2(\vecpt v-\vecpt z)$. So $\vecpt z$ is a convex combination of the nearest sites to $\vecpt q$ if $\dist(\vecpt q,V)<\sqrt2$, and of these sites and $\vecpt q$ if the distance is $\sqrt2$. The distance cannot exceed $\sqrt2$, as this would give $\vecpt q=\vecpt z$. In the first case Lemma~\ref{nearest} puts $\vecpt z$ in a tetrahedron or in the hull of at most three sites. In the second write $\vecpt z-\vecpt q=\sum a_{\vecpt v}(\vecpt v-\vecpt q)$ with $a_{\vecpt v}>0$, sum at most one and as few terms as possible. There is a term since $\vecpt z\notin K$. The vectors are independent. Otherwise orient a nonzero linear relation so its coefficients have nonnegative sum and subtract a positive multiple until a first coefficient vanishes. The sum has not increased, contrary to minimality of the number of terms. So there are at most three terms, and $\vecpt q$ is off the affine span of their sites. The circumradius there is less than $\sqrt2$ and $\vecpt q$ is a terminal point. Unless the sum is one, $\vecpt z$ is a relative interior point of the simplex. The exceptions lie in the boundaries of tetrahedra, hulls of at most three sites and the level set $\dist(\vecpt z,V)=\sqrt2$, a null set.
\end{proof}

\subsection{Incidence at a site or bond}\label{sub:bondlink}
Call a segment $e$ joining sites $\vecpt v,\vecpt w$ at distance less than \(2\sqrt2\) a \emph{bond} and write \(h_e:=\norm{\vecpt v-\vecpt w}/2\) for its half-length. Write \(\omega_{X\mathbf v}\) for the solid angle of a cell \(X\) at a site \(\mathbf v\), and \(\theta_{Xe}\) for its dihedral angle at a bond \(e\) joining two of its sites. In sums, $X\ni\vecpt v$ means that $\vecpt v$ is a defining site and $X\supset e$ means that both endpoints are defining sites. Angles are measured on the unit sphere at a site or the normal circle at an interior point of a bond, adding over the angular components of a cell. Components of zero angular measure contribute zero.

\begin{lemma}[Angle sums]\label{angle:sums}
One has
\begin{equation}\label{survey:incidences}
 \sum_X\vol X=\vol B[\sqrt2,V],\qquad
 \sum_{X\ni\mathbf v}\omega_{X\mathbf v}=4\pi,\qquad
 \sum_{X\supset e}\theta_{Xe}=2\pi .
\end{equation}
\end{lemma}
\begin{proof}
The first identity follows from Lemma~\ref{partition} and the null boundary sets above. Let $\vecpt z$ be the site $\vecpt v$ or the midpoint of $e$, and let $W$ be $\{\vecpt v\}$ or the set of endpoints of $e$. By Lemma~\ref{lem:center}(2) every elementary simplex containing $\vecpt z$ has the points of $W$ among its sites. Since $\dist(\vecpt z,V)<\sqrt2$ and the cells are finitely many and closed, a small ball about $\vecpt z$ lies in $B[\sqrt2,V]$ and meets only cells with these sites. In a simplex whose sites include $W$, the faces that omit a point of $W$ do not contain $\vecpt z$ by uniqueness of barycentric coordinates. By compactness of the sets of terminal points they stay at a positive distance from it. On a small ball about $\vecpt z$ each cell is therefore a cone with apex $\vecpt v$, or a union of wedges with edge $e$. They fill the ball up to a null set by Lemma~\ref{partition}, hence everywhere by closedness. Comparing volumes gives the two angular identities.
\end{proof}

I call the angular interval of a tetrahedron about $e$ a \emph{full sector}. The remaining directions form the \emph{gaps}. They are filled by cells of types two and three. Each side of a full sector is a half-plane through $e$ and a third site $\vecpt s$ of the tetrahedron.

\begin{lemma}[Sides of a full sector]\label{lem:sides}
Every cell meeting this half-plane off the axis and sufficiently near the midpoint of $e$ has both endpoints of $e$ and $\vecpt s$ as sites. Thus full sectors sharing the side share the triangle on $e$ and $\vecpt s$. If a gap begins there, its first piece is a pyramid on this triangle.
\end{lemma}
\begin{proof}
Such off-axis points lie in the relative interior of the triangle, whose circumradius is less than $\sqrt2$. Apply Lemma~\ref{lem:center}(2) to its three sites. A gap is filled by finitely many closed angular sets of types two and three. One containing directions arbitrarily close to this end contains the end itself, so it must be a pyramid.
\end{proof}

\subsection{A score calibrated by the regular cells}
\begin{definition}[Cell score]
For constants $\cw,\ce$ to be determined, assign to each cell the score
\begin{equation}\label{eq:cellscore}
 g_X:=\vol X
 -c_{\mathrm v}\sum_{\mathbf v\in X\cap V}\omega_{X\mathbf v}
 +c_{\mathrm e}\sum_{e\subset X}f(h_e)\theta_{Xe}.
\end{equation}
\end{definition}
Put $\alpha_0:=\arccos(1/3)$, the dihedral angle of a regular tetrahedron. I require the score to vanish on a regular tetrahedron and on the eight pyramids of a regular octahedron of edge two. By symmetry the pyramids have equal scores. The apex is omitted from the solid-angle sum, so their sum is the score computed on the whole octahedron.

Take two such tetrahedra and one octahedron. Their combined volume is $4\sqrt2$. The dihedral angles add to $12\alpha_0+12(\pi-\alpha_0)=12\pi$. Intersecting the tangent cones at the vertices with unit spheres gives eight spherical triangles and six quadrilaterals. Each dihedral occurs twice among their angles. The sum of their areas is therefore $24\pi-8\pi-12\pi=4\pi$. Thus vanishing on one tetrahedron and on this collection gives
\begin{equation}\label{eq:calibration}
 \frac{2\sqrt2}{3}-4\cw(3\alpha_0-\pi)+6\ce\alpha_0=0,\qquad
 4\pi\cw-12\pi\ce=4\sqrt2 .
\end{equation}
In terms of the solid angle $\omega_0:=3\alpha_0-\pi$ the solution is
\[
 \cw:=\frac{4\sqrt2\,\omega_0}{\pi(4\pi-20\omega_0)},\qquad
 \ce:=\frac{4\sqrt2(6\omega_0-\pi)}{3\pi(4\pi-20\omega_0)}>0 .
\]

By Lemma~\ref{angle:sums} the sum of the scores is
\begin{align}
 \sum_Xg_X
 &=\vol B[\sqrt2,V]-4\pi\cw\,\#V+
     \pi\ce\sum_{\vecpt v\in V}(12-d_V(\vecpt v))\label{eq:V}\\
 &=\vol B[\sqrt2,V]-4\sqrt2\,\#V-
     \pi\ce\sum_{\vecpt v\in V}d_V(\vecpt v).\notag
\end{align}
The factor $\pi$ in the bond term comes from a turn of $2\pi$ divided between the two ends. The refinement \eqref{eq:B} is equivalent to nonnegativity of the last line.

Numerically $\cw\approx0.64431$, $\ce\approx0.064718$ and $\pi\ce\approx0.20332$. Two cell types admit immediate estimates.

For the estimates below call a bond \emph{critical} if
\[
 h_-\le h_e\le h_+,\qquad h_-:=1.23175,\quad h_+:=1.3254.
\]
A cell of type one has score $2\sqrt2/3-\cw>0$ per unit solid angle. In type two rotate a meridian triangle about the bond. For half-length $t$ the score per unit angle is
\[
 \tfrac13t(2-t^2)-2\cw(1-t/\sqrt2)+\ce f(t).
\]
Indeed the triangle has base $2t$ and height $\sqrt{2-t^2}$, and the two spherical sectors at the sites have total solid angle $2(1-t/\sqrt2)$ per radian. The expression is concave on each side of $h_0$, zero at $\sqrt2$ and greater than $0.020$ at $1,h_-,h_0,h_+$ (at $1$ it lies between $0.0206$ and $0.0207$) by Section~\ref{num:round}. On the critical interval this exceeds $0.00815$, the amount per radian needed in Section~\ref{sec:angular}.

\section{A full turn around a critical bond}\label{sec:turns}

Keep five edges of a regular tetrahedron at length two and stretch the sixth to $2h_0$, where its weight vanishes. The score becomes negative. The dihedral angle at the stretched edge is just over $80^\circ$. Four copies leave a gap of less than $40^\circ$ and five overlap. The cost of completing the turn must be quantified, and one tetrahedron may participate in several such turns.

\subsection{Two sums over the same incidences}\label{sec:claims}

In the complete graph of a type-four cell call edges with $h_e\ge h_-$ \emph{long}, the others \emph{short}. Long edges form a triangle-free graph with at most three edges (Section~\ref{app:boxes}). For a distinguished edge the four edges joining its ends to the opposite pair of sites are its \emph{spokes}. Tetrahedra sharing a face at this edge share two spokes.

A bond $e$ is critical if $h_-\le h_e\le h_+$. For each incidence of a critical bond $e$ with a Marchal cell $X$ I specify a real number $g_{Xe}$, the \emph{claim} of the bond on the cell. I measure claims in units of $10^{-5}$ of the score. The inequalities one needs are
\begin{equation}\label{eq:claims}
 \sum_{\substack{e\subset X\\ e\ {\rm critical}}}g_{Xe}\le 10^5g_X
 \quad\text{for each cell }X,\qquad
 \sum_{X\supset e}g_{Xe}\ge0
 \quad\text{for each critical bond }e.
\end{equation}
A negative claim allows a loss on one sector of the turn. The other sectors must make up this loss. A cell with no critical bond must have nonnegative score on its own.

\subsection{Two angular bounds and the exceptional turn}\label{sec:angular}

Fix a critical bond of full length $x$ and write $\theta$ for the angle $\theta_{Xe}$ in an incident cell. Full sectors and gaps are defined in Section~\ref{sub:bondlink}. In a cell of type two or three set $g_{Xe}:=815\theta$. Thus an entire gap contributes $815$ times its width, however many cells it contains. For a full sector the first two candidates for the claim have maximum
\begin{equation}\label{eq:lines}
 \max\{815\theta-1700,\ 7835-6000\theta\}.
\end{equation}
The first line has the slope used for the gaps. The second becomes more favorable as the sector narrows. They meet near the angle at the stretched edge in the opening example.

Four full sectors without gaps have mean angle $\pi/2$. Put $\phi=\theta-\pi/2$ and $d=\pos{x-2h_0}$. Use the same coefficients throughout this turn,
\[
 a=6860-27300d,\qquad b=622-2025d .
\]
Both are positive. The changes of slope in $a,b$ occur at the same cutoff as in the bond weight. With $z$ the opposite length, let $g_{Xe}$ be the maximum of the two lines in \eqref{eq:lines} and the applicable entry below.
\begin{equation}\label{eq:extra}
\begin{array}{llr}
\toprule
 \text{Spokes}&\text{Opposite length}&\text{Additional bound}\\
\midrule
 \text{some spoke }>2.1 &\text{any}&560\\
 \text{all spokes }\le2.1 &z\le2.2&a\phi+b\\
 \text{all spokes }\le2.1 &2.2<z\le2h_+&\max\{3175-1500\theta,\ a\phi-3b\}\\
 \text{all spokes }\le2.1 &z>2h_+&1680\\
\bottomrule
\end{array}
\end{equation}
In four sectors without gaps, $a\phi$ sums to zero. Three occurrences of the second row and one of the third cancel the offsets as well. Two spokes of length at most $2.1$ at the start of a gap will force it to be wide.

If there are $k$ full sectors and the gaps have total width $\psi$, the full angles sum to $2\pi-\psi$ by Lemma~\ref{angle:sums}. Adding each line separately gives
\begin{equation}\label{eq:ring}
 \sum_{X\supset e}g_{Xe}\ge
 \max\{815(2\pi)-1700k,\ 7835k-6000(2\pi)+6815\psi\}.
\end{equation}
The first bound is positive for $k\le3$, the second for $k\ge5$. Even for $k=4$ the second suffices when $\psi\ge0.935$.

\begin{lemma}[Cell inequality]\label{lem:cell-claim}
The claims just defined satisfy, for every Marchal cell $X$,
\[
 10^5 g_X\ge\sum_{e\subset X,\ e\ {\rm critical}}g_{Xe}.
\]
The empty sum is zero.
\end{lemma}

Sections~\ref{app:norm}--\ref{app:cellcheck} prove this lemma. First I show why this particular choice of claims suffices.

\subsection{Closing the turn}

Return to the sectors and gaps about the fixed critical bond. Full sectors that meet without a gap share two spokes, by Lemma~\ref{lem:sides}.

\begin{lemma}[Width of a gap]\label{lem:gap}
If both spokes at one end of a gap have length at most $2.1$, the gap has width greater than $0.935$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:sides} the gap begins with a pyramid. Put $h=x/2$ and let $s$ denote the distance from the bond midpoint to the base circumcenter. The apex lies above this center at distance $\sqrt{2-h^2}$ from the midpoint. Thus the angle at the bond is $\arccos(s/\sqrt{2-h^2})$. The base stays acute as either spoke increases to $2.1$, since $2.1<x$ and $x^2<8$. Its circumradius $\sqrt{s^2+h^2}$ increases with either spoke. Indeed, at fixed sides $u,v$ the derivative in their included angle $A$ has the sign of $(u-v\cos A)(v-u\cos A)>0$ by the sine law. At two spokes of length $2.1$ one has
\[
 s=\frac{4.41-2h^2}{2\sqrt{4.41-h^2}},\qquad
 (4.41-2h^2)^2<4(.593)^2(4.41-h^2)(2-h^2).
\]
The left side minus the right side is convex in $h^2$ and below $-.07$ at $h_-^2,h_+^2$. Hence $s/\sqrt{2-h^2}<.593<\cos(.935)$ by the alternating series through degree six.
\end{proof}

\begin{proof}[Deduction of the deficit bound \eqref{eq:B}]
It remains to prove the second inequality of \eqref{eq:claims} when $k=4$. Both the maximum in \eqref{eq:lines} and its sum with $1500\theta$ attain their minima at the intersection $\theta=9535/6815$. Hence on every full sector
\[
 g_{Xe}\ge-560,\qquad g_{Xe}+1500\theta\ge1538 .
\]
\begin{enumerate}
\item If one of the four sector claims reaches $1680$ or two reach $560$, the other sectors cost at most $560$ each.
\item Otherwise at most one tetrahedron has a spoke longer than $2.1$. If there is a gap, one of its neighboring tetrahedra has all spokes at most $2.1$. Lemma~\ref{lem:gap} and \eqref{eq:ring} apply.
\item With no gap each spoke occurs in two tetrahedra, so all are at most $2.1$. Only the middle two rows of \eqref{eq:extra} remain. Let $j$ count occurrences of the third row. If $j\le1$, summation gives
\[
 \sum_{X\supset e}g_{Xe}\ge a\sum_{X\supset e}\phi_X+(4-4j)b=(4-4j)b\ge0,
 \qquad \phi_X:=\theta_{Xe}-\pi/2 ,
\]
where the sum is over the four tetrahedra. If $j\ge2$, use $g_{Xe}+1500\theta\ge3175$ twice and the bound $1538$ twice. The total claim is at least $2(3175)+2(1538)-1500(2\pi)>0$.

\end{enumerate}
Finally sum Lemma~\ref{lem:cell-claim} and reverse the order of summation. I obtain
\[
 10^5\sum_X g_X\ge
 \sum_{e\ {\rm critical}}\sum_{X\supset e}g_{Xe}\ge0.
\]
By \eqref{eq:V} this proves \eqref{eq:B}.
\end{proof}

\section{One inequality for the faces of a spherical triangulation}\label{sec:Cover}

The volume argument leaves a question at a single site. How far must the neighbors move out from contact to fit their directions on the sphere?

\subsection{Lifts and descent}\label{sub:Cover-down}
Fix a site $\vecpt v$ and $n$ neighbors at distance at most $2h_0$. Write
\[
 \vecpt v_i-\vecpt v=2(1+x_i)\vecpt u_i,\qquad
 \norm{\vecpt u_i}=1,\qquad 0\le x_i\le x_*:=h_0-1 .
\]
The \emph{lift} $x_i$ vanishes exactly at contact with the central ball. By the cosine law the separation of two neighbors is equivalent to
\begin{equation}\label{contact}
 \vecpt u_i\cdot\vecpt u_j\le\contact(1+x_i,1+x_j),
 \qquad \contact(r,s):=\frac{r^2+s^2-1}{2rs}\quad(i\ne j),
\end{equation}
with equality when the two neighbors touch one another. I call $\contact(r,s)$ the \emph{contact value} at radial half-distances $r,s$.

Since $f(1+x_i)=1-x_i/x_*$, the bound \eqref{eq:C} and its equality case are immediate for $n\le12$. For $n\ge13$ the strict inequality in \eqref{eq:C} is equivalent to
\begin{equation}\label{eq:lift}
 \sum_i x_i>b_n:=(n-12)x_* .
\end{equation}
A counterexample with thirteen neighbors would have at most $x_*$ of total lift, the cost of moving one neighbor from contact to the cutoff.

\begin{lemma}[Descent]\label{lem:descent}\label{descent}
Let $n\ge12$ and suppose \eqref{eq:lift} holds for every configuration of a site with $n+1$ neighbors at distance at most $2h_0$. If $n$ neighbors satisfy $\sum_i x_i\le b_n$, then
\begin{equation}\label{eq:cover}
 \max_i\vecpt u\cdot\vecpt u_i>h_0/2=0.63
 \qquad\text{for every unit vector }\vecpt u .
\end{equation}
\end{lemma}
\begin{proof}
Otherwise adjoin $\vecpt v+2h_0\vecpt u$ to the neighbors. It is separated from each $\vecpt v_i$, since
\[
 h_0^2+(1+x_i)^2-2h_0(1+x_i)\,\vecpt u\cdot\vecpt u_i
 \ge h_0^2+(1+x_i)^2-h_0^2(1+x_i)
 =1+x_i(2+x_i-h_0^2)\ge1 .
\]
Its lift is $x_*$, so the total lift is at most $b_{n+1}$, contradicting \eqref{eq:lift} at $n+1$.
\end{proof}

Suppose now that \eqref{eq:lift} fails for some $n\ge13$. Choose a counterexample with $n$ as large as possible. This is possible since the disjoint unit balls about the neighbors lie in a ball of radius $1+2h_0$. Then \eqref{eq:cover} holds. Put $U:=\{\vecpt u_i\}$. The support function of $\conv(U)$ exceeds $0.63$ in every direction, so the origin is interior and every facet plane has distance greater than $0.63$ from it. Every $\vecpt u_i$ is a vertex. Triangulate the facets without adding vertices and project radially to the sphere. This is the spherical triangulation used below. Changing the lifts at fixed directions does not affect it.

\subsection{Metric constraints on a face}\label{sub:Hand14-1}
On a face with vertices $i,j,k$ I use opposite indices, writing $t_i:=\vecpt u_j\cdot\vecpt u_k$ and cyclically, and abbreviate dot product to \emph{dot}. Separation bounds each dot from above, and the supporting plane bounds it from below.

\paragraph{Separation.}
For $1\le r,s\le h_0$ both partial derivatives of $\contact$ lie in $(0,1/2]$, since $2s\,\partial_r\contact=1-(s^2-1)/r^2$. In particular $t_i\le\contact(h_0,h_0)<0.686$. Define the \emph{dot defect} by $z_i:=1/2-t_i$. A \emph{demanding} side, one of spherical length less than $\pi/3$, has negative $z_i$. Rewriting \eqref{contact} gives
\begin{equation}\label{eq:pair-lift}
 -2z_i\le x_j+x_k-c_{\rm sep}(x_j,x_k)x_jx_k,\qquad
 c_{\rm sep}(x,y):=\frac{3+x+y}{(1+x)(1+y)}\ge2.2 .
\end{equation}
The minimum of $c_{\rm sep}$ occurs at $x=y=x_*$ by monotonicity. When the total lift is at most $x_*$ this gives $t_i\le(1+x_*)/2=0.63$.

\paragraph{The supporting plane.}
Let $r_T>0.63$ be the distance from the origin to the plane of the \emph{chord triangle} $\vecpt u_1\vecpt u_2\vecpt u_3$, and $\vecpt n_T$ its outward unit normal. Each $\vecpt u_i\cdot\vecpt n_T$ equals $r_T$. Hence for every real $b$
\begin{equation}\label{eq:projection}
 2+2t_1-2b(t_3+t_2)+b^2
 =\norm{\vecpt u_2+\vecpt u_3-b\vecpt u_1}^2
 \ge (2-b)^2r_T^2\ge(2-b)^2(0.63)^2 .
\end{equation}
Taking $b=0$ gives $t_1>-0.2062$. Let $G$ be the Gram matrix of the three directions, so $\det G=1+2t_1t_2t_3-\sum_i t_i^2$. Its square root is twice the area of the chord triangle times $r_T$. The circumradius is $\sqrt{1-r_T^2}$ and the sides are $\sqrt{2(1-t_i)}$. Therefore
\begin{equation}\label{eq:Hand14-1}
 \det G=\frac{2r_T^2}{1-r_T^2}\prod_i(1-t_i)
  >1.316\prod_i(1-t_i),\qquad -0.2062<t_i<0.686.
\end{equation}
I use the weaker closed bounds when taking limits.

\paragraph{Angles.}
Write $\alpha_i$ for the angle of the spherical triangle at $\vecpt u_i$. The projections of $\vecpt u_j,\vecpt u_k$ perpendicular to $\vecpt u_i$ have dot product $t_i-t_jt_k$ and span a parallelogram of area $\sqrt{\det G}$. Hence
\[
 \cot\alpha_i=\frac{t_i-t_jt_k}{\sqrt{\det G}},\qquad
 \sqrt{\det G}\,\partial_{t_i}\alpha_i=-1,\qquad
 \sqrt{\det G}\,\partial_{t_j}\alpha_i=\frac{t_k-t_it_j}{1-t_j^2} .
\]
Put
\begin{equation}\label{eq:edge-sine}
 N_i:=1+t_i-t_j-t_k,\qquad
 c_{\rm ch}:=\sqrt{2\prod_i(1-t_i)},\qquad
 r_{T,jk}:=\frac{N_i}{c_{\rm ch}},\qquad
 \beta_i:=\arctan\frac{N_i}{\sqrt{\det G}} .
\end{equation}

\begin{lemma}[Signed angles]\label{signed}
On each face $\alpha_i=\beta_j+\beta_k$. If $T,T'$ share the edge $e$, then $r_{T,e}+r_{T',e}\ge0$.
\end{lemma}
\begin{proof}
One has $N_j+N_k=2(1-t_i)>0$ and $\det G-N_jN_k=2(1-t_i)(t_i-t_jt_k)$. The quotient gives $\cot(\beta_j+\beta_k)=\cot\alpha_i$, and both angles lie in $(0,\pi)$.

For the second claim let $e=jk$, let $i,l$ be the third vertices of $T,T'$, and put
\[
 \vecpt m:=\frac{\vecpt u_j+\vecpt u_k}{1+t_i},\qquad
 \vecpt p_T:=\frac{\vecpt n_T}{r_T}=\vecpt m+\lambda\vecpt w ,
\]
where $\vecpt w$ is the unit vector perpendicular to $\vecpt u_j,\vecpt u_k$ with $\vecpt w\cdot\vecpt u_i>0$. This form holds since $\vecpt p_T$ and $\vecpt m$ both have dot one with $\vecpt u_j$ and $\vecpt u_k$. From $\vecpt p_T\cdot\vecpt u_i=1$ and $\vecpt w\cdot\vecpt u_i=\sqrt{\det G}/\sqrt{1-t_i^2}$ one gets
\[
 \lambda=\frac{1-\vecpt m\cdot\vecpt u_i}{\vecpt w\cdot\vecpt u_i}
 =\sqrt{\frac{1-t_i}{1+t_i}}\,\frac{N_i}{\sqrt{\det G}} .
\]
Define $\lambda'$ in the same way on $T'$, with $-\vecpt w$ in place of $\vecpt w$. Since $\vecpt u_l$ lies in the supporting half-space of $T$,
\[
 1\ge\vecpt p_T\cdot\vecpt u_l
 =\vecpt m\cdot\vecpt u_l+\lambda\,\vecpt w\cdot\vecpt u_l
 =1-(\lambda+\lambda')\,(-\vecpt w\cdot\vecpt u_l),
\]
and $-\vecpt w\cdot\vecpt u_l>0$ gives $\lambda+\lambda'\ge0$. Finally $\det G+N_i^2=2(1+t_i)(1-t_j)(1-t_k)$ gives
\[
 r_{T,jk}=\sqrt{\frac{1+t_i}{1-t_i}}\,\sin\beta_i .
\]
With $t_i$ fixed on the common edge this is an odd increasing function of $N_i/\sqrt{\det G}$, hence of $\lambda$.
\end{proof}
The lemma includes a diagonal inserted in a facet, where equality holds.

\subsection{Angle sums and Euler's identity}
For a simple triangulation of the sphere with $n$ vertices of degrees $m_i$, Euler's identity gives $3n-6$ edges, $2n-4$ faces and $\sum_i(6-m_i)=12$. I count excess above degree five,
\begin{equation}\label{survey:euler}
 \excess
 :=\sum_i[m_i-5]_+
 =n-12+\sum_i[5-m_i]_+.
\end{equation}
Five is singled out by the regular spherical triangle of side $\pi/3$. Its angle is $\alpha_0=\arccos(1/3)$, and $5\alpha_0<2\pi<6\alpha_0$. Put
\[
 \varepsilon_m:=m\alpha_0-2\pi,\qquad
 \varepsilon_5\approx-0.128388,\qquad
 \varepsilon_6\approx1.102571 .
\]
At degree five the incident angles must expand in total from the reference angles. At degree six they must contract, by a much larger amount. Summing over the vertices gives
\[
 \sum_i \varepsilon_{m_i}
 =(2n-4)(3\alpha_0-\pi)-4\pi,
\]
the area of $2n-4$ regular triangles less the area of the sphere. This is $-0.438087$ at $n=13$ and $0.664484$ at $n=14$. For fourteen points the unweighted sum is already favorable. For thirteen the choice of labels must give extra weight to the positive $\varepsilon_m$ while keeping down the price of a lift.

\subsection{The face inequality}\label{sec:face-rule}
Fix a face $T$ with $i,j,k$ in cyclic order and write $r_i$ for $r_{T,jk}$. Set
\[
 \delta_i:=\alpha_i-\alpha_0,\qquad
 \gamma_*:=2\pi-5\alpha_0,\qquad
 y_i:=\pos{z_i-5/54}.
\]
The factor $y_i$ confines the signed edge correction to sides with $t_i<11/27$. At degree five the five deviations sum to $\gamma_*>0$. Later sections need a lower estimate on a different sum that depends only on the side opposite each corner and the lifts.

\paragraph{An edge estimate at degree five.}
Suppose the lifts on each incident face sum to at most $x_*$. For a corner $i$ put $x=x_i$, $e=x_j+x_k$ and $z=z_i$. Define
\[
 L_i=
 \begin{cases}
 \sqrt2\,\pos z+.31(e-2\pos{-z})+.503x,&z\le5/54,\\
 \gamma_*,&z>5/54.
 \end{cases}
\]
Either value works at the common endpoint. I claim that at a vertex of degree five
\begin{equation}\label{eq:five-edge-credit}
 \sum_{T\ni i} L_i\ \ge\ \gamma_* .
\end{equation}
By separation $e\ge2\pos{-z}$. One may therefore suppose that all five faces use the first formula and $x\le.052$, since $5(.503)(.052)>\gamma_*$.

Choose angles $\alpha_0\le\phi_T\le\max\{\alpha_0,\alpha_{T,i}\}$ on the five faces $T$ at $i$ with sum $2\pi$, possible since the actual angles sum to $2\pi$. Thus $\phi_T\le2\pi-4\alpha_0$ and $u:=1-\cos\phi_T\le1-\cos(4\alpha_0)=64/81$. One has
\[
 \sqrt2\,\pos z+.31(e-2\pos{-z})
 \ \ge\ \sqrt2\left[\left(1-\frac{(1+x)^2}{4}\right)u-\frac12\right].
\]
This is immediate for $\phi_T=\alpha_0$. Otherwise put $a=(t_j+t_k)/2$, so $|a|\le D:=(1+x+e/2)/2\le.63$. Since $t_i\ge11/27>.63^2$, the arithmetic mean bound gives
\[
 \cos\phi_T\ge\cos\alpha_i
 \ge\frac{t_i-a^2}{1-a^2}\ge\frac{t_i-D^2}{1-D^2}.
\]
Hence $z\ge(1-D^2)u-1/2$. The desired estimate follows from $\sqrt2\,u(1+x+e/4)/4\le(16\sqrt2/81)(1.065+.75x)<.31$ and $\sqrt2>.62$.

Average over the five faces. By convexity of $1-\cos\phi$ on this interval, the mean credit is at least
\[
 \sqrt2\left[\left(1-\frac{(1+x)^2}{4}\right)
 (1-\cos(2\pi/5))-\frac12\right]+\frac{x}{2}.
\]
This concave quadratic exceeds $.0257>\gamma_*/5$ at both $0$ and $.052$, using $\cos(2\pi/5)=(\sqrt5-1)/4$. This proves \eqref{eq:five-edge-credit}.

\begin{definition}[Coefficient row]
A row consists of a constant $c_T$, entries $w_i,s_i,g_i,p_i$ at each corner $i$, and entries $a_i,b_i,d_i,e_i,l_i$ on each opposite edge $jk$. Each vertex has a label, and the three labels of a face in cyclic order select its row up to a permutation. The \emph{transfer} across edge $jk$ is
\[
 l^{\rm tr}_{T,i}:=d_i z_i+e_i y_i+l_i(x_j+x_k)\pos{z_i}.
\]
With $a_*:=0.00003$ the \emph{face inequality} is
\begin{equation}\label{eq:common-face}
\begin{aligned}
 \ell_T:={}&c_T+a_*+
  \sum_i\big((w_i+s_i x_i)\delta_i-g_i L_i+p_i x_i\big)\\
 &+\sum_i\big(l^{\rm tr}_{T,i}-(a_i y_i+b_i)y_i r_i\big)\ \ge\ 0 .
\end{aligned}
\end{equation}
\end{definition}
On a regular triangle of side $\pi/3$ with zero lifts the left side is $c_T+a_*$. The allowance $a_*$ leaves room for numerical lower bounds. The five \emph{basic} rows are those for $\face{LLL},\face{HLL},\face{HHL},\face{HHH},\face{FLL}$ in the first family of Section~\ref{app:rows}. All 27 rows are printed in Section~\ref{app:tables}.

\begin{lemma}[Face estimates]\label{lem:faces}
For a chord triangle of plane distance $r_T\ge .63$ as in \eqref{eq:Hand14-1}, with lifts in $[0,x_*]$ satisfying \eqref{eq:pair-lift}, the five basic rows satisfy \eqref{eq:common-face}. The other $22$ rows satisfy it under the additional hypothesis $\sum_{i=1}^3 x_i\le x_*$. The assertions include every ordering of the three corners.
\end{lemma}

Appendix~\ref{sec:noclip} proves this for all rows. Only at thirteen neighbors do I use the additional rows.

\subsection{Collecting the corner and edge terms}\label{sec:sum}

\begin{proposition}[Compatibility and summation]\label{prop:sum}
Assign one applicable row to each face of the spherical triangulation. Suppose the following compatibility conditions hold.
\begin{enumerate}
\item At each vertex $v$ the entries $w_v,s_v,g_v$ agree, $w_v,s_v,g_v\ge0$, and $g_v=0$ unless $m_v=5$. The price $p_{Tv}$ may depend on the face.
\item At each edge $uv$ the entries $a,b$ agree and are nonnegative.
\item Across each edge $e$ the entries $e_i,l_i$ are opposite in pairs. Only $d_i$ may leave a residue. Denote the sum of its two values by $d_e$.
\end{enumerate}
Then the lifts satisfy
\begin{equation}\label{eq:collect}
\begin{aligned}
 \ell&:=\sum_v(w_v\varepsilon_{m_v}+g_v\gamma_*)
      -\sum_T(c_T+a_*)-0.707\sum_e\pos{d_e}
       \ \le\ \sum_v\hat p_v x_v,\\
 \hat p_v&:=\sum_{T\ni v}p_{Tv}-s_v\varepsilon_{m_v}
                +\tfrac12\sum_{e\ni v}\pos{-d_e}.
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Sum \eqref{eq:common-face} over the faces. \emph{Edges.} The signed terms at $e$ have the common factor $(a y+b)y\ge0$ by condition~2, so they contribute at most zero by Lemma~\ref{signed}. Of the transfers across $e=uv$ only $d_e z$ remains, by condition~3. Since $z\le0.707$ by \eqref{eq:Hand14-1} and $-z\le(x_u+x_v)/2$ by \eqref{eq:pair-lift}, it is at most $0.707\pos{d_e}+\tfrac12\pos{-d_e}(x_u+x_v)$. \emph{Vertices.} The deviations at $v$ sum to $-\varepsilon_{m_v}$ and have the common factor $w_v+s_vx_v$. Where $g_v>0$ the degree is five. Every incident face then uses a row in the last family and has the required budget. Apply \eqref{eq:five-edge-credit}. Move the constants to the left and the terms in $x_v$ to the right.
\end{proof}

The only geometric variables left are the lifts. The difference of the two sides of \eqref{eq:collect} is affine on the simplex $x_v\ge0$, $\sum_v x_v\le b_n$. At its vertices it equals
\begin{equation}\label{eq:margin-vector}
 \big(\ell,\ (\ell-b_n\hat p_v)_v\big).
\end{equation}
If every entry is positive one has a contradiction. One may also add the vectors from two assignments before testing the signs. Section~\ref{sec:graphs} will show that these tests suffice for every triangulation.

\section{Choosing the rows on the sphere}\label{sec:graphs}

For each simple sphere triangulation with $n\ge13$ I seek compatible labels making \eqref{eq:margin-vector} positive, sometimes after averaging two labelings. Under the assumed bound $\sum_v x_v\le b_n$, the extra budget in Lemma~\ref{lem:faces} holds on every face when $n=13$. For $n\ge14$ I use only basic rows.

\subsection{The degree count with one or two labels}\label{sec:linkcounts}

For the basic rows $c_T=g_i=l^{\rm tr}_{T,i}=0$. The labels $\LL,\HH,\FF$ have coefficients $(w,s)$ equal to $(1,.3857)$, $(1.2142,.0561)$ and $(1.4388,0)$, respectively. Here are the corner prices and edge coefficients, in units of $10^{-4}$. A subscript on $p$ denotes a corner and an edge is named by the labels of its endpoints.
\[
\begin{array}{crrr}
\toprule
 &p_\LL&p_\HH&p_\FF\\\midrule
\LL\LL\LL&4736&&\\
\HH\LL\LL&5746&3727&\\
\HH\HH\LL&6946&5148&\\
\HH\HH\HH&&5870&\\
\FF\LL\LL&7168&&4950\\
\bottomrule
\end{array}
\qquad
\begin{array}{crr}
\toprule
 &a&b\\\midrule
\LL\LL&5454&0\\
\HH\LL&0&5901\\
\HH\HH&19608&913\\
\FF\LL&20899&8\\
\bottomrule
\end{array}
\]
Thus any labeling by $\LL,\HH$ is compatible. One can also use $\FF$ at vertices surrounded by $\LL$.

Give every vertex label $\LL$. The left side of \eqref{eq:collect} is the area discrepancy of Section~\ref{sec:Cover} less the face allowances, so
\[
 \ell=\ell_n:=(2n-4)(3\alpha_0-\pi-a_*)-4\pi,\qquad
 \hat p_v=.4736m_v-.3857\varepsilon_{m_v}<2.420 .
\]
The price decreases with degree, so degree three gives the bound. At $n=16$ one has $\ell_{16}>2.868$ and $2.420b_{16}<2.517$. Each added vertex increases $\ell_n$ by more than $1.10$ and $2.420b_n$ by less than $.630$. This excludes $n\ge16$.

For $13\le n\le15$ give label $\HH$ to vertices of degree at least six and $\LL$ to the rest. Here $\excess=\sum_v\pos{m_v-5}\ge n-12$. Since $\varepsilon_m\ge(m-5)\varepsilon_6$ for $m\ge6$,
\[
 \ell\ge\ell_n+.2142\excess\varepsilon_6
       >\ell_n+.23617\excess .
\]
Call the third vertices of the two faces at an edge its \emph{opposites}. The \emph{link} of a vertex is its cycle of neighbors in the order of the incident faces. Write $m$ for its degree, $k$ for the number of $\HH$ neighbors and $j$ for the number of consecutive pairs of them in its link. The counts of $\LL\LL$, mixed and $\HH\HH$ pairs are $m-2k+j,2(k-j),j$. Hence
\begin{align*}
\hat p_\LL&=.4736m+.202k+.019j-.3857\varepsilon_m \le2.420+.221\min(\excess,5),\\ \hat p_\HH&=.3727m+.2842k-.0699j-.0561\varepsilon_m \le1.872+.304\excess .
\end{align*}
Indeed $j\le k\le\excess$ and $k\le m$. In the second line use $k\le\excess-(m-5)$ and then $m\le5+\excess$, since the coefficient of $m$ after substitution is positive.

The last two columns bound $\ell-b_n\hat p_v$ strictly from below. Since $\sum_v m_v=6n-12$ and $m_v\ge3$, one has $\excess\le3n-12\le33$. It suffices to substitute the two ends of each indicated range and the breakpoint at $\excess=5$ when present, using Section~\ref{arithmetic}.
\[
\begin{array}{cccrr}
\toprule
 n&\excess\text{ range}&\ell_n>&\LL&\HH\\\midrule
 13&6\text{--}33&-.439&.061&.017\\
 14&5\text{--}33& .6637&.011&.080\\
 15&3\text{--}33& 1.7662&.069&.274\\
\bottomrule
\end{array}
\]
For instance at $n=15$ the $\HH$ bound decreases with excess. Its minimum is $1.7662+33(.23617)-.78(1.872+33(.304)) >.274$. Also $\ell>0$ in each row.

\subsection{The remaining assignments}\label{sec:assign}

\begin{proposition}[Assignments on the sphere]\label{check:graphs}
Every simple sphere triangulation with $n=13$, $\excess\le5$ or $n=14$, $\excess\le4$ admits a compatible assignment or a pair of compatible assignments whose mean vector \eqref{eq:margin-vector} is strictly positive. Only the basic rows are needed at fourteen vertices.
\end{proposition}

Write $H=\excess$, $d_v=m_v$ and $Y_d=\varepsilon_d$. I first describe the thirteen-vertex graphs with $H=2,3$ by two rings of neighbors. Deleting one vertex then settles the fourteen-vertex case. For $H=4,5$ on thirteen vertices I find a suitable set of labels by studying edge flips.

A vertex is \emph{low}, \emph{ordinary} or \emph{high} according as its degree is below, equal to or above five, independently of its label. Put $B=\ell_{13}>-.43875$. The quantity $\ell_n$ already includes the allowances $a_*$ on every face. I seek $M<\ell/b_n$, where $M=\max_v\hat p_v$, taking means before the maximum for paired assignments. All comparisons below follow from
\[
 1.23095941<\alpha_0<1.23095942,\qquad
 3.14159265<\pi<3.14159266 .
\]

\subsection{Degrees in a small triangulation}\label{sub:Hand14-A}

\paragraph{Disks.}
A simple $b$-cycle bounds two disks. A triangle is \emph{separating} if both have interior vertices. A cycle in a link exhausts that link, since the link is itself a simple cycle. On one side of the $b$-cycle write $r$ for the number of interior vertices, $t$ for their mutual edges and $f$ for the chords, the nonboundary edges joining boundary vertices on that side. Let $\delta,\eta$ be the sums of $\pos{5-d_i},\pos{d_i-5}$ over the interior vertices. There are $3r+b-3$ edges apart from the boundary by Euler's formula. Subtracting this number from the interior degree sum gives $t-f$, so
\begin{equation}\label{eq:Hand14-A1}
 t=2r-b+3+f-\delta+\eta .
\end{equation}

Call the graph induced by the interior vertices the \emph{interior graph}. If $r>0$ and $f=0$ it is connected. Indeed each triangle contains an interior vertex and so does each edge across which two triangles meet. A path between face interiors can avoid vertices and cross one edge at a time.

For a connected interior graph trace the boundary of its exterior face, counting bridges twice. Write $l$ for the length of this walk, zero for a single vertex, and $m$ for the number of distinct vertices it visits. Euler gives $t\le3r-3-l$ when $r\ge3$. Each vertex off the walk has its full degree, as it cannot meet the disk boundary. If the graph contains a cycle, the walk uses at least $m$ distinct edges. Indeed its image is connected and contains a cycle, since some edge separates the exterior from a bounded face and occurs only once. For $r\ge3$ one has $t\le3r-6$, also for disconnected graphs by joining components. Equality requires all faces triangular, so for $r\ge4$ it produces a separating triangle in the sphere.

\begin{lemma}[Small disks]\label{lem:small-disks}
Assume $1\le r\le7$.
\begin{enumerate}
\item If $b\le4$, some interior vertex has degree below five.
\item If the interior graph is connected and the vertices off its exterior walk form a nonempty set of vertices of degree at least five, there is just one such vertex. If also $l\le6$, the walk is a simple pentagon or hexagon enclosing it.
\end{enumerate}
\end{lemma}
\begin{proof}
Prove the second assertion first. With $q=r-m$ vertices off the walk, the graph contains a cycle, since a tree's exterior walk visits every vertex. Hence $m\ge3$ and $1\le q\le4$. In the degree sum on these $q$ vertices, at least $m$ edges are absent and at most $\binom q2$ occur twice. Thus
\[
 5q\le t-m+\tbinom q2\le r-3+2q+\tbinom q2-(l-m).
\]
For $2\le q\le4$ this contradicts $3q-\binom q2\ge5>r-3$. So $q=1$ and $m\ge5$. For $m=5$ the inequality forces $l=m$, as does $l\le6$ for $m=6$. In either case the walk visits each of its vertices just once.

For the first assertion, if there is no low interior vertex, \eqref{eq:Hand14-A1} gives $t\ge2r-1$, impossible for $r\le4$. For $5\le r\le7$ the graph is connected, since a disconnected graph has at most $3(r-1)-6<2r-1$ edges. Now $2r-1\le3r-3-l$ implies $r-m\ge2$, contradicting the second assertion.
\end{proof}

\paragraph{Triangles and quadrilaterals.}
For this argument and the ring construction below assume $12\le n\le14$, with $u\le2$ vertices of degree four and all others of degree at least five, and $n+u\le15$.

There is no separating triangle. On a nonempty side $t\ge2r-\delta$ excludes $r\le3$, and $r=4$ would give equality in the planar bound, leaving a vertex of degree three off the exterior walk. At $r=5$ one needs both exceptions, since $\delta=1$ forces equality and leaves two vertices of degree at most four off the walk. Thus the smaller side of a separating triangle must have five vertices with both exceptions, since $n\le14$. The other side would have at most six vertices and no exception, contrary to Lemma~\ref{lem:small-disks}.

Every chordless four-cycle has a side with a single vertex, necessarily of degree four. Indeed both sides are nonempty. A side with $r=2,3$ needs both exceptions, and then the other has at most seven vertices and no exception. For $r\ge4$ the absence of separating triangles gives $2r-1-\delta\le t\le3r-7$. Two such sides would give $n-4\ge12-u$, contrary to $n+u\le15$. Also, two fours cannot be adjacent. If their links were $(V,P,C,Q)$ at $U$ and $(U,Q,D,P)$ at $V$, their stars would have outer cycle $PCQD$. Here $C=D$ would close the sphere on five vertices. The other disk has $n-6\le7$ interior vertices and no exception, again impossible.

\paragraph{A second ring.}
Under the same assumptions let $R$ be the link of a vertex $A$ of degree $d\ge6$. It has no chord, since that would give a separating triangle through $A$. A vertex outside $R\cup\{A\}$ meeting two nonconsecutive members of $R$ gives a chordless four-cycle with them and $A$. Each arc of $R$ between them has an intermediate vertex. On the singleton side there is exactly one, of degree four and adjacent to the outside vertex. Thus each outside vertex meets at most two successive members of $R$, or three successive ones with the middle one exceptional. Indeed the cyclic distances are at most two. On $d\ge6$ this allows no four members, and the only nonconsecutive triple would alternate on a hexagon, requiring three exceptions.

For each edge of $R$ take the third vertex of its outside face. Consecutive third vertices coincide exactly at a degree-four member of $R$ and there are no other coincidences. At each $i\in R$ of degree at least five the fan of exterior neighbors has $d_i-5$ vertices between the two third vertices. Each meets only $i$ on $R$, since every triangle is facial. The fans therefore trace a simple cycle $S$, with the above mergers counted once. Their triangles fill the annulus between $R$ and $S$. If $x$ counts the fours on $R$ and $k=\sum_{i\in R}\pos{d_i-5}$, then
\begin{equation}\label{eq:Hand14-A2}
 |S|=d+k-x\le n-1-d .
\end{equation}

The inequality is strict for $u\le1$. Equality would leave a triangulated polygon on $S$ with no interior vertices. Since $|S|\ge4$, it has at least two ears, the corners of degree two in the polygon. Indeed its triangles joined across diagonals form a tree and its leaves give ears. The degree of an ear is two plus its number of neighbors on $R$. Thus each ear either accounts for a distinct four on $R$ at a merger or is itself a four, contrary to $u\le1$.

\begin{lemma}\label{graph}
Every thirteen-vertex triangulation has $H\ge2$. At $H=2$ there are two nonadjacent sixes and one four, with the sixes opposite in the link of the four. The triangulation is unique up to relabeling.
\end{lemma}
\begin{proof}
Suppose $H\le2$. By \eqref{survey:euler} there is a high vertex and at most one four, with no three. Now \eqref{eq:Hand14-A2} gives $2d+k-x\le11$ at each high, so $d=6$, $k=0$ and $x=1$. Thus $H=2$. The pentagon $S$ has one interior vertex, necessarily joined to all five. The merger has degree six and is opposite $A$ in the link of the four. This fixes every face.
\end{proof}

\subsection{Which sets can be used on thirteen vertices}\label{sec:sets}

\paragraph{Independent highs.}
No independent set of high vertices can have total excess at least three in a graph still needing an assignment. Indeed label up to three vertices of that set $\FF$, enough for three units, and label the rest $\LL$. Use a vertex of degree at least eight alone if available. At an $\LL$ vertex
\[
 \hat p_v\le .4736d-.3857Y_d+.4864\min(3,\lfloor d/2\rfloor)
 <3.876 .
\]
Use degrees three through six and then the negative slope. At a selected vertex the price is $.495d$. For selected degrees at most seven one has $\ell/.26\ge(B+3(.4388)Y_6)/.26>3.894$. For one selected degree $d\ge8$, $(B+.4388Y_d)/.26>4.328$ at eight and thereafter grows faster than $.495d$. Consequently degrees are at most seven, a seven is adjacent to all other highs, and there is no independent high triple.

\paragraph{A set of vertices with a common label.}
For a set $S$ label its members $\HH$ and its complement $\LL$ in family $\face S$. Call an edge of $S$ a \emph{defect} if neither incident face has all three vertices in $S$. Let $q$ count these edges, $q_v$ those incident to $v$, and put $Z(S)=\sum_{v\in S}Y_{d_v}$. The transfer at an $\HH\HH$ edge is $-.2806z$ on an $\HH\HH\HH$ face and $+.2806z$ on an $\HH\HH\LL$ face. Use $k,j$ as in Section~\ref{sec:linkcounts}. Of the $k$ edges at $v\in S$ leading to $S$, exactly $q_v$ have no incident face in $S$. Counting the $2j$ incidences of the others with faces in $S$ shows that $2j-k+q_v$ have \emph{both} incident faces in $S$. Each such edge adds $.2806$ to $\hat p_v$ by \eqref{eq:collect}. Thus
\[
\begin{aligned}
 \ell&=B+.4571 Z(S)-.707(.5612)q,\\
 \hat p_\HH&=.4903d+.1616k+.0366j+.2806q_v-.1685Y_d,\\
 \hat p_\LL&\le .9031d-.7335Y_d .
\end{aligned}
\]
For $q\le1$ all prices are below $4.611$. For the second line use $j\le k\le d$ and $k\le d-1$ if $q_v=1$. The last line is largest at $d=7$. Thus either row of the following table suffices.
\[
\begin{array}{c|c|c}
q& Z(S)\text{ at least}&\ell/.26\text{ exceeds}\\\hline
0&4Y_6+6Y_5&4.711\\
1&5Y_6+6Y_5&5.124
\end{array}
\]
For two sevens take $S$ to consist of those two vertices. They are adjacent by the independent-set argument. Here $q=1$ and $Z=2Y_7<5Y_6+6Y_5$, and direct substitution gives
\[
 \frac{\ell}{.26}
 =\frac{B+.4571(2Y_7)-.707(.5612)}{.26}
 >4.991>4.611>\max_v\hat p_v .
\]
Thus two sevens are excluded. Write $i$ for the number of threes.

Call the vertices outside $S$ \emph{marked}. A defect is then an unmarked edge with both opposites marked. Since $Y_7=2Y_6-Y_5$ and $Y_4=2Y_5-Y_6$, marking all low vertices and nothing else gives
\begin{equation}\label{eq:Zstart}
 Z(S)=HY_6+(14-2H+i)Y_5 .
\end{equation}
Marking an ordinary vertex raises $Z$ by $-Y_5>0$. Marking a six lowers it by $Y_6$, and removing the mark from a four lowers it by $Y_6-2Y_5$. At $H=5$ one initial defect is allowed, since $i\le2$. At $H=4$ one needs no defect, and if $i=1$ also one marked ordinary vertex.

\subsection{Two units of excess}\label{sec:splitgraph}
\noindent
\begin{minipage}{.40\linewidth}
\centering
\begin{tikzpicture}[scale=.555,
 site/.style={circle,draw=black!70,fill=white,minimum size=4mm,
              inner sep=0pt,font=\footnotesize}]
\foreach \v/\X/\Y in
 {E/0/5.25,A/0/3.52,x/0/1.9,c/1/1.05,C/-1/1.05,
  i/2.4/.25,I/-2.4/.25,a/0/0,b/1.4/-.65,B/-1.4/-.65,
  e/0/-1.7,d/5.25/-2.7,D/-5.25/-2.7}
 \coordinate (\v) at (\X,\Y);
\foreach \v in {x,c,b,e,B,C} \draw (a)--(\v);
\foreach \v in {A,i,d,D,I} \draw (E)--(\v);
\foreach \u/\v in {A/x,A/c,A/C,i/c,i/b,d/b,d/e,D/e,D/B,I/B,I/C}
 \draw (\u)--(\v);
\draw[very thick] (x)--(c)--(b)--(e)--(B)--(C)--cycle
                   (A)--(i)--(d)--(D)--(I)--cycle;
\foreach \v in {b,B,c,C,d,D,e,E,i,I} \node[site] at (\v) {$\v$};
\foreach \v in {a,A} \node[site,fill=black!80,text=white] at (\v) {$\v$};
\node[site,fill=black!18] at (x) {$x$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.58\linewidth}
The graph of Lemma~\ref{graph} is the split icosahedron. The bold cycles show the link $x,c,b,e,B,C$ of $a$ and the outer pentagon $A,i,d,D,I$. The nonadjacent sixes $a,A$ are opposite in the link of the four $x$. The faces, including the exterior face $DEd$, are {\setlength{\arraycolsep}{3pt}
\begin{equation}\label{eq:High13-F1}
  \begin{array}{llllllll}
  acx&abc&abe&Bae&BCa&Cax&Acx&ACx\\
  bci&bde&BDe&BCI&Aci&bdi&Dde&BDI\\
  ACI&AEi&Edi&DEd&DEI&AEI .
  \end{array}
\end{equation}}
Two symmetries are $(aA)(bi)(BI)(eE)$ and $(cC)(bB)(iI)(dD)$.
\end{minipage}\par\smallskip

Use the last family of Section~\ref{app:tables}, capitalizing the letters and taking $i,I$ as $\face B$. The face list \eqref{eq:High13-F1} gives the counts and opposite letters in that table, so the transfers cancel. The only nonzero $g$'s occur at $\face B,\face D,\face E$, all of degree five, and are positive. Thus \eqref{eq:five-edge-credit} applies at the vertices where it is needed. Using $\gamma_*=-Y_5$, equation~\eqref{eq:collect} gives
\[
 \ell=2.3290Y_6+.1900Y_4+9.7300Y_5-4(.0036)-22a_*
       >1.04533 .
\]
At a vertex of each type the corner prices have the following sums.
\[
 \begin{array}{c|rrrrrr}
  & A & B & C & D & E & X\\\hline
  \sum_{T\ni v}p_{Tv}
     &3.9942&3.9837&3.9146&3.9489&3.9200&3.0260
 \end{array}
\]
For example, an $\face A$ vertex lies on two faces of each type $\face{ACX},\face{ABC},\face{ABE}$, giving $2(.3379+.7500+.9092)$. After subtracting $s_vY_{d_v}$, the largest price is $\hat p_x=3.0260-.7166Y_4<4.00011$, and $.26(4.00011)<1.04533$.

\subsection{Three units of excess}\label{sec:Ring13}

\begin{lemma}\label{lem:rings}
On thirteen vertices with $H=3$ no vertex of degree at least seven has a high neighbor. Subject to the exclusions of Section~\ref{sec:sets}, one of the following holds.
\begin{enumerate}
\item A vertex was inserted in a face of a twelve-vertex triangulation of constant degree five.
\item In \eqref{eq:High13-F1} the edge $ab$ was replaced by $ce$, or $ae$ by $bB$.
\item There are two hexagons $(R_0,\ldots,R_5),(S_0,\ldots,S_5)$ and a vertex $A$ joined to all $R_i$. The opposites other than $A$ across $R_0R_1,\ldots,R_5R_0$ are $S_1,S_2,S_2,S_3,S_4,S_5$ in this order, and $S_0$ is also adjacent to $R_0$. The second hexagon has diagonals $S_1S_3,S_4S_0,S_0S_3$.
\end{enumerate}
\end{lemma}
\begin{proof}
There is one three or there are two fours.

\emph{One three.} Delete it, leaving a triangular face. Only corners of this triangle can now have degree below five, and each such exception is a four. With just one there is a high vertex by Euler, but there \eqref{eq:Hand14-A2} gives $2d-1<11$. Two exceptions would be adjacent, also excluded in Section~\ref{sub:Hand14-A}. With three, the outside opposites of the three triangle edges are distinct, since a coincidence would give degree three at the shared corner. They form a triangle by the degree-four links, with six interior vertices of degree at least five on the far side, contrary to Lemma~\ref{lem:small-disks}. Thus all remaining degrees are five and the original highs are sixes.

\emph{Two fours.} At a high $A$ use the rings $R,S$ of \eqref{eq:Hand14-A2}. Then $2d+k-x\le12$ with $x\le2$. Thus $d\le7$, and a seven would have no high neighbor. This proves the first assertion. A seven and the remaining six would form an independent set of total excess three. One may therefore assume all three highs are sixes.

Some two highs are joined. At any high with a high neighbor $1\le k\le x\le2$. If $k=1,x=2$, $S$ is a pentagon with one interior vertex, necessarily joined to the five corners since both exceptions lie on $R$. Both mergers would have degree six besides $A$ and its high neighbor. Thus $k=x$ at such highs. They cannot form a triangle, since all three would be adjacent to both fours. Every high edge would then belong to three triangles, all facial. So take $A$ with $k=x=1$. Write $B,X$ for its high and low neighbors, $Y$ for the other low and $W$ for the third high.

A \emph{flip} replaces the common edge of two faces by the other diagonal when it is absent. If $X$ is next to $B$ on $R$, the other opposite $V$ of $AB$ is ordinary and $XV$ is absent, since $R$ has no chord. Flip $AB$ to $XV$. Only $V,W$ are now high and only $Y$ is low. Thus one has \eqref{eq:High13-F1}, where $XV$ joins an ordinary vertex to a six and has ordinary opposites. By symmetry take $V=a$. The edges $ac,aC$ are opposite $x$, and $aB$ is equivalent to $ab$. Thus $XV$ is $ab$ or $ae$.

Otherwise number $R$ with $R_0=B$ and $X=R_j$, $j=2$ or $3$. The hexagon $S$ has no interior vertex. Write $S_0$ for the extra neighbor of $R_0$ and $S_i$ for the opposite across $R_{i-1}R_i$ for $1\le i\le j$ and across $R_i R_{i+1}$ for $j\le i\le5$, indices modulo six. The two definitions at $S_j$ agree by the merger. An ear needs three neighbors on $R$ or degree four. There is just one merger and one outside four, so the ears are $S_j$ and $Y$. With just one neighbor on $R$, $S_0$ cannot be an ear and thus has degree at least five, requiring at least two diagonals. If the ears were two steps apart, all three diagonals would meet at the vertex between them (the alternative gives a third ear). This would put $S_j$ next to $S_0$. Hence the ears are opposite. Their diagonals leave a quadrilateral whose diagonal must meet $S_0$, so is $S_0S_3$. Thus $j=2$ and $Y=S_5$, as asserted.
\end{proof}

\paragraph{The insertion.}
Use family $\face I$. Label the inserted vertex $\face T$, its three neighbors $\face R$, and the vertices opposite the three $\face{RR}$ edges on the other side $\FF$. Label all others $\face D$. The three $\FF$ vertices are distinct and pairwise nonadjacent. Indeed, in the old triangulation each pair lies in a common five-cycle link, separated on the outer arc by one vertex. The link has no chord because there is no separating triangle. Also no $\FF$ meets the third $\face R$, since this would make a nonfacial triangle on another $\face{RR}$ edge. Thus each $\face R$ lies on two faces of each type $\face{RRT},\face{FRR},\face{DFR}$. Each $\FF$ lies on one $\face{FRR}$, two $\face{DFR}$ and two $\face{DDF}$. The transfers at $\face{RR}$ cancel and all other transfers vanish. The signed edge coefficients agree. The three $\face{FRR}$ faces each cost $.06$ in addition to $a_*$. Hence
\[
 \ell=B-.7014Y_3+3(.4345)Y_5-3(.06)>.26(3.964).
\]
The prices at $\face T,\face R,\FF,\face D$ respectively are at most
\[
 3(.875)-.4673Y_3,\quad
 2(.635+.475+.935)-.3611Y_6,\quad
 3(.605)+2(.385),\quad 5(.755)-.5328Y_5 ,
\]
all below $3.844$.

\paragraph{A pair of assignments.}
Suppose that each of two sets consists of the corners of a face and a vertex adjacent to none of them, and contains three sixes and one ordinary vertex. Suppose also that no degree exceeds six. Use family $\face P$ twice, each time with the label $\HH$ on one set and $\LL$ on the rest. The transfers cancel since each selected edge is in just one selected face. Both times $\ell=B+.4434(3Y_6+Y_5)>.26(3.734)$. At a corner of the face the price is $(d-3)(.3969)+2(.6337)+.5027$, at the isolated vertex it is $.3969d$, and at any $\LL$ vertex it is $.4712d+.5102k-.3708Y_d$, where $k$ counts the chosen neighbors. In the last formula use $.9814=2(.7263)-.4712$. A vertex chosen at least once has mean price at most
\[
 \tfrac12\big(3(.3969)+2(.6337)+.5027+6(.4712)+4(.5102)
  -.3708Y_6\big)<3.711 .
\]
If for every other vertex the two values of $k$ add up to at most five, its mean price is at most $6(.4712)+2.5(.5102)-.3708Y_6<3.695$. So under this condition the mean vector is positive.

In the last description of Lemma~\ref{lem:rings} the sixes are $A,R_0,S_3$. Take the two sets $\{A,R_0,R_1,S_3\}$ and $\{A,R_0,R_5,S_3\}$. At $R_2,R_3,R_4$ and $S_0,S_1,S_2,S_4,S_5$ the sums of the two values of $k$ are $3,4,5$ and $4,5,3,3,3$.

\paragraph{The two flips of \eqref{eq:High13-F1}.}
Use family $\face S$. If $ab$ was replaced by $ce$, label $c,C,d$ by $\face M$ and $x,b$ by $\face X$. If $ae$ was replaced by $bB$, label $c,C,e$ by $\face M$ and $x$ by $\face X$. Label all others $\HH$. By reading the faces one finds the following.
\begin{itemize}
\item The only face labels are $HHH,HHM,HMX$. Every $HH$ edge has an opposite $H$ on at least one side. For $HM$ the two opposite labels are $H,H$ or $H,X$.
\item In the first case the $\face X$'s have degree four, $c$ has degree six and is adjacent to both, and $C,d$ have degree five and are adjacent to one each. In the second case $x$ has degree four, $e$ has degree four, and $c,C$ have degree five and are adjacent to $x$. All $\HH$ vertices have degree five or six.
\end{itemize}

In particular the only residues are negative, $-.5612$ on $\face{HH}$ with two $\HH$ opposites and $-1.0932$ on $\face{HM}$ with two $\HH$ opposites. At an $\HH$ vertex write $h,r,t$ for the numbers of incident faces $\face{HHH},\face{HHM},\face{HMX}$. These two kinds of residue occur $h-r/2$ and $(r-t)/2$ times, respectively. Indeed the $r$ incidences with $\face{HH}$ edges in $\face{HHM}$ each use one of the $2h$ incidences in $\face{HHH}$, and the $t$ incidences with $\face{HM}$ in $\face{HMX}$ use $t$ of the $r$ in $\face{HHM}$. At an $\face M$ vertex with $u$ neighbors $\face X$, there are $2u$ faces $\face{HMX}$ and $d-3u$ negative residues on $\face{HM}$. Hence
\[
\begin{aligned}
 \hat p_\HH&=.6885h+.8330r+.4632t-.1685Y_d<4.524,\\
 \hat p_{\face M}&=.9382d-.2858u-.5297Y_d<4.474,\\
 \hat p_{\face X}&=4(.8619)-.7545Y_4<4.474 .
\end{aligned}
\]
For instance the coefficient of $r$ is $.7000-.2806/2+.5466/2=.8330$. Since $h+r+t=d$ and $h\ge r/2$, one has $r\le2d/3$. The first price is therefore at most $(.6885+2(.8330))d/3-.1685Y_d$, largest at $d=6$. In the second line use $(d,u)=(6,2),(5,1)$ or $(4,0)$. Starting with all labels $\HH$ and then replacing the labels $\face M,\face X$ gives
\[
 \ell=B+.4571(B+22a_*)-.4438\sum_{\face M}Y_d
                          -.8107\sum_{\face X}Y_d .
\]
It exceeds $.26(4.575)$ in the first case and $.26(4.539)$ in the second. This proves the case of three units of excess.

\subsection{Fourteen vertices}\label{sec:fourteen}

Here $H=2+\sum\pos{5-d_i}$. Removing a vertex and triangulating its link without using an edge already present leads back to thirteen vertices, where Lemma~\ref{graph} and Lemma~\ref{lem:rings} apply.

\paragraph{Two or three units.}
There is at most one low vertex $X$, of degree four. The strict form of \eqref{eq:Hand14-A2} gives $2d+k-x\le12$ at a vertex of degree $d\ge6$. Hence all highs are sixes, and a high with a high neighbor has just one and is adjacent to $X$.

At $H=2$ there is no $X$, so the two highs are nonadjacent. They have no common neighbor. Otherwise it has a link $(A,c,B,d,e)$ with $A,B$ high. Remove it and join $c$ to $d,e$. Only $c$ is now above degree five, so $H=1$ on thirteen vertices, which is impossible.

At $H=3$ no vertex of degree at most five has three high neighbors. In its link no high is between two others, so the vertex has degree five and link $(A,B,c,C,e)$ with $A,B,C$ high. Remove the vertex and join $c$ to $e,A$. The excess becomes two or one, according as $c$ was ordinary or equal to $X$. In the first case $A,c$ are adjacent sixes. Both cases contradict Lemma~\ref{graph}. The joins used are available since there is no separating triangle.

Label isolated highs $\FF$, joined highs $\HH$, and all others $\LL$. If all highs are isolated, $\hat p_\FF=2.97$. Each $\FF$ neighbor costs an additional $2(.7168-.4736)=.4864$ at an $\LL$ vertex, starting from less than $2.420$ in degrees three to five. At $H=2$ there is at most one such neighbor and $\ell/.52>3.137$. At $H=3$ there are at most two and $\ell/.52>4.067$. If a pair is joined, the two $\HH$ prices are at most $4(.3727)+2(.5148)$ and $\ell/.52>3.115$. An $\LL$ neighbor of $\FF$ then has price below $2.420+.4864+.202$, and any other $\LL$ price is below $2.420+2(.221)$.

\paragraph{Four units.}
No vertex $v$ of degree at most five has four high neighbors. If it had, these would be all the highs, each of degree six.

Suppose $v$ has degree four. One of the two diagonals of its link is not an edge. Remove $v$ and insert that diagonal. Its ends are adjacent sixes, and all other degrees are at most five. This contradicts Lemma~\ref{graph}.

Suppose $v$ has link $(h_1,h_2,h_3,h_4,u)$ with all $h_j$ high. At least one of $h_2,h_3$ is not joined to either of its two nonneighbors in this cycle. Otherwise, since chords outside the cycle do not cross, both are joined to $u$. The fifth vertex $u$ is not high, so its link is exactly $(v,h_1,h_2,h_3,h_4)$, the order being forced by planarity. Thus $uh_1h_2$ is a face and $h_1$ has degree three. By symmetry let $h_2$ be such a vertex. Remove $v$ and join $h_2$ to $h_4,u$. Now $h_2$ has degree seven, $h_4$ has degree six, $h_1,h_3$ have degree five and $u$ keeps its degree. One has $H=3$ and a seven with a high neighbor, contrary to Lemma~\ref{lem:rings}.

Use the high-degree labeling of Section~\ref{sec:linkcounts}. I have shown $k\le3$ at an $\LL$ vertex. Thus $M\le\max(2.420+3(.221),1.872+4(.304))=3.088$, while $\ell/.52>3.093$. This proves the case of fourteen vertices.

\subsection{Four or five units of excess}\label{sec:flips}

Return to thirteen vertices. Mark all lows and no other vertex. Name the lows $1,2,3,\ldots$ in an order to be chosen and write $e_{12}$ for a defect with opposites $1,2$. Unless stated otherwise the names of the vertices and defects refer to this initial marking. Flips are made only in the abstract triangulation. After any legal flips $H\ge2$ by Lemma~\ref{graph}.

\begin{enumerate}
\item[(a)] \emph{An edge with both opposites low can be flipped.} Otherwise the four vertices form a complete graph. Two faces are fixed. Filling either remaining triangle adds an interior neighbor to both lows. This uses their entire allowance and forces the filling to be a single vertex, since the opposite of their common edge must be that neighbor for both. The sphere would close on five vertices. In particular the original defects can be flipped simultaneously whenever their opposite pairs are distinct. Their face pairs have disjoint interiors, since a face with one marked corner contains only one unmarked edge.

\item[(b)] \emph{If two low links have a defect in common, it is their only common edge.} A second common edge sharing an end would close the link of that end at degree four, but both ends of the defect are unmarked. For disjoint common edges both lows are fours with the same four neighbors. The second joins the boundary of the star of the first in the same cyclic order by planarity, closing the sphere on six vertices. Thus one can regard the defects as edges of a simple graph on the lows, joining each pair of opposites.

\item[(c)] \emph{Marking an ordinary end.} Let $e_{12}=vQ$ with $v$ ordinary, of link $(1,Q,2,s,t)$. The following rule also works after further vertices have been marked, provided the lows remain marked. If I mark $v$, only $st$ can be a new defect. In that case its other opposite $m$ is marked. It cannot be $1$, as $t$ would have just the neighbors $v,1,s$ and be marked already. Likewise $m\ne2$. If $s$ is ordinary, mark it too. Its link is $(v,t,m,g,2)$ for some $g$, so each link edge has a marked end and no defect remains or arises there. The same holds for $t$. Thus $e_{12}$ can be removed without a new defect unless $s,t$ are both high and $st$ is a new defect opposite a marked vertex $m$. In this case call $v$ \emph{bad for} $m$.
\end{enumerate}

\paragraph{Short boundary walks.}
On a side of a cycle with nonempty interior and no chord on that side, the interior neighbors of each boundary vertex form a path in its link. Its ends are the opposites of the two boundary edges. Concatenating these paths gives the exterior walk of the connected interior graph. Indeed a side of an interior edge belongs to the exterior walk if and only if the third vertex of its face lies on the boundary. A path with one vertex contributes zero. For a chordless cycle with nonempty sides the walk lengths sum to $\sum_{i\ \mathrm{on\ cycle}}(d_i-4)$, since the $d_i-2$ other neighbors of $i$ split between two nonempty paths.

\begin{enumerate}
\item[(d)] \emph{If three lows have pairwise common defects, the three defects have a common end $P$ of degree six.} Flip the defects to get the triangle $123$. Each side has vertices since the two opposites of each new edge are the old ends, both unmarked. The walk lengths sum to at most six, since each low gains two neighbors. Neither length can be one. A walk of length two would traverse an edge common to two original links in addition to their defect, contrary to (b). Indeed the two traversals must lie in different simple paths, and each path edge was already in the corresponding link before the flips.

If both lengths are positive, both walks are triangles and all three lows were fours. Inside these walks there are $13-3-6=4$ vertices in total. Their degrees did not change, since every end of a flipped edge lies on a walk. None is a three and at most one is a four. But on either nonempty side \eqref{eq:Hand14-A1} gives $t\ge2r-1>\binom r2$ for $1\le r\le4$. Thus one walk has length zero, giving a single interior vertex $P$ on that side. Before the flips its link alternated between the three lows and the three other ends.
\end{enumerate}

\subsubsection*{Four units of excess}

\paragraph{A defect with two high ends.}
Let $PQ$ be such a defect and flip it. Then $H=2$ and one has \eqref{eq:High13-F1}. To recover the original graph flip an edge of \eqref{eq:High13-F1} with both ends of degree at most five and opposites of degree at least five. The two symmetries after \eqref{eq:High13-F1} give the following orbits of sizes $2,4,4,2,4,4,1$ in order. They account for all $33-2(6)=21$ edges missing both highs. A seven nonadjacent to another high is ruled out, and each triple displayed in the last column is independent and high after the inverse flip.
\begin{equation}\label{eq:High13-F8}
  \begin{array}{cc|l}
  \text{edge}&\text{opposites}&\text{effect in original graph}\\\hline
  cx&a,A &\text{two sevens}\\
  bc&a,i &a\text{ of degree seven, not adjacent to }A\\
  be&a,d &a\text{ of degree seven, not adjacent to }A\\
  bi&c,d &a,A,d\\
  de&b,D &a,A,D\\
  bd&e,i &\text{see below}\\
  Dd&e,E &\text{see below}
  \end{array}
\end{equation}
Two sevens were excluded in Section~\ref{sec:sets}. In the last two cases use the pair of sets $\{a,B,e,A\}$ and $\{A,E,i,a\}$ as in Section~\ref{sec:Ring13}. In both graphs $aBe$ and $AEi$ are faces, $A$ is adjacent to none of $a,B,e$ and $a$ to none of $A,E,i$, and there are four sixes, of which each set contains three. The two values of $k$ add up to $4$ at $x,I,b$, to $5$ at $c,C$ and to $3$ at $d,D$, by reading \eqref{eq:High13-F1}. The flips do not change these numbers.

\paragraph{Three fours.}
Now each defect has an ordinary end. By \eqref{eq:Zstart} it suffices to eliminate all defects by marking ordinary vertices.

Let $e_{12}=vQ$ with $v$ ordinary. I claim that some ordinary end of $e_{12}$ is not bad for $3$. Suppose $v$ is bad, so $s,t$ are high. Flip $vQ$. Then $v,3$ are fours opposite $st$, and I flip $st$ too. Now $1,2,3,v$ have degree five. If $Q$ was high, then $Q,s,t$ each lost one unit. This leaves $H=1$, which is impossible. If $Q$ was ordinary and also bad for $3$, let its link be $(1,v,2,s',t')$. The links of $2,1$ give $s\ne s'$ and $t\ne t'$, and $s=t'$ or $t=s'$ would make $st$ opposite $1$ or $2$, since $tt'$ and $ss'$ complete their links. So $s,t,s',t'$ are the four highs. Flip $s't'$ as well, its opposites $Q,3$ being nonadjacent. Now only $3$ has degree six and none is low, again impossible.

So (c) removes $e_{12}$ if it is the only defect. Let there be a second one, $e_{23}=uR$. If the two share an ordinary end, its link is $(1,\cdot,2,\cdot,3)$, and I just mark it. Otherwise first remove $e_{12}$ as above. If $e_{23}$ is still there, choose $u$ ordinary and not bad for $1$. I show that it is not bad for another marked vertex. Any extra mark made by (c) has no unmarked link edge. So the only possibility is that $u$ is bad for $v$, with link $(3,R,2,s',t')$. Then $st=s't'$. If $s=s'$, then $s$ has just the four neighbors $2,v,t,u$, although it is high. If $s=t'$, the link of the four $2$ contains the five distinct vertices $v,Q,s,t,u$. So (c) removes $e_{23}$ too.

Three defects are impossible. By (d) they would be $PA,PB,PC$ with $P$ a six of link $(1,A,2,B,3,C)$. Then $A,B,C$ are ordinary. The fourth neighbor of $1$ cannot be $B$, since $B$ would have neighbors $1,2,3,P,A,C$. Likewise all three fourth neighbors lie outside this ring. Each consecutive pair is distinct and joined, since it completes the link of an ordinary vertex of degree five. Thus the three fourth neighbors form a triangle. This leaves three vertices of degree at least five inside the triangle, contrary to Lemma~\ref{lem:small-disks}.

\paragraph{A three and a four.}
Let $T$ be the three and $X$ the four. If there is a defect, it is $e_{TX}$ and has an ordinary end $v$. There is no third low, so by (c) marking $v$ leaves no defect, and the test applies.

If there is no defect, one needs one marked ordinary vertex. There are at least seven ordinary vertices, and the links of $T,X$ have seven edges. If some ordinary vertex is not opposite a low across an edge with unmarked ends, mark it. Otherwise $T,X$ are nonadjacent, and the opposites at the seven edges are the seven ordinary vertices, each occurring once. In particular there are only four highs.

Some ordinary $V$ is adjacent to a low. Otherwise the links of $T,X$ consist of highs, with all three at $T$ among the four at $X$. Two of these are consecutive there and form a defect. Let $V$ be adjacent to the low $L$, and let its link be $(P,L,P',c,d)$. Then $c,d$ are opposite $L$ across $VP',VP$, so they are ordinary. Next, $V$ is not itself opposite $L$. Such an edge in the link of $L$ would contain $P$ or $P'$, and with $V$ it would leave that end with degree three. So $V$ is opposite the other low, across one of the edges $P'c,cd,dP$, which has an end $W\in\{c,d\}$. Mark $V,W$. The only edge at which $V$ is opposite a low ends at $W$. The only edge at which $W$ is opposite a low ends at $V$. Finally $V,W$ are not the opposites of an unmarked edge. If $W=c$ it would be $dP$, and $d$ would have only the neighbors $V,P,c$. The case $W=d$ is the same. So there is no defect, and the test applies.

\subsubsection*{Five units of excess}

\paragraph{At least one three.}
By \eqref{eq:Zstart} the second test applies at once if there is at most one defect. By (b) this covers two threes. Let $T$ be the three and $X,Y$ the fours, with at least two defects. The start is $Z(S)=5Y_6+5Y_5$.

First let all defects have a common end $Q$ of degree at most six. By (d) this holds if there are three. Mark $Q$. Its link contains an alternating path of three lows and two other defect ends, with at most one more vertex, so every edge has a marked end. No defect is left and $Z(S)\ge4Y_6+5Y_5$. Otherwise there are two defects, and some low is opposite both.

If it is $T$, the defects share an end, so they are $QP=e_{TX}$ and $QR=e_{TY}$ with $Q$ of degree seven. If $P,R$ are both high, flip $QP$ and then $QR$. This lowers $H$ by four, which is impossible. So let $P$ be ordinary, and mark it. Its link is $(Q,T,R,s,X)$, and only $Rs$ can be a new defect, opposite $Y$. If it is not, only $QR$ is left and the second test applies. If it is, $R$ has link $(Q,T,P,s,Y)$. Mark $R$ as well, and no defect is left.

If it is a four, say $X$, remove its mark. Both defects disappear. They cover at least three neighbors of $X$, so $X$ has at most one marked neighbor and no defect arises there. Now $Z(S)=4Y_6+7Y_5$, and one needs one more mark. Besides the former defects, whose other opposite is $X$, the links of $T,Y$ have five edges. There are at least five ordinary vertices, and six if there is a seven. If some ordinary vertex is not opposite $T$ or $Y$ across an edge with unmarked ends, mark it. Otherwise there is no seven, so the former defects share no end, and the five edges have the five ordinary vertices as opposites, each once. Write the link of $X$ as $(Q,P,b,a)$, where $QP$ is opposite $L$ and $ba$ opposite $L'$, with $\{L,L'\}=\{T,Y\}$. Let $(Q,P,r)$ and $(a,b,c)$ be consecutive in the links of $L$ and $L'$, and let $V\ne W$ be the ordinary opposites of $Pr$ and $bc$. By (b), $r\ne b$ and $c\ne P$, since otherwise the link of $X$ would share a second edge with one of these links. Around $P$ one finds successively $b,X,Q,L,r,V$, and around $b$ successively $P,X,a,L',c,W$. So if $P$ is a six, $V$ is the second opposite of $Pb$, and if $P$ is ordinary, $V=b$. The same holds for $b$ and $W$, with $W=P$ if $b$ is ordinary. Two sixes would give $V=W$. If just one of $P,b$ is a six, it would be $W$ or $V$ and ordinary. So both are ordinary. Mark $P,b$ and put the mark at $X$ back. The links are $(b,X,Q,L,r)$ and $(P,X,a,L',c)$, so there is no defect, and $Z(S)=5Y_6+3Y_5$.

\paragraph{Four fours.}
Now $Z(S)=5Y_6+4Y_5$. The first test in Section~\ref{sec:sets} still applies after marking any number of ordinary vertices and either marking one six or removing the mark from one four. Indeed removing the mark from one four gives $5Y_6+4Y_5+Y_4=4Y_6+6Y_5$, even before marking any ordinary vertices. Do this if all remaining defects are opposite that four and at least one remains. Two consecutive neighbors in its link are then unmarked, so every unmarked neighbor has an unmarked neighbor next to it. No new defect arises.

\begin{enumerate}
\item[(e)] \emph{If $e_{12},e_{34}$ have no common end of degree six, at least two of their ends are ordinary.} A common end is adjacent to the four lows and the other two ends, so has degree seven under this hypothesis. Flip both edges. The four lows all become ordinary and the new lows are exactly the formerly ordinary ends. There is at least one by Lemma~\ref{graph}. Its link contains two consecutive ordinary vertices, $1,2$ or $3,4$, impossible at $H=2$ by the same lemma. Thus the new excess is at least three, giving at least two ordinary ends before the flips.

\item[(f)] \emph{There is no cycle of defects $e_{12},e_{23},e_{34},e_{41}$.} Flip all four by (a), obtaining a cycle $1234$ of sixes. Each vertex whose degree fell is opposite a cycle edge, hence on a walk whenever its side has no chord.

First exclude a chord, say $13$. In the original link of $1$ the two defects used the two consecutive edges avoiding $3$. Thus after flipping, the arcs from $2$ to $4$ have intermediate vertices $Q,3,R$ and $P$, respectively. The face $13Q$ lies in the subdisk bounded by $123$. In the link of $3$ the same argument therefore puts $Q$ between $1$ and $2$, and $R$ between $1$ and $4$. Thus $Q$ alone fills $123$ and $R$ alone fills $134$. A chord on the other side would likewise leave only two vertices there, accounting for only eight vertices in all. Without a chord the other side has seven vertices and walk length four, with contributions $0,2,0,2$ at $1,2,3,4$. Since at most four vertices lie on that walk and every vertex off it kept its degree, this contradicts Lemma~\ref{lem:small-disks}(2).

The walk lengths therefore sum to eight. Length zero would give a single vertex incident with all four defects, originally of degree eight. Length one is impossible. Thus each side has at least two and at most seven vertices. Since nine vertices remain off $1234$, some vertex lies off the walks. By Lemma~\ref{lem:small-disks}(2) one obtains a simple cycle of length five or six with one vertex $z$ inside. The other walk has length three or two. At length two its edge was shared by two original links, necessarily those of opposite lows, say $1,3$, by (b).

Some low therefore contributes two consecutive edges of the long cycle. At length six both $2$ and $4$ do, with the two middle vertices opposite on the cycle. Since the walk is simple, each such middle vertex is adjacent to only that low outside the cycle. It was not an end of a flipped edge, as these are ends of paths. To reach degree five it needs two more neighbors inside or along chords. At length five $z$ is adjacent to the whole cycle, leaving no chord. At length six $z$ has at least five neighbors and there is at most one chord, cutting off a single corner. Its ends cannot be opposite, so neither length works.
\end{enumerate}

\paragraph{Three lows with pairwise defects.} By (d) let
$e_{12}=PA$, $e_{23}=PB$, $e_{13}=PC$ with $P$ of degree six and link $(1,A,2,B,3,C)$. Mark $P$. This leaves no defect unless $4$ is involved. By (f) at most one is then left, say $e_{34}$, and by symmetry it is $Bw$, where $(B,P,C,w)$ is the link of $3$. Here $w\ne A$. Otherwise $A$ has the seven neighbors $1,P,2,4,B,3,C$ and no others. In the exterior of the link of $P$, the chord $AC$ cuts off $1$, with $4$ on the $B$ side since $B4$ is an edge. Thus $A1C$ is facial and $1$ has degree three. By (e), applied to $PA$ and $Bw$, one of $B,w$ is ordinary since $P$ is high. Apply (c) to it. If it is $B$, its link is $(3,w,4,2,P)$ and it is not bad. If it is $w$, its link is $(3,B,4,s,C)$. The link of $P$ has no unmarked edge, so $m$ would be $1$ or $2$. If $sC$ is opposite $1$, then $C$ has link $(1,P,3,w,s)$ and is not high. If $sC$ is opposite $2$, the link of $2$ is $(A,P,B,C)$, so $s=A$. But the triangle $P2C$ separates $A$ from $3$ by the link of $P$, and hence from $w$, a neighbor of $3$. So $w$ is not bad, and no defect is left.

\paragraph{No such three lows.} A graph on four lows
with no triangle or four-cycle is a forest. Unless all its edges have a common end, it consists of a matching or a path on four vertices, so name the defects $e_{12},e_{34}$ and possibly $e_{23}$. First let $e_{12},e_{34}$ share an end $P$ of degree six. Its link is $(1,Q,2,l,R,l')$ with $\{l,l'\}=\{3,4\}$, so one may mark $P$ if $e_{23}$ is absent. If it is present, then $l=4$ by (a). The links of $2,3$ are $(Q,P,4,z)$ and $(R,P,1,z')$, so $e_{23}$ is $Qz=Rz'$. Hence $z=R$, and $4$ has only the neighbors $P,2,R$, a contradiction.

Otherwise, by (e) and symmetry, $e_{12}=vQ$ with $v$ ordinary. If $v$ is not bad, use (c). Only $e_{34}$ and possibly $e_{23}$ are left. They are opposite $3$. If $v$ is bad for $3$, mark only $v$. Again all defects left are opposite $3$. If $v$ is bad for $4$ and $e_{23}$ is absent, mark only $v$. The defects left are opposite $4$.

Finally let $e_{23}$ be present and $v$ bad for $4$. Flip $e_{23},e_{34},st$ to $23,34,4v$. These are legal since $4$ does not occur in the link of $v$ and (a) applies to the other two. The cycle $(v,2,3,4)$ has no chord. Indeed $v$ was not joined to $3$. In the original link $(Q,v,s,p)$ of $2$, the edge $Qv$ is opposite $1$ and $vs$ opposite $t$, so $p$ is an end of $e_{23}$ and cannot be $4$.

The new degrees along the cycle are $6,5,6,6$, giving walk lengths of total seven. At $v$ one walk contains $s$ and the other traverses $Q,1,t$. Every lowered degree occurs at an opposite of a cycle edge, and $1$ is on a walk, so every off-walk vertex has degree at least five. If both lengths were positive, each would be at least two and each side would have at most seven vertices. At least two of the nine remaining vertices would be off the walks. But Lemma~\ref{lem:small-disks}(2) permits just one on a side of length at least five and none on a shorter side. Hence the walk through $s$ has length zero.

Consequently $e_{23}=sp$, $e_{34}=sy$, and the original link of $s$ is $(v,2,p,3,y,4,t)$. This seven is adjacent to all other highs. But $Q\ne p,t$ by the links of $2,v$, and $Q\ne y$. Indeed a common end of $e_{12},e_{34}$ has degree at least six by (e), six was treated separately, and a second seven is impossible. Thus $Q$ is ordinary. Were $Q$ also bad for $4$, the same reasoning at the other end of $vQ$ would make $p$ a second seven, since the neighbor of $Q$ other than $v$ in the link of $2$ is $p$. Replace $v$ by $Q$.

This proves Proposition~\ref{check:graphs}.\hfill$\square$

\subsection{Proofs of the main theorems}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
For $n\le12$ the bound and its equality case follow from the individual weights. By Lemma~\ref{lem:descent} a counterexample with $n\ge13$ as large as possible gives a spherical triangulation whose faces satisfy the hypotheses of Lemma~\ref{lem:faces}. At thirteen neighbors this includes the additional budget, since the lifts are nonnegative with sum at most $x_*$. Section~\ref{sec:linkcounts}, or Proposition~\ref{check:graphs} in the ranges left there, gives one compatible assignment or two for which the mean vector \eqref{eq:margin-vector} is positive. The mean difference of the two sides of \eqref{eq:collect} is affine in the lifts, so it is positive on the whole simplex $x_v\ge0$, $\sum_v x_v\le b_n$. This contradicts Proposition~\ref{prop:sum} at the actual lifts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Lemma~\ref{lem:cell-claim} and the full-turn argument give \eqref{eq:B} by \eqref{eq:V}. The deficits are nonnegative by Theorem~\ref{thm:B}, which proves \eqref{eq:A}. For nonempty finite $V$ the inequality is strict, because a vertex of $\conv(V)$ has positive deficit. Otherwise it would have twelve contacts, with directions in a closed hemisphere, contradicting Lemma~\ref{lem:descent} with $n=12$. For the $n$ face-centered cubic sites in $B(r,\vecpt0)$ the enlarged union lies in $B(r+\sqrt2,\vecpt0)$. Since the covolume is $4\sqrt2$, its volume divided by $n$ tends to $4\sqrt2$.
\end{proof}

\section{Consequences}\label{sec:Consequences}

There are two further consequences of Theorems~\ref{thm:B} and~\ref{thm:A}, proved here before Corollaries~\ref{cor:touching} and~\ref{cor:layers}. The first explains the gap in the distances that is used in the equality case.

\subsection{Thirteen neighbors and the ball after the twelfth}\label{sub:Cons-13}

\begin{corollary}\label{cor:thirteen}
Let $\vecpt v$ be a site of $V$.
\begin{enumerate}
\item[\textup{(a)}] The distances from ${\vecpt v}$ to any thirteen other centers have sum greater than $26.52$.
\item[\textup{(b)}] If the ball at ${\vecpt v}$ touches twelve others, every further center is at distance greater than $2h_0$ from ${\vecpt v}$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $h_1,\dots,h_{13}\ge1$ be the half-distances. Since $1-(h_i-1)/(h_0-1)\le f(h_i)$, Theorem~\ref{thm:B} gives $\sum_i(h_i-1)\ge h_0-1$. Equality would require every $h_i\le h_0$ and equality in \eqref{eq:C} with thirteen neighbors, which is excluded. So $\sum_i2h_i>24+2h_0=26.52$. For (b) subtract the twelve contact distances.
\end{proof}

L.~Fejes T\'oth conjectured that the sum in (a) is at least $24+14/\sqrt{27}=26.69\ldots$, and Hales obtained the lower bound $26.52$ with computer assistance \cite[Remark~5]{HalesFT}. For a packing with twelve contacts everywhere the non-strict bound in (b) is \cite[Lemma~2]{Hales12}. For the shell argument the non-strict form suffices, since $1-h_0^2/2<0.207$.

\subsection{Finite packings in a convex region}\label{sub:Cons-hull}

\begin{corollary}\label{cor:hull}
Let $V$ be a packing of $n\ge1$ sites. For every $r\ge\sqrt2$,
\[
  \frac{n\,\vol B(1,\vecpt0)}{\vol(\conv(V)+B(r,\vecpt0))}
   \le\frac{\pi}{\sqrt{18}} .
\]
\end{corollary}

\begin{proof}
Since $B[\sqrt2,V]\subseteq\conv(V)+B(r,\vecpt0)$, the denominator exceeds $4\sqrt2\,n$ by the strict form of \eqref{eq:A}.
\end{proof}

The quotient is the parametric density of Betke, Henk and Wills \cite{BHW}. By the corollary the critical parameter of the ball in $\mathbb R^3$, above which finite packings are no denser than infinite ones, is at most $\sqrt2$. The bound for centrally symmetric convex bodies is $2$ \cite[Corollary~6.2]{HW}. For comparison, $n$ balls in a straight row with consecutive contacts have enlarged hull volume $2(n-1)\pi r^2+4\pi r^3/3$. Comparing the leading coefficient with $4\sqrt2$ gives the necessary bound $r\ge\sqrt{2\sqrt2/\pi}\approx0.949$. This is the predicted critical value, announced by Liu~\cite{Liu2} in a computer-assisted preprint, not yet refereed.

\subsection{Touching pairs}\label{sub:Cons-touch}

Enlarge the balls to radius $\sqrt3$. At a site with twelve contacts the neighbors cover the enlarged sphere. At the other sites I will bound the exposed area by counting missing contacts.

\begin{lemma}[Exposed area]\label{lem:exposed}
Let $\vecpt w_1,\ldots,\vecpt w_m$ be unit vectors with $5\le m\le11$ and pairwise dot products at most $1/2$. The set $E$ of unit vectors $\vecpt u$ satisfying $\vecpt u\cdot\vecpt w_i\le1/\sqrt3$ for all $i$ has area at most $\frac{23}{30}(12-m)$.
\end{lemma}
\begin{proof}
\emph{Smaller caps.} Let $C_i$ be the open cap of angular radius $\alpha_0/2$ about $\vecpt w_i$. It has area $2\pi(1-s)$ with $s=\cos(\alpha_0/2)=\sqrt{2/3}$. Join two centers by the minor arc when their caps overlap, equivalently when their dot product exceeds $1/3$.

These arcs form a simple planar graph. Indeed a point $\vecpt p$ of such an arc has the form $a\vecpt w_i+b\vecpt w_j$ with $a,b\ge0$ and $1\ge a^2+b^2+2ab/3\ge2(a+b)^2/3$. For two representations with disjoint supports their dot product is therefore at most $\frac12(\sqrt{3/2})^2<1$. This excludes a crossing and also excludes any third center on an arc. Arcs sharing an endpoint consequently meet only there.

In fact there are at most $3m-7$ arcs. With $3m-6$ the drawing would triangulate the sphere. In each triangular cycle the minor triangle contains no further center. A unit vector in it is a nonnegative combination of the corners with coefficient sum at most $\sqrt3$, by squaring. Its dot product with any further center is then at most $\sqrt3/2<1$. Since $m>3$, the minor triangle must therefore be the face. Its angles are acute, since the opposite dot exceeds $1/3$ and the product of the adjacent dots is at most $1/4$. Hence all degrees would be at least five, contradicting $6m-12<5m$.

The overlap of two caps is largest at center distance $\pi/3$. Indeed, in coordinates symmetric about their bisector, the overlap at distance $d$ is given by $u_1\cos(d/2)>s+|u_2|\sin(d/2)$, which shrinks as $d$ increases. At $d=\pi/3$ the two circle intersections are the circumcenters of the equilateral spherical triangles on the common edge, since the normalized sum of the three corners has dot $s$ with each. The minor arc joining these centers bisects the lens. Each half is a sector of angle $\alpha_0$ less a triangle, by the angle bisectors at the ends of the common edge. The two subtracted triangles form a rhombus of area $2\omega_0/3$, since its other diagonal cuts out one third of each equilateral triangle. Thus the overlap is at most
\[
 D=2\alpha_0(1-s)-2\omega_0/3=2\pi/3-2s\alpha_0 .
\]
Since a point covered $k\ge1$ times belongs to $\binom{k}{2}\ge k-1$ overlaps, the area outside the caps is at most
\begin{equation}\label{eq:smallcaps}
 4\pi-2\pi m(1-s)+(3m-7)D
 =s\bigl(12\alpha_0-(6\alpha_0-2\pi)m\bigr)-D .
\end{equation}

\emph{Larger caps.} Put $\delta=\arccos(1/\sqrt3)-\alpha_0/2$, so $\sin\delta=1/3$ and $\cos\delta=2\sqrt2/3$. The $\delta$-neighborhood of $E$ misses every $C_i$. If $\area E>\frac{23}{30}(12-m)=2\pi(1-c)$, the spherical isoperimetric inequality \cite[Appendix]{FLM} bounds the area of this neighborhood below by that of a cap of radius $\arccos c+\delta<\pi$, namely
\[
 2\pi\left(1-\frac{2\sqrt2}3 c+\frac13\sqrt{1-c^2}\right).
\]
This is concave in $m$ and \eqref{eq:smallcaps} is affine. At $m=5,11$ respectively the cap areas exceed $7.49,2.083$, while \eqref{eq:smallcaps} is below $7.48,2.075$. This is a contradiction throughout the interval.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:touching}]
Scale to unit balls. I prove the strict upper bound
\[
 F(n)=6n-\frac{10}{3}\bigl(n^{1/3}+\tfrac14\bigr)^2
\]
by induction. It is positive at $n=1$. Its derivative $6-\frac{20}{9}(n^{-1/3}+\frac14 n^{-2/3})$ increases, with $F'(1)>3$ and $F'(3)>4$. Hence deleting a site with at most four contacts suffices, since for $n\le4$ it has at most three. One may suppose every site $\vecpt v$ has $m_{\vecpt v}\ge5$ contacts, and $m_{\vecpt v}\le12$ by Theorem~\ref{thm:B}.

Put $r=\sqrt3$ and $W=B[r,V]$. Let $E_{\vecpt v}$ consist of the directions $\vecpt u$ for which $\vecpt v+r\vecpt u$ is at distance at least $r$ from every site. A contact $\vecpt v+2\vecpt w$ imposes $\vecpt u\cdot\vecpt w\le 1/r$. The contact directions have pairwise dots at most $1/2$. With twelve of them, \eqref{eq:cover} applies by Theorem~\ref{thm:B}, so $E_{\vecpt v}$ is empty since $1/r<.63$. Lemma~\ref{lem:exposed} thus gives $\area E_{\vecpt v}\le\frac{23}{30}(12-m_{\vecpt v})$ in all cases.

For $t>0$ a point of $B[r+t,V]\setminus W$ with nearest site $\vecpt v$ is $\vecpt v+\varrho\vecpt u$ with $r<\varrho\le r+t$. Moving it back to radius $r$ decreases no distance by more than $\varrho-r$, so $\vecpt u\in E_{\vecpt v}$. As $B[r+t,V]=W+B(t,\vecpt0)$, Brunn--Minkowski \cite{Gardner} gives
\[
 (36\pi)^{1/3}\vol(W)^{2/3}\,t
 \le\vol(B[r+t,V])-\vol(W)
 \le\frac{(r+t)^3-r^3}{3}\sum_{\vecpt v}\area E_{\vecpt v}.
\]
The same inequality for $W=B[\sqrt2,V]+B(\sqrt3-\sqrt2,\vecpt0)$ and Theorem~\ref{thm:A} give
\[
 \vol(W)^{1/3}\ge(4\sqrt2\,n)^{1/3}
       +(4\pi/3)^{1/3}(\sqrt3-\sqrt2)
 >(4\sqrt2)^{1/3}\bigl(n^{1/3}+\tfrac14\bigr).
\]
Divide the shell estimate by $t$ and let $t\downarrow0$. If $N$ counts touching pairs, one obtains
\[
 (1152\pi)^{1/3}\bigl(n^{1/3}+\tfrac14\bigr)^2
 <3\sum_{\vecpt v}\area E_{\vecpt v}
 \le \frac{23}{10}\sum_{\vecpt v}(12-m_{\vecpt v})
 =\frac{23}{5}(6n-N).
\]
Since $(1152\pi)^{1/3}>46/3$, this gives $N<F(n)$.
\end{proof}

This argument follows the outline of Bezdek and Reid \cite{BezdekReid}, whose bound is $6n-0.926\,n^{2/3}$. A preprint of Strachan \cite{Strachan}, not yet refereed, gives FCC constructions with more than $6n-7.56\,n^{2/3}$ contacts for large $n$.

\subsection{Twelve directions with a gap}\label{sub:Cons-shell}

The next theorem concerns the directions of twelve touching neighbors. Its hypothesis will come from Corollary~\ref{cor:thirteen}(b). The use of a distance gap and of a spherical area budget follows Hales \cite{Hales12}. Theorem~\ref{thm:B} enters the proof only through the covering estimate of Lemma~\ref{lem:descent}.

\begin{theorem}\label{thm:shell}
Let $U$ consist of twelve distinct points of the unit sphere such that the dot product of any two is either $\frac12$ or at most ${t_{\rm gap}}:=0.207$. Join the pairs with dot product $\frac12$ by minor great-circle arcs. The arcs divide the sphere into eight equilateral triangles and six squares, and two triangles and two squares meet at every vertex.
\end{theorem}

Hales proved this classification by computer, for dot products $\frac12$ or at most $1-h_0^2/2=0.2062$ \cite{Hales12}. A recent preprint of Sun \cite{SunTwelve}, not yet refereed, gives another computer-assisted proof of it, and of Theorem~\ref{thm:barlow} below, in Lean.

\begin{proof}
Call a pair with dot $\frac12$ a \emph{contact} and every other pair a \emph{noncontact}. I triangulate, show by area that six or seven of the thirty edges are noncontacts, exclude seven by angle sums, and find that six force equality. Write $\alpha_{\rm sq}:=\pi-\alpha_0$. Then
\[
  1.2309<\alpha_0<1.2310,\qquad 1.9106<\alpha_{\rm sq}<1.9107,\qquad
  1.5406<4\pi-20\omega_0<1.5407 .
\]
In a spherical triangle with dots $x,y$ along two sides and $z$ opposite, the angle between the two sides is
\[
  \zeta(x,y,z):=\arccos\frac{z-xy}{\sqrt{(1-x^2)(1-y^2)}} .
\]
Put $\varphi(x):=\zeta(\frac12,\frac12,x)=\arccos\frac{4x-1}3$ and $\psi(x):=\zeta(x,\frac12,\frac12)=\arccos\sqrt{\frac{1-x}{3(1+x)}}$. The first decreases and the second increases in $x$, with $\varphi(\frac12)=\alpha_0$, $\varphi(0)=2\psi(0)=\alpha_{\rm sq}$ and $\varphi(t_{\rm gap})>1.62$.

\paragraph{Contacts at a point.} The gap between two successive contact arcs at a point
is $\alpha_0$ or more than $1.62$, and it is $\alpha_0$ only if their ends are in contact. Six contacts are impossible since $6\alpha_0>2\pi$. With five, the turn would be either $5\alpha_0<2\pi$ or at least $4\alpha_0+1.62>2\pi$. Thus every point has at most four contacts. If it has four, some gap is $\alpha_0$, since $4(1.62)>2\pi$, and every gap is at most $2\pi-3\alpha_0<2.5904$.

\paragraph{Covering and triangulation.}
The sites $\vecpt0$ and $2\vecpt u$ for $\vecpt u\in U$ form a packing in which all twelve lifts at $\vecpt0$ vanish. By Lemma~\ref{lem:descent}, with \eqref{eq:lift} at thirteen, every supporting plane of $\conv(U)$ is at distance greater than $h_0/2=0.63$ from the origin. Triangulate the boundary of $\conv(U)$ and project it to the sphere as in Section~\ref{sub:Cover-down}. There are $30$ edges and $20$ faces. Every contact $\vecpt a,\vecpt b$ is an edge, because $\vecpt a+\vecpt b$ has dot product $\frac32$ with $\vecpt a$ and $\vecpt b$ and at most $1$ with the other points. Every triangle of three contacts is a face, because the sum of its corners has dot product $2$ with each of them and at most $\frac32$ with the other points.

The dot of a noncontact edge lies in $[-0.2062,0.207]$ by \eqref{eq:projection} with $b=0$. If the other two sides of a face are contacts, taking $b=\frac13$ there gives at least $25(0.63)^2/18-13/18>-0.171$ for the third dot.

\paragraph{Area.}
In the notation of Lemma~\ref{signed} half the area of a face is $\beta_1+\beta_2+\beta_3-\frac\pi2=\beta_1+(\alpha_1-\frac\pi2)$. Adding the tangents of these two angles gives, for a face with dots $x,y,z$,
\begin{equation}\label{eq:shellarea}
  \tan\frac{\text{area}}2=\frac{\sqrt{\det G}}{1+x+y+z},\qquad
  \frac{\partial\,\text{area}}{\partial x}=\frac{y+z-1-x}{(1+x)\sqrt {\det G}},
\end{equation}
where the derivative comes from those in Section~\ref{sub:Hand14-1}. Each face lies in an open hemisphere, so its half-area lies in $(0,\pi)$. The denominator in the first formula is positive on these ranges, placing the half-area in $(0,\pi/2)$. Let $\Delta(x,y,z)$ be the area less $\omega_0$. For a face with $j=1,2,3$ noncontact sides,
\[
\begin{array}{ccl}
 j& \Delta>&\text{triples to test, up to permutation}\\ \hline
 1&0.1028&(-0.171,0.5,0.5),\ (0.207,0.5,0.5)\\
 2&0.2766&(0.207,0.207,0.5)\\
 3&0.5024&(0.207,0.207,0.207).
\end{array}
\]
Indeed for $j=1$ the derivative in the noncontact dot has the sign of $-x$, so the least value is at an end. For $j\ge2$ let the noncontact dots range over $[-0.207,0.207]$. There $\det G\ge1-0.25-3(0.207)^2>0$ and $y+z\le0.707<0.793\le1+x$ for each noncontact dot $x$, so $\Delta$ decreases in each.

Let $k$ count noncontact edges and $n_j$ the faces with $j$ noncontact sides, so that $\sum_jjn_j=2k$. Each face has $\Delta\ge0.1028j$, with at least $0.071$ to spare if $j=2$ and $2(0.071)$ if $j=3$. Hence
\[
 0.2056k+0.071(n_2+2n_3)\le4\pi-20\omega_0<1.5407 .
\]
There are at most $24$ contacts. So $k=6$, or $k=7$ with $n_3=0$ and $n_2\le1$.

\paragraph{Rhombi.}
Two faces sharing a noncontact side and having four contact sides on their boundary form a \emph{rhombus}. If $x$ is the dot of the common side, its angles are alternately $\varphi(x)$ and $2\psi(x)$. For $-0.171<x\le0.207$ both lie in $(1.62,2.17)$. Two adjacent angles have sum $\pi$ plus the area of one face, and by \eqref{eq:shellarea} this area is largest at $x=0$, where both angles are $\alpha_{\rm sq}$. Consequently
\[
 \text{sum of adjacent angles}\le 2\alpha_{\rm sq},\qquad
 \text{area of the rhombus}\le4\alpha_{\rm sq}-2\pi,
\]
with equality in either bound if and only if it is a square.

\paragraph{Seven noncontact edges and $n_2=1$.}
Let $jbc$ be the face with two noncontact sides $jb,jc$, of dots $x,y$. Since $n_1+2n_2=14$, twelve faces have just one noncontact side. If $x\le0.1$, then $\Delta(x,y,\frac12)\ge\Delta(0.1,0.207,\frac12)>0.325$, and the total is more than $0.325+12(0.1028)>1.5407$. So $x>0.1$, and likewise $y>0.1$. Nor can a rhombus have a triangulating diagonal with dot in $[-0.1,0.1]$. Both its faces would have $\Delta>0.12$ by \eqref{eq:shellarea} at the two ends, and $2(0.12)+10(0.1028)+0.2766>1.5407$. Its angles are therefore less than $1.78$ or greater than $2.04$.

The faces across $jb$ and $jc$ each have just one noncontact side. Together with $jbc$ they fill the angle $\psi(x)+\zeta(x,y,\frac12)+\psi(y)$ between two contacts at $j$. For $x,y$ in $[0.1,0.207]$ the outer terms lie in $(1.02,1.085)$ and the middle one in $(1.03,1.091)$, using
\[
 \frac{1/2-.207^2}{1-.1^2}
 \le \cos\zeta(x,y,\tfrac12)
 \le \frac{1/2-.1^2}{1-.207^2}.
\]
The sum is less than $2\pi$, so the bounding contacts are distinct. This leaves between $3.021$ and $3.214$ radians for the other regions at $j$, which are triangles and rhombi. A single region gives at most $2.17$ and three or more at least $3\alpha_0>3.69$. Two give at most $2\alpha_0<2.47$ or $\alpha_0+1.78<3.012$, or else at least $\alpha_0+2.04>3.27$ or $2(1.62)=3.24$. So $n_2=0$.

\paragraph{Seven rhombi.}
Now seven rhombi and six triangles fill the sphere. Two regions cannot fill a turn, so every point has three or four contacts. As there are $23$ contacts, two points have three and ten have four. At a point with three contacts all regions are rhombi, since $\alpha_0+2(2.17)<2\pi$, and each angle is greater than $2\pi-2(2.17)>\alpha_{\rm sq}$. Hence at each of its three neighbors the two rhombi along the common contact have angles less than $\alpha_{\rm sq}$. Such a neighbor has four contacts, and at most one triangle since $2\alpha_{\rm sq}+2\alpha_0=2\pi$. But a point with four contacts has at most two triangles, since $3\alpha_0+2.17<2\pi$. So the three neighbors and the other seven points with four contacts have at most $3+14=17$ triangle corners, while six triangles have $18$. This excludes $k=7$.

\paragraph{Six noncontact edges.}
Now every point has four contacts. Suppose that two noncontact edges at a point $j$ lie on a common face. Then the gap between two successive contacts at $j$ contains at least two end angles, each between a contact and a noncontact, and one angle between two noncontacts. An end angle is at least $\psi(-0.171)>0.8145$ if the opposite side is a contact. Otherwise its cosine is at most $1.5(0.207)/\sqrt{0.75(1-0.207^2)}<0.37$ and it is larger still. An angle between noncontacts has cosine at most $(0.5+0.207^2)/(1-0.207^2)$ and exceeds $0.9677$. But $2(0.8145)+0.9677>2.5904$, more than the gap.

Thus every noncontact side belongs to two faces having no other noncontact side. The sphere is divided into eight triangles and six rhombi. Their total area is at most $8\omega_0+6(4\alpha_{\rm sq}-2\pi)=4\pi$, so all six rhombi are squares. The angle sum at a point then requires two triangles and two squares.
\end{proof}

\subsection{Twelve contacts at every ball}\label{sub:Cons-twelve}
The hypothesis now holds throughout the packing, so that the tilings given by Theorem~\ref{thm:shell} at neighboring sites must agree on their common contacts.

\begin{theorem}\label{thm:barlow}
If every ball of a nonempty packing touches twelve others, the packing is a Barlow packing.
\end{theorem}

\begin{proof}
Let ${\vecpt v}$ be a center and take the directions to its twelve touching neighbors. By Corollary~\ref{cor:thirteen}(b), applied at each neighbor, every pair is at distance $2$ or more than $2h_0$, so the dot products are $\frac12$ or below $1-h_0^2/2<0.207$. Theorem~\ref{thm:shell} applies at every center.

\emph{Around a bond.} Let ${\vecpt v},{\vecpt w}$ be centers of touching balls. By Theorem~\ref{thm:shell} exactly four centers have distance $2$ from both. They lie on the circle of radius $\sqrt3$ about the midpoint of ${\vecpt v}{\vecpt w}$ in the plane perpendicular to ${\vecpt v}{\vecpt w}$, and the gaps between them are the angles at the direction of ${\vecpt w}$ in the tiling at ${\vecpt v}$. Two gaps are $\alpha_0$ and two are $\alpha_{\rm sq}=\pi-\alpha_0$, in some order (Figure~\ref{fig:circle}). Two of the four balls touch exactly when they are separated by one gap $\alpha_0$.

\emph{A layer.} For a triangle of three mutually touching balls, call a further center at distance $2$ from all three an \emph{apex}. There is at most one on each side of the plane of the triangle, above the centroid at height $\sqrt{8/3}$. On the circle about any edge of the triangle, the apices correspond to the gaps $\alpha_0$ next to the third corner.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x/\a in {0/250.53,7/289.47}{
\begin{scope}[xshift=\x cm]
\draw (0,0) circle(1.70);
\draw[densely dashed] (-2,0)--(2,0);
\fill (0,0) circle(1.4pt) node[below]{$\vecpt m$};
\foreach \t in {0,70.53,180,\a}{
 \draw (0,0)--(\t:1.70);
 \fill (\t:1.70) circle(2pt);}
\draw[very thick] (0:1.70)--(70.53:1.70);
\node[right] at (0:1.70){$\vecpt u$};
\node[left] at (180:1.70){$\vecpt u'$};
\node[above] at (70.53:1.70){apex};
\node at (34:.86){$\alpha_0$};
\node at (125:.96){$\alpha_{\rm sq}$};
\ifnum\x=0
 \draw[very thick] (180:1.70)--(\a:1.70);
 \node at (215:.86){$\alpha_0$};
 \node at (305:.96){$\alpha_{\rm sq}$};
 \node[below] at (\a:1.70){apex for $\vecpt u'$};
\else
 \draw[very thick] (0:1.70)--(\a:1.70);
 \node at (235:.96){$\alpha_{\rm sq}$};
 \node at (325:.86){$\alpha_0$};
 \node[below] at (\a:1.70){apex for $\vecpt u$};
\fi
\end{scope}}
\end{tikzpicture}
\caption{Common neighbors of a touching pair viewed along its bond. The third site $\vecpt u$ and its reflection $\vecpt u'$ are opposite on the circle about the midpoint $\vecpt m$. Thick chords mark contacts. With alternating gaps each triangle has one apex. With successive small gaps one has two apices and the other none.} \label{fig:circle}
\end{figure}

If the two gaps next to the third corner $\vecpt u$ differ, the triangle has one apex. If they are equal, it has two or none. Then the gaps in order from $\vecpt u$ are $\alpha_0,\alpha_{\rm sq},\alpha_{\rm sq},\alpha_0$ or $\alpha_{\rm sq},\alpha_0,\alpha_0,\alpha_{\rm sq}$. Since $\alpha_0+\alpha_{\rm sq}=\pi$, the reflection $\vecpt u'$ of $\vecpt u$ in the edge is a center and the adjacent gaps there have the other size. Thus a triangle with two apices or none has a reflection across each edge with none or two, respectively. This propagates to every triangle of the planar triangular lattice, by connectedness across edges.

Otherwise every triangle has one apex. The gaps around every bond then alternate, so $\vecpt u'$ is always present, and the lattice again results from any triangle. There is one, by Theorem~\ref{thm:shell}.

\emph{The stack.} Take a complete layer. Each of its edges has two opposite common neighbors in the layer. On each side of the layer the gaps between them add to $\pi$, so they are one $\alpha_0$ and one ${\alpha_{\rm sq}}$, and exactly one of the two triangles on the edge has an apex on that side. The triangles with an apex on a given side are therefore those of one orientation, since the adjacency graph of the triangles is connected. Their apices form the next layer. For lattice generators $\vecpt e,\vecpt f$ at angle $\pi/3$ the offset at each step is $\pm(\vecpt e+\vecpt f)/3$ modulo the lattice. Thus iterating in both directions produces a stack on the three translates $A,B,C$. Every point is within $\frac12\sqrt{8/3}$ of a layer plane and its projection is within $2/\sqrt3$ of a center in the plane. Hence it is within $\sqrt{2/3+4/3}=\sqrt2$ of a center, leaving no room for further centers.
\end{proof}

L.~Fejes T\'oth conjectured Theorem~\ref{thm:barlow} in 1969 \cite{FT69}. Hales proved it with computer assistance \cite{HalesFT,Hales12}. B\"or\"oczky and Szab\'o gave another proof \cite{BS}, which uses the computer-assisted solution of the Tammes problem for thirteen points by Musin and Tarasov \cite{MT13}. The proof here is different from theirs and rests on Theorem~\ref{thm:B}.

\subsection{Packings of maximal density}\label{sub:Cons-equality}

Maximal density forces most sites to have small deficits throughout large neighborhoods. In a limit all deficits vanish, and Theorem~\ref{thm:barlow} applies.

Packings $V_j$ \emph{converge} to a nonempty packing $V$ if $\dist_s(V_j,V)\to0$ for every $s$. A \emph{limit of a packing} is a nonempty limit of a sequence of its translates. I call the uniform upper density of Corollary~\ref{cor:density} the moving upper density. Maximal density means $\pi/\sqrt{18}$.

\begin{lemma}[Compactness and deficits]\label{lem:compact}
Every sequence of packings containing the origin has a subsequence converging to a packing containing the origin. If $V_j\to V$, then each $\vecpt v\in V$ is a limit of sites $\vecpt v_j\in V_j$ with $d_{V_j}(\vecpt v_j)\to d_V(\vecpt v)$. A nonempty packing is a Barlow packing if and only if all its deficits vanish. Nonempty limits of sequences of Barlow packings are Barlow packings.
\end{lemma}
\begin{proof}
For the first assertion the distance functions are $1$-Lipschitz and vanish at the origin. By Arzel\`a--Ascoli and a diagonal choice, a subsequence converges uniformly on bounded sets to a $1$-Lipschitz function $g$. Every zero of $g$ is a limit of sites and every accumulation point of sites is a zero, so the zero set $W$ is a packing. The Lipschitz bound gives $g(\vecpt z)\le\dist(\vecpt z,W)$. Conversely sites nearest to $\vecpt z$ stay bounded and accumulate at a zero at distance $g(\vecpt z)$, so $g=\dist(\cdot,W)$.

If $V_j\to V$, take a closed ball about $\vecpt v\in V$ of radius greater than $2h_0$, with boundary avoiding $V$. Each of the finitely many sites inside has a unique nearby site of $V_j$ for large $j$ by convergence and separation. Any extra sites would have a subsequential limit in this ball and hence in $V$, contradicting separation. As the weight is continuous and vanishes at and beyond the cutoff, the deficits converge.

Vanishing deficits mean twelve contacts at every site by Theorem~\ref{thm:B}, and then Theorem~\ref{thm:barlow} applies. Conversely each ball of a Barlow packing touches six others in its layer and three in each adjacent layer. The last assertion follows by convergence of the deficits.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:layers}]
Call a center exceptional if no Barlow packing $W$ has the stated property. If the first assertion fails for some $s,a$, take $b=1/j$ and $r_0=j$. This gives packings $V_j$ and balls $B_j$ of radii $r_j\to\infty$ such that more than $a\,\#V_j'$ centers in $V_j':=V_j\cap B_j$ are exceptional. The finite-window bound in the proof of Corollary~\ref{cor:density} is uniform in the packing, so the occupied fractions tend to $\pi/\sqrt{18}$. Since $d_{V_j}\le d_{V_j'}$ on $V_j'$, Theorem~\ref{thm:B} and \eqref{eq:B} give
\begin{equation}\label{eq:deficitsum}
 0\le\pi\ce\sum_{\vecpt v\in V_j'}d_{V_j}(\vecpt v)
 \le \tfrac{4\pi}3(r_j+\sqrt2)^3-4\sqrt2\,\#V_j'.
\end{equation}
The occupied volume differs from $(4\pi/3)\#V_j'$ only through centers within distance one of the boundary of $B_j$. Their disjoint unit-ball interiors fit in a shell of volume $O(r_j^2)$. Hence $\#V_j'/\vol B_j\to1/(4\sqrt2)$ and the mean deficit tends to zero.

Fix an integer $l\ge1$. The proportion of centers in $V_j'$ of deficit greater than $1/l$ tends to zero, and each of them lies within $l$ of at most $(l+1)^3$ centers by disjointness of the unit-ball interiors. The proportion of centers within $l$ of the boundary also tends to zero. So for some $j=j(l)\ge l$ there is an exceptional center $\vecpt v_l$ such that $V_{j(l)}$ has deficits at most $1/l$ throughout $B(l,\vecpt v_l)$. By Lemma~\ref{lem:compact} a subsequence of $V_{j(l)}-\vecpt v_l$ converges to a packing with vanishing deficits, hence to a Barlow packing $W$. Along this subsequence one eventually has $\dist_s(V_{j(l)}-\vecpt v_l,W)<a$, a contradiction.

In a periodic packing of maximal density the same argument gives vanishing mean deficit on growing balls. This mean tends to the mean over one period, since only $O(r^2)$ fundamental cells meet the boundary. Thus every deficit is zero and the packing is a Barlow packing. Conversely the layer lattice has area $2\sqrt3$ per center. Prisms of height $\sqrt{8/3}$ over its fundamental regions divide space into pieces of volume $4\sqrt2$ and bounded diameter, one per center. Hence every Barlow packing has density $\pi/\sqrt{18}$ uniformly in the center of the window.
\end{proof}

\begin{theorem}\label{thm:equality}
A packing has moving upper density $\pi/\sqrt{18}$ if and only if one of its limits is a Barlow packing.
\end{theorem}
\begin{proof}
If the moving upper density of $V$ is maximal, Corollary~\ref{cor:layers} with $s=j$ and $a=1/(j+1)$ gives centers $\vecpt v_j\in V$ and Barlow packings $W_j$ with $\dist_j(V-\vecpt v_j,W_j)<1/j$. By Lemma~\ref{lem:compact} a subsequence of $V-\vecpt v_j$ converges. The corresponding $W_j$ have the same limit, which is therefore a Barlow packing.

Conversely let translates of $V$ converge to a Barlow packing $W$. For fixed $r$ the fractions of $B(r,\vecpt0)$ that they occupy tend to that of $W$. Indeed the indicators of the occupied sets converge except where $\dist(\cdot,W)=1$, a null set. So some window of radius $r$ in $V$ has occupied fraction at least that of $W$ less $1/r$. Let $r\to\infty$ and use Corollary~\ref{cor:density} for the upper bound.
\end{proof}

Kuperberg \cite{Kuperberg} studies notions of a densest packing that are stricter than density. A packing $V$ is \emph{uniformly recurrent} if $V$ is a limit of each of its limits. It is \emph{weakly recurrent among packings of maximal density} if it is a limit, in the sense of convergence above, of uniformly recurrent packings of density $\pi/\sqrt{18}$. He writes that it seems likely that the sphere packings with this property are exactly the Barlow packings \cite[Example~8]{Kuperberg}.

\begin{corollary}\label{cor:recurrent}
A packing of unit balls in $\mathbb R^3$ is weakly recurrent among packings of maximal density if and only if it is a Barlow packing.
\end{corollary}

\begin{proof}
Let $V$ be uniformly recurrent of density $\pi/\sqrt{18}$. Its moving upper density is then maximal, so by Theorem~\ref{thm:equality} it has a limit $W$ that is a Barlow packing. Since $V$ is a limit of $W$, it is a Barlow packing by Lemma~\ref{lem:compact}, and so is every limit of such packings.

Conversely let $W$ be a Barlow packing. For $j\ge1$ take the word of letters $A,B,C$ of its layers numbered from $-j$ to $j$. If its first and last letters agree, append a different letter. Repeating the word periodically gives a Barlow packing $W_j$ that agrees with $W$ in the layers from $-j$ to $j$, so $W_j\to W$. It is periodic under the layer lattice and a vertical translation. The limits of a periodic packing are its translates, since the translation vectors may be reduced modulo the periods and then have a convergent subsequence. So $W_j$ is uniformly recurrent, and its density is $\pi/\sqrt{18}$.
\end{proof}

\appendix
\setlength{\arraycolsep}{3pt}

\section{Proof of the cell inequality}\label{app:cells}

\subsection{Reducing the cell inequality to edge lengths}\label{app:norm}\label{apx:bond}
I prove Lemma~\ref{lem:cell-claim} for the claims as stated, including the two different claims on a pair of opposite critical bonds. Types one and two have already been treated. For type three I cut the pyramid along its height. For type four I divide the score less the claims by six times the volume. I will compare the result with its chords in squared edge lengths, with explicit error bounds where needed.

Use ordinary volume units in the proof. Set
\[
 G=g_X,\qquad k_1=2\cw,\qquad k_2=\ce,\qquad \rho=.00815 .
\]
The angle at a bond $e$ is abbreviated to $\theta_e$. In particular $1.28862138<k_1<1.28862139$ and $.06471751<k_2<.06471752$. All the endpoint evaluations below can be made with the rational bounds of Section~\ref{num:round}.

\paragraph{The pyramid.}
Let $c_X$ be the number of critical sides of its base. I show that $G\ge0$ when $c_X=0$ and $G\ge c_X\rho\theta_e$ for each critical side $e$ otherwise. Summing the latter inequalities and dividing by $c_X$ gives the required inequality.

Here all side parameters are half-lengths. Put $\ell=h_-$ and $u=h_+$.

\emph{One side at a time.} The base is a triangle of sites with circumradius $r<\sqrt2$, and its apex has height $H=\sqrt{2-r^2}$ above the circumcenter. All sides of the base lie in $[2,2\sqrt2)$, so the triangle is acute. Consider a side of half-length $x$ opposite the angle $\alpha$, so $x=r\sin\alpha$, and put $y=\sqrt{r^2-x^2}$. Cut the pyramid by the planes through its height and the corners and midpoints of the base. The two pieces at the side contribute
\begin{equation}\label{eq:pyramid}
  H\,p_x(r)=\frac{xyH}3-k_1\omega+k_2f(x)\theta,\qquad\theta=\arctan\frac Hy,\qquad\tan\frac\omega2=\frac{yH}{(r+x)(\sqrt2+r)} .
  \end{equation}
Here $\omega$ is the solid angle of either piece at its base corner. Indeed its spherical triangle has perpendicular legs $\arctan(y/x)$ and $\arctan(H/r)$. The tangent of half its area is the product of the half-angle tangents, by the spherical cosine rule and the addition formula. The score is the sum over the three sides. Since the other two half-lengths are at least $1$, $r\ge r_x=2/\sqrt{4-x^2}$, with equality if both are $1$, by monotonicity of the acute circumradius as in Lemma~\ref{lem:gap}. For the differentiations below, taking the cosine in \eqref{eq:pyramid} gives
\[
 \cos\omega=\frac{r^2+\sqrt2x}{r(\sqrt2+x)},\qquad
 \partial_r\omega=\frac{\sqrt2x-r^2}{ryH},\qquad
 \partial_x\omega=-\frac H{y(\sqrt2+x)}.
\]

\emph{Fixed base circle.} On the feasible range $r\ge r_x$ on each side of $x=1.26$, $p_x$ is concave in $\alpha$. With $q=2-x^2$ and $1_{x<1.26}$ equal to $1$ or $0$ according to the side,
\[
  \frac1{xy}\frac{d^2p_x}{d\alpha^2}=-\frac43-\frac{k_1}{x(\sqrt2+x)^2}+1_{x<1.26}\,\frac{k_2}{0.26}\Big(\frac\theta{Hy}-\frac2q+\frac{(1.26-x)(2+x^2)}{x\,q^2}\Big).
\]
Here $\theta/(Hy)=\int_0^1(y^2+t^2H^2)^{-1}dt\le\frac2{3y^2}+\frac1{3q}$ by convexity in $t^2$, and $y^2\ge q^2/(2+q)$ by $r\ge r_x$. With $q_0=2-1.26^2$ one has $(1.26-x)(2+x^2)/x\le\frac{3}{2.26}(q-q_0)$. So the bracket is at most $\big(\frac43-q+\frac3{2.26}(q-q_0)\big)/q^2$. This decreases in $q\ge q_0$ and is below $5.42$ at $q_0$, so the right side is negative.

\emph{Fixed side.} For $r\ge r_\ell$, $p_x$ increases with $r$. Indeed $\frac{d\theta}{dr}=-\frac r{yH}$, and \eqref{eq:pyramid} with $\omega\le2\tan\frac\omega2$ and $\theta\ge\sin\theta$ gives
\[
  \frac yr\frac{dp_x}{dr}\ \ge\ \frac x3-k_1\frac{x(\sqrt2+2r)/r^2-1}{(\sqrt2+r)^2}-\frac{k_2f(x)}{q(1+y/\sqrt q)}.
\]
The positive fraction after $k_1$ decreases in $r$. Use $f(x)/q\le\max(0,1-1.8(x-1))$ by multiplication. At $r_\ell$ this gives the lower bound $\frac x3-0.44x+0.178-k_2\max(0,1-1.8(x-1))$, which is positive. At the ends, using $p_1(\sqrt2)=1/3-k_1/(\sqrt2(\sqrt2+1))+k_2$ by continuity,
\[
  p_\ell(r)\ge p_\ell(r_\ell)>0.02073>0.02063>p_1(r)\ge p_1(r_\ell)>0.0003 ,
\]
so by concavity $p_x\ge p_1>0$ for $1\le x\le\ell$. For $x\ge\ell$ drop the term with $f$ to get $p_x\ge y\big(\frac x3-\frac{k_1}{x(\sqrt2+x)}\big)>0$. Hence $G\ge0$ if $r\ge r_\ell$.

\emph{Two contacts.} Write $G_*(x)$ for the score on a base with half-lengths $1,1,x$. Put $h=\sqrt{2-x^2}$, so the volume is $\sqrt2 xh/3$. The angles at sides of half-length $x,1$ are respectively $\psi=\arctan(\sqrt2/h)$ and $\eta=\arctan(\sqrt2 h/x)$. Their derivatives are $x,-2$ times $\sqrt2/(h(4-x^2))$. Differentiating $G_*(x)=H(p_x(r_x)+2p_1(r_x))$ with $H=\sqrt{2-r_x^2}$ now gives, for $j=0,\rho$,
\[
  \begin{aligned}
  \frac{h(4-x^2)}{\sqrt2}\,\frac d{dx}(G_*-j\psi)={}&\tfrac23(1-x^2)(4-x^2)+(4-2\sqrt2)k_1-k_1x\Big(1-\frac x{\sqrt2}\Big)-4k_2\\
  &+k_2xf(x)-jx-1_{x<1.26}\,\frac{k_2}{0.26\sqrt2}\,h(4-x^2)\psi .
  \end{aligned}
\]
The right side decreases on both $[1,1.26]$ and $[1.26,u]$. The first term has derivative $\frac43x(2x^2-5)$ below $-3.06$ and $-2.4$ respectively. The third term adds at most $1.14$, and only the last can add anything further. On the first interval it adds at most $1.31$, since
\[
 -(h(4-x^2)\psi)'=\bigl(x(4-x^2)/h+2xh\bigr)\psi-\sqrt2 x,
 \qquad 2xh\le2,\quad \psi<1.15,
\]
and $x(4-x^2)/h$ increases. Thus $G_*-j\psi$ has its minimum at an end of each subinterval within a branch. Eight pyramids with $x=1$ form a regular octahedron, hence $G_*(1)=0$. At $\ell,1.26,u$ the values of $G_*-\rho\psi$ exceed $.0042,.00003,.0037$, respectively. It follows that $G_*\ge0$ on $[1,\ell]$ and $G_*\ge\rho\psi$ on $[\ell,u]$.

\emph{Conclusion for type three.} If $r<r_\ell$, every half-length is at most $t=2\sqrt{1-1/r^2}<\ell$ by $r\ge r_x$. For $t=1$ one has $G=G_*(1)$. Otherwise sum the chord bound on $p_x$ between the angles for $1$ and $t$. Both the given angles and those for $1,1,t$ sum to $\pi$, so $G\ge G_*(t)\ge0$.

It is already known that $G\ge0$ for $r\ge r_\ell$. Fix a critical side $x$. If both other half-lengths are below $\ell$, then $c_X=1$ and
\[
 G/\theta\ge(p_x+2p_1)H/\theta .
\]
Both factors increase in $r$, since $H/\theta=\sqrt{2-x^2}\,\sin\theta/\theta$. At $r=r_x$ the product is $G_*(x)/\psi\ge\rho$.

If any second half-length is at least $\ell$, the third is smaller, since $\arcsin(\ell/\sqrt2)>\pi/3$. Monotonicity in the sides gives $r\ge2\ell^2/\sqrt{4\ell^2-1}>r_u$. At this lower endpoint $p_1>.0093$ and $p_x>.0225$ on $[\ell,u]$ by concavity and the three values at $\ell,1.26,u$. Each critical side contributes at least $.0225 H$, the short side at least $.0093 H$, and any remaining side a nonnegative amount. Thus $c_X\le2$ and
\[
  \frac{G}{c_X\theta}\ \ge\ \Big(0.0225+\frac{0.0093}2\Big)\frac H\theta\ \ge\ 0.02715\cdot\frac2\pi\sqrt{2-u^2}\ >\ \rho .
\]

\subsection{Four contacts and the claims at opposite bonds}\label{app:boxes}
From now on use full lengths and set
\[
 L=2h_-=2.4635,\qquad P=2h_0=2.52,\qquad U=2h_+=2.6508,\qquad
 R=\sqrt8,\qquad T=2.726 .
\]
\emph{Which edges can be long?} The circumradius $c$ is below $\sqrt2$. The unit vectors from the circumcenter to the ends of an edge of length $i$ have scalar product $1-\frac{i^2}{2c^2}\le-d(i)$, where $d(i)=\frac{i^2}4-1\ge0$. Since $d(L)>\frac12$, the square of the sum of three or four of these vectors would be negative for a triangle of long edges or for four long edges. So neither occurs. For a face with edges $i,j,k$ the Gram determinant gives
\begin{equation}\label{eq:trianglelong}
  d(i)^2+d(j)^2+d(k)^2+2d(i)d(j)d(k)\le1 .
  \end{equation}
Consequently two edges above $U$ cannot meet, since $2d(U)^2>1$. An edge meeting a long edge is shorter than $T$. These facts give the following division. The long edges form a matching, or there are exactly two that meet, or there are three in a star or a path.

In a type-four cell the sum of the solid angles is twice the sum of the dihedrals less $4\pi$, by spherical excess. Write $V_X$ for the volume. Thus
\begin{equation}\label{eq:tetra-score}
 G=V_X+2\pi k_1-\sum_e c(|e|)\theta_e,\qquad
 c(i)=k_1-m\pos{P-i},\quad m=k_2/.52,\quad \alpha=k_1-mP .
\end{equation}
If all spokes are $2$, the edges $x$ and $z$ are perpendicular, and with $h=\sqrt{16-x^2-z^2}$ the angles at $x$ and $z$ and the score are
\begin{equation}\label{eq:G0}
  \begin{gathered}
  t(x,z)=2\arctan\frac zh,\qquad t(z,x)=2\arctan\frac xh,\\
  G_0(x,z)=\frac{xzh}{12}+2\pi k_1-c(x)\,t(x,z)-c(z)\,t(z,x)-4c(2)\arctan\frac{4h}{xz} .
  \end{gathered}
  \end{equation}
For the original tetrahedron $\theta_x\le t(x,z)$. Indeed the other two corners project to the edge $x$ between its ends, and their distance from its axis is at least $\sqrt{4-x^2/4}$. So $z^2\ge(16-x^2)\sin^2\frac{\theta_x}2$, with equality for four spokes of length two.

After division by volume, a change in a single squared edge length admits a chord bound. On the short side of the cutoff $P$ this is concavity. On the long side I give an explicit error, often zero. Thus one can reduce the score inequality to a few families of endpoint values.

For endpoint calculations one determinant gives all six angles. With vertices $v_0,\ldots,v_3$, group the squared lengths in the order $(01,23),(02,13),(03,12)$. Let $A,B,C$ be the sums in these pairs, and $a,b,c$ the differences, first minus second. Form
\[
 M=\begin{pmatrix}
 B+C-A&c&b\\ c&C+A-B&a\\ b&a&A+B-C
 \end{pmatrix},\qquad D=\operatorname{adj}M .
\]
Then, writing $|ij|$ for edge length,
\begin{equation}\label{eq:edge-eval}
 4w=24V_X=\sqrt{\det M},\qquad
 16w\,|ij|\cot\theta_{ij}=D_{22}+D_{33}-D_{11}\mp2D_{23}
\end{equation}
for $ij=01,23$ respectively, and cyclically for the other pairs. Indeed $M$ is the Gram matrix of $v_0+v_1-v_2-v_3$ and its two cyclic companions, with determinant $(4w)^2$. Differentiating in the square opposite $ij$ gives the cofactor expression. The derivative of $w^2$ is $|ij|w\cot\theta_{ij}$, since with the other five lengths fixed $w=|ij|hh'\sin\theta_{ij}$ and the opposite square is $\text{constant}-2hh'\cos\theta_{ij}$, where $h,h'$ are the two distances to the line of $ij$.

For a short rational evaluation of all these angles use $\theta=\pi/2-\arctan(\cot\theta)$. By oddness and reciprocation reduce the arctangent argument to $0\le q\le1$. For $\gamma=\arctan(1/5)$ take the nearest multiple $j\gamma$ to $\arctan q$, so that
\[
 t_j=\tan(j\gamma)=0,\tfrac15,\tfrac5{12},\tfrac{37}{55},\tfrac{120}{119}
 \quad(j=0,\dots,4),\qquad
 r=\frac{q-t_j}{1+qt_j},\qquad |r|<\tfrac1{10}.
\]
Indeed $4\gamma>\pi/4$ and $\tan(\gamma/2)<1/10$. Any $j$ giving this bound works. The single formula
\begin{equation}\label{eq:shortatan}
 \arctan q=j\gamma+\frac{r(105+55r^2)}{105+90r^2+9r^4}+\varepsilon,
 \qquad |\varepsilon|<6\cdot10^{-12}
\end{equation}
suffices here. The derivative of $\arctan r$ less the rational term is $576r^8/((1+r^2)(105+90r^2+9r^4)^2)$. Use $.19739555984988<\gamma<.19739555984989$ from the series in Section~\ref{arithmetic}.

\subsection{One moving edge}\label{app:oneedge}
In this subsection I allow tetrahedra that need not be cells. Every choice of six squares in $[4,8)$ gives a nondegenerate tetrahedron. Indeed let $a_i$ be real numbers of sum zero, not all zero, and put $a=\sum_i\pos{a_i}$. The sum of $a_ia_j$ over like-sign pairs is $a^2-\frac12\sum a_i^2\le a^2/2$ by Cauchy's inequality, so the form of squared distances satisfies
\[
 -\sum_{i<j}a_ia_js_{ij}\ge\bigl(4-\tfrac12\max s_{ij}\bigr)a^2>0 .
\]

With one vertex as origin this positive definite form is the Gram form. Let $A,B,C,D$ be the vertices and name the edges
\[
 p=AB,\quad b=CD,\quad x=AC,\quad z=BD,\quad a=AD,\quad q=BC .
\]
The opposite pairs are $(p,b)$, $(x,z)$ and $(a,q)$. Let $f=\sum_e(A_e\theta_e+B_e)$ be a sum of claims, one line for some of the edges and possibly a constant. Put $w=6V_X$ and
\[
 \Phi=\frac{G-f}w,\qquad \beta=\sum_eB_e,\qquad g(y)=\tfrac m2\pos{P-y},
\]
\[
 \nu_I=-\frac\beta{2\pi}-\frac12\sum_{e\ni I}A_e,\qquad
 \nu_{ee'}=-\frac\beta{2\pi}-\frac12(A_e+A_{e'})
\]
for a vertex $I$ and an opposite pair $e,e'$. Here $.062228<\frac m2<.062230$, so $g(2)<.03236$, $g(2.2)<.01992$, $g(L)<.00352$ and $\frac m2P<.15682$. For lengths with $S=\frac14(x^2+z^2)<4$ define
\begin{equation}\label{eq:pairload}
 H(S)=\frac{192(4-S)^3}{(8-S)^2(48+7S)},\qquad
 \Pi_\nu(x,z)=\frac{\pos{g(x)+g(z)+\nu}}{H(S)} .
\end{equation}
For a vertex $I\in\{A,B\}$ let $y,y'$ be the two edges at $I$ other than $p$ and define its \emph{load}
\begin{equation}\label{eq:load}
 \ell_I=\tfrac m2P\,1_{p\le P}+g(y)+g(y')+\nu_I+\Pi_{\nu_{xz}}(x,z)+\Pi_{\nu_{aq}}(a,q).
\end{equation}

\begin{lemma}[One moving edge]\label{lem:oneedge}
Let all edges lie in $[2,R)$. Fix all edges except $p$. Suppose $\ell_A,\ell_B<\cw$ and $\nu_C,\nu_D<.1$.
\begin{enumerate}
\item On $2\le p\le P$, if $g(b)+\nu_{pb}\le\frac m2(\sqrt{16-b^2}-P)$, then $\Phi$ is concave in $p^2$.
\item On $P\le p_0\le p\le p_1<R$ put $c=\pos{g(b)+\nu_{pb}}$, $d=16-b^2$ and $d_i=d-p_i^2$. Then $\Phi$ is at least the smaller of its endpoint values less
\begin{equation}\label{eq:loss}
 E=\frac{8c\eta}{\sqrt d}
 \left(\frac1{\sqrt{d_1}}-\frac1{\sqrt{d_0}}\right)^2,
 \qquad \eta=\sqrt{\frac{d_0}{d_0+b^2}}.
\end{equation}
In particular $\Phi$ is concave in $p^2$ if $c=0$.
\end{enumerate}
One may omit any of the terms $2g(|e|)\theta_e$ from $G$. If the term at $p$ is omitted, use part~2 on the whole range $2\le p<R$. The original values of $g$ in the hypotheses and bounds still suffice.
\end{lemma}
\begin{proof}
\emph{Regions.} For $\sum a_i=0$ let $Q(a)=|\sum a_iv_i|^2=-\sum_{i<j}a_ia_js_{ij}$, where $v_i$ are the vertices. Using any three $a_i$ as coordinates, the substitution $\sum a_iv_i$ has Jacobian $w$, so a cone of vectors $\sum a_iv_i$ of solid angle $\Omega$ corresponds to a cone of coefficients $a$ in which $\{Q<1\}$ has volume $\Omega/(3w)$. Divide the coefficients up to sign according to their signs. Let $T_i$ be $3$ times the volume of $\{Q<1\}$ where the sign of $a_i$ differs from the other three, and let $Q_{ij}=Q_{kl}$ be the same quantity where $a_i,a_j$ have one sign and $a_k,a_l$ the other, in each case for one of the two opposite cones. For the wedge at $ij$, take $a_k,a_l>0$. Its three regions give the middle identity below. Thus
\[
 \frac{\omega_i}w=T_i,\qquad \frac{2\theta_{ij}}w=T_i+T_j+Q_{ij},\qquad
 \frac{2\pi}w=\sum_iT_i+\sum Q ,
\]
where the last sum is over the three pairs of opposite edges. By \eqref{eq:tetra-score} and $\sum_i\omega_i=2\sum_e\theta_e-4\pi$,
\begin{equation}\label{eq:regions}
 \Phi=\frac16-\sum_i\Bigl(\cw-\nu_i-\sum_{e\ni i}g(|e|)\Bigr)T_i
 +\sum_{(e,e')}\bigl(g(|e|)+g(|e'|)+\nu_{ee'}\bigr)Q_e .
\end{equation}
Let a dot denote $d/ds$ with $s=p^2$. Since $Q(a)$ is affine in $s$ and each region's quantity is a multiple of $\int e^{-Q(a)}da$ over it, the region integrals are jointly convex in the squared lengths and all $\ddot T_i,\ddot Q_e$ are positive. Differentiation under the integral follows from Gaussian domination on compact subintervals of the positive definite domain. For an omitted term set the corresponding $g$ to zero in \eqref{eq:regions}. At $C$ and $D$ the coefficient in \eqref{eq:regions} has $\cw-\nu_i-3g(2)>0$. Those two terms thus have nonpositive second derivative. I bound the positive contributions to $\ddot\Phi$ using $\ddot T_A$ and $\ddot T_B$.

\emph{The moving edge itself.} Let $Y$ run over $CD$, put $\alpha=|AY|$, $\alpha'=|BY|$, $\sigma=\alpha+\alpha'$, $\delta=\alpha-\alpha'$, and let $\rho$ be the squared distance of $Y$ from the line $AB$. In the coordinates $(Y,r)$ with the second point $(1-r)A+rB$ on that line, the region of $Q_p$ is $0<r<1$ and those of $T_A,T_B$ are $r<0$ and $r>1$. With $c(r)$ the squared distance of the two points, $Q(a)$ is $c(r)$ times the square of a scale factor $u$. The Jacobian $u^2$ gives $c(r)^{-3/2}$ after radial integration and multiplication by three. Hence $Q_p$ and $X=T_A+T_B+Q_p$ are the integrals over $Y$, in the affine parameter of $CD$, of
\[
 \int_0^1\!\frac{dr}{c^{3/2}}=\frac{2\sigma}{\alpha\alpha'(\sigma^2-s)},\qquad
 \int_{-\infty}^{\infty}\!\frac{dr}{c^{3/2}}=\frac2{p\rho},\qquad
 \rho=\frac{\alpha^2+\alpha'^2}2-\frac s4-\frac{\sigma^2\delta^2}{4s}.
\]
Partial fractions give the following comparison.
\[
 \frac2\rho=
 \frac8{\sigma^2-\delta^2}
 \left(\frac{\sigma^2}{\sigma^2-s}+\frac{\delta^2}{s-\delta^2}\right)
 =\sigma\int_0^1\!\frac{dr}{c^{3/2}}
    +\frac{8\delta^2}{(\sigma^2-\delta^2)(s-\delta^2)} .
\]
The last term is convex in $s$, so
\begin{equation}\label{eq:own}
 \frac{d^2}{ds^2}\frac2\rho\ \ge\ \sigma\,\frac{d^2}{ds^2}\int_0^1\frac{dr}{c^{3/2}}.
\end{equation}
Since $|AC|,|AD|\ge2$ one has $|AY|^2\ge4-b^2/4$, and the same holds for $B$. So $\sigma\ge\sqrt{16-b^2}$, and integration gives $(pX)^{\cdot\cdot}\ge\sqrt{16-b^2}\,\ddot Q_p$. In part~1 the term of $p$ in \eqref{eq:regions} is $\frac m2(P-p)X$, whence
\[
 \frac m2\bigl((P-p)X\bigr)^{\cdot\cdot}\le
 \frac m2P(\ddot T_A+\ddot T_B)+\frac m2\bigl(P-\sqrt{16-b^2}\bigr)\ddot Q_p .
\]
Together with the coefficient $g(b)+\nu_{pb}$ the coefficient of $\ddot Q_p$ is at most zero in part~1. In part~2 the term of $p$ is absent. To bound $\ddot Q_p$ I keep the position of $Y$. At affine parameter $u$ on $CD$, put $v=|2u-1|$. Then
\[
  \alpha^2,\alpha'^2\ge4-b^2u(1-u)=(d+b^2v^2)/4.
\]
Differentiating the first integral for $Q_p$ twice gives
\begin{equation}\label{eq:innerbound}
 \ddot Q_p\le\int_0^1\frac{16\,dv}{\sqrt d(d-s+b^2v^2)^3}
 \le\frac{16\eta}{\sqrt d(d-s)^3}.
\end{equation}
Indeed $d-s\le d_0$, and $\int_0^1(1+b^2v^2/d_0)^{-3/2}\,dv=\eta$.

\emph{The other two pairs.} Consider $Q_x=Q_z$. Let $Y$ run over $BD$ and take the points $(1-r)A+rC$ on the line $AC$. Now
\[
 c(r)=(1-r)|AY|^2+r|CY|^2-x^2r(1-r),
\]
the region of $Q_x$ is $0<r<1$ and $r<0$ belongs to $T_A$. Only $|AY|^2$ depends on $s$, affinely with slope equal to the barycentric coefficient of $B$ in $Y$. So compare, for fixed $Y$, the integrals of $(1-r)^2c^{-7/2}$ over the two ranges. Both $|AY|^2$ and $|CY|^2$ are at least $D_0=4-\frac{z^2}4$. I claim
\begin{equation}\label{eq:tail}
 \int_0^1(1-r)^2c^{-7/2}dr\le\Lambda(\delta)
 \int_{-\infty}^0(1-r)^2c^{-7/2}dr,\qquad
 \Lambda(\delta)=\frac{19-13\delta}{12\delta^3},\quad
 \delta=1-\frac{x^2}{4D_0}.
\end{equation}
Thus $\ddot Q_x\le\Lambda(\delta)\ddot T_A$ and, exchanging $AC$ with $BD$, $\ddot Q_x\le\Lambda(\delta')\ddot T_B$, with $\delta'=(4-S)/(4-x^2/4)$. Since $1/\Lambda((4-S)/r)$ is proportional to $1/(r^2(19r-13(4-S)))$, it is convex for $r\ge4-S$. Averaging $4-z^2/4$ and $4-x^2/4$ gives
\[
 \ddot T_A+\ddot T_B\ge
 \left(\frac1{\Lambda(\delta)}+\frac1{\Lambda(\delta')}\right)\ddot Q_x
 \ge\frac{2\ddot Q_x}{\Lambda((4-S)/(4-S/2))}=H(S)\ddot Q_x .
\]
This is the factor in \eqref{eq:pairload}. Therefore the second derivative of $\Phi$ is at most $(\ell_A-\cw)\ddot T_A+(\ell_B-\cw)\ddot T_B$, plus $c\,\ddot Q_p$ in part~2. This proves part~1. In part~2, \eqref{eq:innerbound} implies that $\Phi-8c\eta/(\sqrt d(d-s))$ is concave. With $s_i=p_i^2$, $s=(1-t)s_0+ts_1$, this gives
\begin{equation}\label{eq:parabolic}
 \Phi(s)\ge (1-t)\Phi(s_0)+t\Phi(s_1)-
 \frac{K t(1-t)}{(1-t)d_0+t d_1},\qquad
 K=\frac{8c\eta(s_1-s_0)^2}{\sqrt d\,d_0d_1}.
\end{equation}
The last fraction has maximum $K/(\sqrt{d_0}+\sqrt{d_1})^2=E$. In general, if $\Phi(s_i)\ge u_i\ge0$, then $\Phi\ge0$ whenever
\begin{equation}\label{eq:chord-ends}
 K\le(\sqrt{u_0d_1}+\sqrt{u_1d_0})^2,
\end{equation}
by Cauchy's inequality on the product of the two affine interpolants.

\emph{Proof of \eqref{eq:tail}.} Increasing $|CY|^2$ increases $c$ on the middle interval and decreases it on the left tail, so one may lower $|CY|^2$ to $D_0$. The new $c$ is positive on both intervals, since $D_0>x^2/4$. Scale squared distances by $D_0$ and write
\[
 u=|AY|/\sqrt{D_0}\in[1,2],\qquad v=x/\sqrt{D_0}\in[2/\sqrt3,2),\qquad t=1-r .
\]
Thus $c=1+(u^2-1-v^2)t+v^2t^2$. The integrals of $c^{-3/2}$ over $[0,1]$ and $[1,\infty)$ in $t$ are respectively
\[
 \frac{2(u+1)}{u((u+1)^2-v^2)},\qquad
 \frac2{u((u+v)^2-1)} .
\]
Differentiate both twice in $u^2$ to insert the common factor $\frac{15}4t^2 c^{-2}$. Their new ratio, multiplied by $(1-v^2/4)^3$, is
\[
 F(u,v)=\left(1-\frac{v^2}4\right)^3
 \left(\frac{u+v-1}{u+1-v}\right)^3\frac{N}{D},
\]
\[
\begin{aligned}
 N&=8u^5+33u^4+54u^3+(44-12v^2)u^2+18(1-v^2)u+3(v^2-1)^2,\\
 D&=15u^4+42vu^3+(42v^2-10)u^2+18v(v^2-1)u+3(v^2-1)^2.
\end{aligned}
\]
For fixed $v$, $F_u$ has the opposite sign to
\[
 -5u^4+(12v-20)u^3+2(v+1)(14v-15)u^2
       +5(v-1)(v+1)^2(4u+v+1).
\]
Indeed the omitted positive factor is $24u^4(u+v-1)^2(u+v+1)^2(1-v^2/4)^3/((u+1-v)^4D^2)$. The polynomial has one sign change, hence one positive root, a minimum of $F$. One needs only $u=1,2$.

At $u=2$ one has $N/D<5/3$, since $N$ decreases and $D$ increases with $v$ from $v=1.15$ onward. Also $(4-v^2)(1+v)/(4(3-v))<4/5$, as after clearing denominators the difference has sign $(5v+15)(v-1)^2-11(v-1)+2>0$. Thus $F(2,v)<(5/3)(4/5)^3<1/2+13v^2/48$. At $u=1$ put $y=v^2$. Since $D=3v(v+2)^3+8$,
\[
 192F(1,v)\le y(160-36y+3y^2)
   =96+52y-3(8-y)(y-2)^2\le 96+52y .
\]
This is exactly the bound $F\le(19-13\delta)/12$ needed in \eqref{eq:tail}.
\end{proof}

\paragraph{Applying the chord bound.}
To prove $G\ge f$ one may now move edges successively to interval ends. The final $(G-f)/w$ must cover the \emph{sum} of the errors \eqref{eq:loss} along the branch. I keep the original designation of edges and the chosen claims during a move, even at an endpoint shared by two intervals. At any stage one may strengthen a claim provided the stronger inequality holds there.

Here are the checks on \eqref{eq:load}. Call an edge marked if it carries a decreasing line, denoted in ordinary units by
\[
 \lambda_e=.07835-.06\theta_e,\qquad
 \mu_e=.03175-.015\theta_e.
\]
I use only constants, one or two adjacent $\lambda$'s, or one or two opposite $\mu$'s. An added constant is nonnegative, and a constant alone may be as low as $-.006$. Hence $\nu_I<.0351$, $\nu_{pb}<.0176$. The latter suffices in part~1 since
\[
 \sqrt{16-b^2}-P-\pos{P-b}
 \ge\min\{2+\sqrt{12}-2P,R-P\}=R-P .
\]
The terms before the two $\Pi$'s in \eqref{eq:load} sum to less than $.240$. Indeed $\nu_I<.0176$ unless two incident edges are marked, in which case at least one fixed edge has length at least $L$. For a nonnegative constant alone or two opposite $\mu$'s, $\nu_I\le0$ and the sum is below $.222$.

A single tangent test handles both lengths of a pair. Put
\[
 \sigma=\tfrac14(\max(x,P)^2+\max(z,P)^2)+\nu/.0551 .
\]
Since $g(x)\le(.0551/4)\pos{P^2-x^2}$, $\Pi_\nu\le .0551\pos{\sigma-S}/H(S)$. In $u=4-S$, $H$ is the product of $192u^3/(4+u)^2$ and $1/(76-7u)$, both increasing and convex. The tangent of $H$ at $S=t$ gives
\begin{equation}\label{eq:pair-tangent}
 \sigma\le t-\frac{H(t)}{H'(t)}
 \quad\Longrightarrow\quad \Pi_\nu\le-\frac{.0551}{H'(t)} .
\end{equation}
\begin{table}[htbp]
\centering\small
\[
\begin{array}{c|rrrr}
 t&2.4&2.72&2.96&3.14\\\hline
 t-H/H'\ge&3.015&3.203&3.346&3.454\\
 -.0551/H'\le&.088&.124&.172&.235
\end{array}
\qquad
\begin{array}{c|rrrrrr}
(x,z)&(R,2)&(U,2)&(U,2)&(T,2)&(T,2)&(U,U)\\\hline
\nu&0&.0176&.0051&-.0124&.0176&.0049\\
\Pi_\nu\le&.292&.252&.190&.130&.315&.325
\end{array}
\]
\caption{Four tangents and six endpoint bounds for the pair terms.} \label{tab:loads}
\end{table}
By Table~\ref{tab:loads}, for $x,z\le P$ the bound is $.124$ when $\nu\le.0014$, improved to $.088$ when $\nu\le-.009$. With $z\le P$ the bounds for $(x,\nu)$ up to $(U,0),(T,0),(U,.0051)$ are $.172,.235,.235$, respectively. An argument at least $P$ may always be increased to its upper endpoint for an upper bound. In particular $\Pi_0\le.292$ if one length is $2$ or both are at least $L$. For the latter, the only further check is $x=R$, $L\le z\le P$. Here $3.517\le S\le\sigma<3.588$, and $.0551(3.588-S)\le .292(H(3.5)+(S-3.5)H'(3.5))$ at both ends.

\emph{Matching.} Moving a member of the distinguished pair leaves two short pairs. Moving a spoke leaves one short pair. With a nonnegative constant alone the distinguished pair has bound $.292$ by the preceding paragraph, since a length above $U$ then has opposite length $2$ or at least $L$. A negative constant or one $\mu$ gives at most $.235$ for lengths at most $U$, since $\nu<.0025$ and the bound at $(U,U)$ scales with $\nu$. A single $\lambda$ is used only with opposite length $2$, giving $.252$. Two $\mu$'s give $.325$ and $.088$ since $\nu<.0049$ on the distinguished pair and $\nu<-.009$ on the other. The relevant sums are
\[
 .222+.124+.292,\qquad .240+.124+.252,\qquad .222+.088+.325 .
\]

\emph{Two adjacent long edges.} First move their short opposites, starting opposite a marked edge if possible. If either reaches $L$ replace the claims by a nonnegative constant. The remaining long pair is bounded by $.235$ if unmarked or if both are marked ($\nu<.0051$), otherwise by $.252$ since the opposite length is then $2$. Next move the other short edges. With two marks use $.240+2(.190)$, with one use $.240+.252+.130$, since both opposites are $2$ and the unmarked pair has $\nu<-.0124$. With neither, one long edge is at most $U$ and the other at most $T$, giving $.222+.172+.235$. Finally move a long edge. With any mark the other long edge has opposite length $2$ and may reach $T$, giving $.240+.315+.088$. Without marks allow lengths up to $R$ with opposite lengths $2$ or $L$, giving $.222+.292+.124$. All sums are below $.6443<\cw$.

\paragraph{Small angles.}
Let $x$ be critical, and let $z$ be the opposite length. Suppose the spokes at the two ends of $z$, in the same orientation along $x$, have lengths $(y,b)$ and $(p,q)$, all at most $L$ except possibly $y\le T$. The distances $h,h'$ to the line of $x$ and the separation $o$ of the feet give
\begin{equation}\label{eq:lowangle}
 \cos\theta_x=\frac{h^2+h'^2+o^2-z^2}{2hh'},\qquad
 h^2=\frac{y^2+b^2}2-\frac{x^2}4-\frac{(y^2-b^2)^2}{4x^2},
 \qquad o=\frac{|y^2-b^2-p^2+q^2|}{2x} .
\end{equation}
The cosine increases with $h,h',o$ on these ranges. Indeed $|h^2-h'^2|\le D=(T^2+L^2-8)/2$ and $D+o^2\le D+(D/L)^2<4$. Decreasing $x$ to $L$ increases the heights by acuteness and cannot decrease $o$. Arrange $y\ge b$, $q\ge p$ to maximize $o$. Increasing both squares in a pair equally preserves its offset and raises its height. Thus take $q=L$ and either $y=T$ or $b=L$ in the case $y\ge L$, and $y=L$ if all spokes are short. In each remaining square the cosine numerator is affine, by cancellation of squared offsets, and its denominator is concave. So a positive upper bound need only hold at the ends. For $x=L,z=2$ these are upper bounds on the cosines,
\[
 \begin{array}{c|rrrr}
  (y,b)&(T,2)&(T,L)&(L,2)&(L,L)\\\hline
  p=2&.6105&.601&.507&.522\\
  p=L&.578&.598&.522&1-8/(3L^2)
 \end{array}
\]
so in all cases
\begin{equation}\label{eq:adjangle}
 \theta_x>.914 .
\end{equation}
For spokes at most $L$ the last two columns suffice, and $2hh'\le3L^2/2$. Thus $\cos\theta_x\le1-2z^2/(3L^2)$, giving
\begin{equation}\label{eq:anglelist}
 \theta_x\ge .975,\ 1.083,\ 1.230
 \quad\text{for }z\ge2,\ 2.2,\ L,\text{ respectively}.
\end{equation}
With just one $L$ and three spokes $2$, \eqref{eq:lowangle} at $x=L,z=2$ gives $\theta_x>1.215$.

\subsection{Long edges in one opposite pair}\label{app:matching}
Let $x,z$ be an opposite pair containing all long edges, with $x$ critical when possible. First let all spokes be $2$.

\begin{lemma}\label{lem:concave}
For $x,z\in[2,R]$ the score $G_0$ at fixed $x$ is concave in the angle $t(x,z)$ on each side of $z=P$. Use the limits $G_0=0,t=\pi$ at $(R,R)$. For $x,z\in[2,U]$ both $G_0$ and
\[
 G_0-A(z)\,t(z,x),\qquad A(z)=.0686-.273\pos{z-P},
\]
are separately concave in the two lengths on each side of $P$.
\end{lemma}

\begin{proof}
Here $h\,\partial_zt(x,z)=2$ and $h\,\partial_zt(z,x)=2xz/(16-z^2)$. With $v=t(z,x)$ and $w=h\,\partial_zG_0$ this gives
\[
  w=\frac{x(16-x^2-2z^2)}{12}+x\,c(2)-2c(x)+\frac{xz\,(z\,c(2)-2c(z))}{16-z^2}-1_{z<P}\,m\,h\,v ,
\]
\[
  \frac1{xz}\frac{\partial w}{\partial z}=-\frac13+
  \begin{cases}
  \dfrac{2\alpha(16-16/z-z)}{(16-z^2)^2}+\dfrac{m\,v}{xh}-\dfrac{2m}{16-z^2},&z<P,\\[2.5ex]
  \dfrac{2\big(16c(2)-k_1(16/z+z)\big)}{(16-z^2)^2},&z>P .
  \end{cases}
\]
On the first branch take $z=P$ in the first fraction, $x\ge2$, $h\ge\sqrt{16-P^2-d^2}$, $v\le t(P,d)$ for upper endpoint $d=R$ or $U$, and $16-z^2\le12$ in the last fraction. On the second branch take $z=d$. The resulting upper bounds on the two branches are $-.093,-.063$ for $d=R$ and $-.126,-.124$ for $d=U$. This proves the first claim, because $\partial^2G_0/\partial t^2=\frac h4\,\partial w/\partial z$. For the second, use $c(x)/x\ge k_1/U$ and $c(z)\ge c(2)$. The formula for $w$ gives $\frac wx\le\frac{h^2-z^2}{12}+0.252+0.362(z-2)<\frac{h^2}{12}$, and $\partial_z^2G_0=\frac1h\frac{\partial w}{\partial z}+\frac{zw}{h^3}<\frac{xz}h\big(-0.12+\frac1{12}\big)<0$.

The angle $t$ is convex in the lengths. Indeed $t_{zz}=2z/h^3$ and its Hessian determinant is
\[
 \frac{4((16+x^2)z^2-x^2(16-x^2))}{(16-x^2)^2h^4}>0 .
\]
Thus for the last claim only differentiation in $z>P$ needs attention. Write $Q=16-z^2$, $E=w/x-h^2/12$ and $F=2(16c(2)-k_1(16/z+z))/Q^2$. Using $v=t(z,x)$ gives
\[
 \frac{-\partial_z^2G_0+A(z)\partial_z^2v}{\partial_zv}
 =\frac Q2(\tfrac14-F)+A(z)(1/z+2z/Q)
   +\frac{zA(z)-QE/2}{h^2}.
\]
The first two terms sum to more than $.216$ by using $Q(U),F(U),A(U)$ and $1/U+2P/Q(P)$ as bounds. The last exceeds $.33$. In fact, write $c(x)=C+Mx$ for $(C,M)=(\alpha,m)$ or $(k_1,0)$. Twice the difference $zA(z)-QE/2-.33h^2$, after using $2QC/x+.66x^2\ge3(.66Q^2C^2)^{1/3}$, is bounded below by
\[
 3(.66Q^2C^2)^{1/3}-(.66-2M)Q-16c(2)+Qz^2/12+2z(k_1+A(z)).
\]
This is concave in $z$ since the first term is concave and $8/3-z^2+1.32<0$. At $P,U$ both choices give more than $.015$ by cubing. The displayed quotient therefore exceeds $.546=-2A'(z)$, as required.
\end{proof}

\begin{lemma}[All spokes two]\label{lem:spokestwo}
Let the spokes be $2$.
\begin{enumerate}
\item $G_0(x,z)\ge0$ for $x,z\in[2,L]\cup[U,R]$.
\item $G_0>.0172$ for $x\in[L,U]$, $z\in[U,R]$.
\item For $x\in[L,U]$ and $z\le U$ the score satisfies the claims \eqref{eq:lines}, \eqref{eq:extra} for spokes at most $2.1$.

\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:concave} the first two parts need only the ends $2,L,P,U,R$. There is equality in part~1 at $(2,2),(2,R),(R,R)$ by calibration and the flat limit. Indeed bisecting the edge $R$ at $(2,R)$ splits the tetrahedron into two regular octahedral pyramids, and $R$ has zero weight. Up to symmetry the remaining values exceed $.00009$ at $(2,L)$, $.000002$ at $(2,U)$ and $.018$ at the others. In part~2 the smallest value is at $(P,U)$.

For part~3 take the claims at the all-two angles. Use $\lambda_x$ for $z\le2.2$ and $\mu_x$ for $z>2.2$ as decreasing lines, since $\mu_x$ dominates $\lambda_x$ in the latter range by \eqref{eq:anglelist}. Strengthen these lines by using the tangent plane of $t$ at $(P,2)$ for $\lambda$ and at $(P,P)$ for $\mu$. The score less any chosen lines is separately concave between successive ends. Indeed the only variable slope is $10^5A$, so Lemma~\ref{lem:concave} applies in its own variable. In the other variable the subtracted terms are convex. The minimum over the choices preserves separate concavity.

Here are lower bounds on the resulting margin in units of $10^{-5}$. At $2.2$ include both limiting choices. For two critical lengths subtract both claims and use symmetry. This also covers the limit from $z<L$ since each claim is nonnegative for $z\ge L$ (either $\mu$ or the first line in \eqref{eq:lines} is nonnegative).
\[
 \begin{array}{c|rr|rrr}
 x\backslash z&2&2.2&L&P&U\\\hline
 L&419&1204&877&465&1007\\
 P&.61&760&&4&.91\\
 U&.56&1822&&&1012
 \end{array}
\]
For instance $1.39900245<t(P,2)<1.39900246$ and $-555.894<10^5G_0(P,2)<-555.893$. The largest claim is $6860(t-\pi/2)+622< -556.505$, leaving more than $.61$.
\end{proof}

\paragraph{Raised spokes.}
\begin{lemma}\label{lem:raised}
Let $x\in[L,R)$ and $z\in[2,R)$. If the spokes are $2$ or $L$, with at least one $L$, then $G\ge.016$, improved to $.026$ with at least two $L$'s and to $.043$ whenever $z\ge L$. If one spoke is $2.1$ and the rest are $2$, then $G\ge.0056$, improved to $.023$ when $z\ge L$.
\end{lemma}
\begin{proof}
Take $f$ constant equal to the desired bound. For $z\ge L$ with a spoke $L$, omit the two nonnegative terms $2g(x)\theta_x,2g(z)\theta_z$ from $G$, writing $G^-$ for the result. Move $x,z$ to $L$ or $R$ by part~2 of Lemma~\ref{lem:oneedge}. The loss vanishes since $g(L)<.023/(2\pi)$. Endpoints at $R$ are limits. Indeed equality in the Gram estimate at the start of Section~\ref{app:oneedge} would require opposite lengths $R,R$ with all four spokes $2$. This uses the last three rows of Table~\ref{tab:raised}. With one $2.1$ instead, keep the full score and cut both intervals at $P$. The loss is again zero. In addition to the table the lower bounds on $10^5G$ for $(L,P),(P,P),(P,R)$ are $2972,2435,3675$.

For $2\le z\le L$ move $z$ to $2$ or $L$ with the full score. At $2$ one has $c\le g(2)-.0056/(2\pi)<.0315$. With just one raised spoke move $x$ to the ends of $[L,P]$ or $[P,R]$. On the latter interval $K<.00671$ in \eqref{eq:parabolic}. Since $w<6.8$ at $P,R$, the table gives $\Phi(P^2)>.000033,\ \Phi(R^2)>.00089$. These suffice by \eqref{eq:chord-ends}, whose right side exceeds $.00678$.

With at least two raised spokes omit $2g(x)\theta_x$ and move $x$ on $[L,R]$. The loss is below $.00045$. At the ends $w<10$, and $G\ge.04033$ at $L$ and $G\ge.03649$ at $R$. Since $t(L,2)<1.38$, even after the omission the score exceeds $.026+10(.00045)$ at both ends.
\end{proof}
\begin{table}[htbp]
\centering\small
\[
\begin{array}{ccc|r|rrrrrr}
\toprule
 &x&z&2.1&L&\text{two at }x&\text{two at }z&\text{two disjoint}&\text{three}&\text{four}\\
\midrule
G&L&2&1099&2028&8626&4033&6927\,(5083)&14232&25371\\
 &P&2&583&1698&&&&&\\
 &R&2&1169&2522&12297&3649&9901&18508&31988\\
\midrule
G^* &L&L&3472&4701&12189&12189&13448&23527&37576\\
   &L&R&4380&7687&15113&18712&19126&30991&47505\\
   &R&R&3427&10960&22763&22763&25697&39912&59147\\
\bottomrule
\end{array}
\]
\caption{Lower bounds in units of $10^{-5}$ from \eqref{eq:edge-eval}. The first score column raises one spoke to $2.1$ and uses $G$ throughout. The others raise the indicated spokes to $L$. In the last three rows $G^*$ denotes $G$ in the first column and $G^-$ thereafter. Unraised spokes are $2$. The parenthesized value omits the terms $2g(|e|)\theta_e$ at $x$ and either one of the two raised spokes.} \label{tab:raised}
\end{table}

\paragraph{No critical edge.}
If all edges are in $[2,L]$, move each of them to $2$ or $L$, with $f=0$. If no two of the resulting edges of length $L$ meet, use Lemma~\ref{lem:spokestwo}. Otherwise name one of two that meet $x$ and use Lemma~\ref{lem:raised}. If $x>U$ and $z\le L$, move first $z$ and then the spokes to $2$ or $L$. If $x,z>U$, move the spokes to $2$ or $L$. The same two lemmas finish the proof of $G\ge0$.

\paragraph{Critical edges.}
Take $x$ critical. If $z>U$, all claims at $x$ are at most $.0168$ since $1.230\le\theta_x\le t(U,R)<2.5$. Move the spokes to $2$ or $L$ with this constant and use Lemmas~\ref{lem:spokestwo}(2) and \ref{lem:raised}.

Suppose $z\le U$. If some spoke exceeds $2.1$, prove $.0056$ per critical edge by moving this spoke to an end of $[2.1,L]$ and the others to $2$ or $L$. If another reaches $L$, move the first again over $[2,L]$. Lemma~\ref{lem:raised} suffices. This covers the increasing line of \eqref{eq:lines} since $t(U,R)<2.5$, and also the decreasing one for $z\ge L$ by \eqref{eq:anglelist}. For $z<L$ I prove the decreasing bound below for all spokes.

For spokes at most $2.1$ replace the increasing lines by their maximum at $t(x,z)$, a constant as the spokes move. For $z\le2.2$ this lies between $-.006$ and $.012$ by $t(L,2)>1.37$ and $t(U,2.2)<1.65$. For $2.2<z\le U$ include zero in this maximum, harmless since $\mu$ or the first line in \eqref{eq:lines} is nonnegative. The result is at most $.014$. Indeed with $d=\pos{x-P}$, convexity gives $t(x,U)-\pi/2\le.475+.98d$ from $P,U$, and
\[
 (6860-27300d)(.475+.98d)-3(622-2025d)\le1392.5 .
\]

For the decreasing bound at $x$ use $\mu_x$ if $z\ge2.2$, which dominates $\lambda_x$ by \eqref{eq:anglelist}. For $z\le2.2$ the bound $f=\lambda_x$ alone can be reduced first to $z=2$ or $2.2$, leaving $\lambda_x$ only at $z=2$. Keep $z$ fixed for the increasing bound. For two critical edges choose the constant or $\mu$ independently at each. In each case move the spokes to $2$ or $L$. At all $2$ use Lemma~\ref{lem:spokestwo}(3). At a raised end $\mu\le.0156$, while $\lambda_x\le.020$, improved to $.0055$ with just one $L$. Lemma~\ref{lem:raised} covers each choice, including the sum of two when $z$ is critical.

\subsection{Long edges that meet}\label{app:cellcheck}
Every critical edge now has a spoke longer than $2.2$. Since $\theta_e\le t(U,R)<2.5$, one needs just $.0056$ and $\lambda_e$ at each such edge.

\paragraph{Two long edges.}
Denote the lengths of $01,23,02,13,03,12$ respectively by $p,b,x,z,a,q$, with $x,a$ long. Each is at most $T$ and at least one is critical. Choose either claim at each critical edge. Both are below $.0236$ by \eqref{eq:adjangle}. Move $z,q$ to $2$ or $L$, starting opposite a marked edge if possible, and then move $p,b$ to $2$ or $L$. As soon as any of $p,z,q$ reaches $L$, replace the total claim by $.0472$. All these moves use part~1 of Lemma~\ref{lem:oneedge}.

The following comparisons use units of $10^{-5}$ for $(G-f)/w$ and for the error \eqref{eq:loss}. All entries are lower bounds from \eqref{eq:edge-eval}.

If $p=z=q=2$, retain the chosen lines and move $x,a$ to ends of $[L,P]$ or $[P,T]$. Here $c<.05$, so each move above $P$ costs less than $20$. At the endpoints one can charge the larger of $.0056,\lambda_e$ at both edges, even if one has reached $T$. Up to symmetry one gets
\[
\begin{array}{c|rrrrrr}
 b\backslash(x,a)&LL&LP&LT&PP&PT&TT\\\hline
 2&136&71&137&41&110&269\\
 L&215&164&214&113&149&106
\end{array}
\]
Every entry exceeds $2\cdot20$.

Otherwise $f=.0472$. Omit $2g(x)\theta_x,2g(a)\theta_a$, writing $H$ for the remaining score. Move $x,a$ on $[L,R]$. The cost is zero for opposite length $L$, and below $36$ for opposite length $2$ since $c=g(2)-f/(2\pi)<.025$. The endpoints at $R$ are nondegenerate, as the two varying edges meet.

With $x=a=R$, up to interchange of vertices $2,3$, the lower bounds on $10^5(H-f)/w$ exceed $72$.
\[
\begin{array}{c|rrr}
 pb\backslash zq &22&2L&LL\\\hline
 22&&1100&2500\\
 2L&&1700&3400\\
 L2&1500&2400&3600\\
 LL&2000&3100&4600
\end{array}
\]
For the remaining ends arrange $a=L$ and use Table~\ref{tab:raised} at $x,z$ with spokes $p,b,a,q$. The only special case is $x=a=L$, $p=b=2$ and $\{z,q\}=\{2,L\}$. Then the parenthesized value gives $H\ge.05083$ with $w<10$, enough for the one cost of $36$.

Exclude that case. If $z=2$, at least one of $p,q$ is $L$. With exactly two raised spokes they meet at $x$ or are disjoint. Thus $G\ge.08626$ and $w<10$, giving $H\ge.08626-2(.00704)(1.8)>.0472+10(.00072)$, using $t(L,L)<1.8$. If $z=L$, the last rows give $G^-\ge.07687$. As $w\le xpa\le RL^2<18$, one gets $H\ge.07687-.00704(1.8)>.0472+18(.00072)$. This covers both costs.

\paragraph{Three long edges.}
Here a single concave comparison suffices. Write $J$ for the star $01,02,03$ or the path $01,12,23$, and $s_*$ for the squared lengths $L^2$ on $J$ and $4$ elsewhere. Give the vertices respective masses $(2,1,1,1)$ for the star and $(2,3,3,2)$ for the path. Comparison of the moment of inertia about the center of mass with that about the circumcenter gives a simplex containing our cell,
\[
 s\ge s_*,\qquad
 \sum_{i<j}m_i m_j s_{ij}\le 2\Bigl(\sum_i m_i\Bigr)^2 .
\]
It has vertex $s_*$ and six more obtained by increasing a single square $s_{ij}$ by the slack divided by $m_i m_j$. The slacks at $s_*$ are $1.5870065$ and $8.55452275$, respectively. Every square on either simplex is below eight.

Write $y_e=\sqrt{s_e}$ and let $e'$ be the edge opposite $e$. For a point of affine parameter $t$ on $e'$, let $\rho(t)$ be its squared distance from the line of $e$. In the projection perpendicular to $e$, the two endpoints of $e'$ have determinant of absolute value $w/y_e$. Integrating the angular speed and using Jensen's inequality gives
\[
 \frac{y_e\theta_e}w=\int_0^1\frac{dt}{\rho(t)}\ge\frac1{D_e},
 \qquad D_e=\frac14\left(\sum_{j\text{ adjacent to }e}s_j-s_e\right)
              -\frac16s_{e'} .
\]
Indeed $D_e$ is the mean squared distance to the midpoint of $e$. Put $d_e=D_e(s_*)$.

For $e\notin J$, put $a=\sqrt{\pos{P/y_e-1}}$ and $a_0=\sqrt{.26}$. Then $a\ge a_0(P^2-s_e)/(P^2-4)$, since $y(P-y)(P+y)^2$ decreases on $[2,P]$. The square $(a-a_0D_e/d_e)^2\ge0$ gives
\[
 \pos{P-y_e}\frac{\theta_e}w\ge\frac{a^2}{D_e}
 \ge A_e:=\frac{.26}{d_e}
 \left(2\frac{P^2-s_e}{P^2-4}-\frac{D_e}{d_e}\right).
\]
For $e\in J$ discard the nonnegative rebate. The tangent of the log-convex function $1/(\sqrt{s_e}D_e)$ gives
\[
 \frac{\theta_e}w\ge B_e:=
 \frac{1}{L d_e}\left(2-\frac{D_e}{d_e}
                         -\frac{s_e-L^2}{2L^2}\right).
\]
Thus the score less the claims, divided by $w$, is at least
\[
 \frac16-\cw\sum_i T_i +m\sum_{e\notin J} A_e
 -\sum_{e\in J}\max\left\{\frac{.0056}w,
                         \frac{.07835}w-.06 B_e\right\}.
\]
I have allowed the positive maximum even on noncritical long edges. The comparison is concave on the simplex, since $T_i=\omega_i/w$ and $1/w$ are convex by the cone integrals in Section~\ref{app:oneedge} and $A_e,B_e$ are affine. Up to symmetry the following are all the vertex values, bounded below in units of $10^{-6}$.
\[
\begin{array}{c|rrrrr}
 \text{increased square}&\text{none}&01&12&02&03\\\hline
 \text{star}&991&3325&1963&\text{---}&\text{---}\\
 \text{path}&401&2773&3678&3879&5284
\end{array}
\]
Here one can use $\sum_i T_i=(2\sum_e\theta_e-4\pi)/w$ in \eqref{eq:edge-eval}. This completes the proof of Lemma~\ref{lem:cell-claim}.

\section{The face inequality}\label{sec:noclip}\label{sec:lifts}\label{sec:Uniform13}\label{sec:longsides}
I prove Lemma~\ref{lem:faces} for all 27 rows. At fixed sides the score is affine in the lifts. In this appendix one may decrease a price, since the lifts are nonnegative.

Write $F=\sqrt{\det G}$, $K=11/27$, $E=x_*=.26$ and
\[
 (u_1,u_2,u_3)=(p,q,z)=(1-t_1,1-t_2,1-t_3),\quad
 c=16/27,\quad D_i=u_i(2-u_i),\quad W_i=w_i+s_ix_i .
\]
A side with $u_i>c$ is long, and $u_i=c$ is the switch. At $c$ both formulas for $L_i$ are valid. The short-side value is larger, since $\sqrt2(c-.5)>\gamma_*$. It therefore gives the stronger inequality. Put $y_i=\pos{u_i-c}$, $Q_i(u_i)=(a_i y_i+b_i)y_i$ and $M=\sqrt{2pqz}$. With $P_i$ denoting the entry $p_i$ in the tables, the score is
\begin{equation}\label{eq:allscore}
\begin{aligned}
 R={}&a_*+c_T+\sum_i\left\{W_i\delta_i-g_iL_i+P_ix_i
       +d_i(u_i-.5)+e_i y_i\right.\\
   &\hspace{38mm}\left.
       +l_i(x_j+x_k)\pos{u_i-.5}
       +Q_i(u_i)\frac{2u_i-p-q-z}{M}\right\}.
\end{aligned}
\end{equation}

I first collect the angle and interpolation formulas. The remaining sections follow the reductions below.
\begin{itemize}
\item With one long side and a short side above $.5$, vary both along a segment (Section~\ref{sub:onelong}). Its upper end is a switch. At the lower end, after at most one repetition, either the long side has reached the switch or both short sides are at most $.5$.
\item With three long sides use a single polynomial bound (Section~\ref{sub:alllong}). It will also handle one endpoint for two long sides.
\item With two long sides, interpolate in $z$ and use a quartic on a triangle at each remaining endpoint (Section~\ref{sub:twolong}). One edge of the triangle also settles the upper end of the segment.
\item With no long side, concavity reduces the problem to contacts and endpoints (Sections~\ref{sub:noside} and~\ref{sec:three-contacts}).
\item It remains to treat $q,z\le.5$ with $p$ long or at one of the specified endpoints. Interpolate in the lifts, leaving a single variable (Sections~\ref{sec:dem20}--\ref{sec:basic20}).
\end{itemize}

\subsection{The domain and the angles}\label{sub:longset}\label{sub:curvature}
The height condition gives
\begin{equation}\label{eq:longheight}
 H:=F^2-.658M^2\ge0,\qquad p\le m(q+z),\quad
 m(r)=2r-.829r^2,\qquad p+q+z<2.7142.
\end{equation}
Indeed put $r=q+z$ and $b=(q-z)/2$. Then
\[
 H=p\bigl(2r-.829r^2-p\bigr)-(4-3.316p)b^2 .
\]
The bound on $p$ follows also by projecting the mean of the two directions opposite $p$ onto the span of the remaining direction and the plane normal. If the height is $h$,
\[
 1-p/2\ge(1-r/2)^2+\frac{h^2(r/2)^2}{1-h^2}.
\]
The last inequality of \eqref{eq:longheight} follows by projecting the sum of all three directions onto the normal, giving $p+q+z\le9(1-h^2)/2$. In particular $p,q,z\le1/.829<1.207$. Take $z$ least when at least two sides are long. Then $z\le.905$ and, by the displayed formula for $H$ with $p,z$ interchanged,
\[
 .829(p+q)-1\le\sqrt{1-.829z},\qquad p+q+.6z<2.433 ,
\]
where I used $\sqrt{x}\le(x+(5/6)^2)/(2\cdot5/6)$.

Write $\xi_i=u_j+u_k-u_i-u_ju_k$ and $A=\sum_i W_i\alpha_i$, holding the lifts fixed. The cosine rule gives $\cot\alpha_i=\xi_i/F$, $F^2=D_jD_k-\xi_i^2$ and
\[
 F\partial_i\alpha_i=1,\quad F\partial_i\alpha_j=-\xi_k/D_i,\quad
 F\partial_i F=\xi_i .
\]
Thus by differentiation,
\begin{equation}\label{eq:longids}
\begin{aligned}
 \Phi_i:=-F^3D_i^2\partial_i^2 A
 &=W_iD_i^2\xi_i+
 \sum_{j\ne i}W_j\bigl(D_iD_j\xi_j-2(1-u_i)F^2\xi_k\bigr),\\
 -F^3\partial_i\partial_j A
 &=W_i\xi_j+W_j\xi_i-W_kD_k,
\end{aligned}
\end{equation}
using $\xi_i\xi_k=(1-u_j)F^2-D_j\xi_j$ in the first line.

\paragraph{One test for cubics and quartics.}
On $[u,v]$ the Bernstein coefficients of a cubic $P$ are
\begin{equation}\label{eq:scalar-test}
 (A,B,C,D)=\left(P(u),P(u)+\frac{v-u}3P'(u),
       P(v)-\frac{v-u}3P'(v),P(v)\right).
\end{equation}
In degree $d=3,4$ multiply entry $i$ by $\binom di$, starting at $i=0$. Call the resulting list $(a,b,e,f,g)$, appending a zero in degree three. Rounding down gives a lower bound, and one may clear a common positive denominator. With $y=(x-u)/(v-u)$ and $t=y/(1-y)$ one has $(1+t)^dP(x)=a+bt+et^2+ft^3+gt^4$.

Suppose the two endpoint values are positive. A single test using only these coefficients is proved in Section~\ref{app:discriminant}. The following test uses smaller numbers. For any $\tau>0$ put
\[
 U=b+2a/\tau,\qquad V=f+2g\tau,\qquad R=a/\tau^2+g\tau^2-e .
\]
The identity
\begin{equation}\label{eq:squaresplit}
 a+bt+et^2+ft^3+gt^4
  =(1-t/\tau)^2(a+g\tau^2t^2)+t(U-Rt+Vt^2)
\end{equation}
gives a sufficient test for positivity,
\begin{equation}\label{eq:integer-square}
 U>0,\qquad V>0,\qquad \pos{R}^2<4UV.
\end{equation}
Indeed the quadratic in parentheses is then positive for $t>0$. Sections~\ref{sub:twolong} and~\ref{sec:numbers20} end in $351$ quartics and $290$ cubics. Signs alone settle $323+211=534$. Of the other $107$, take $\tau=1$ in $66$. Sheets S6 to S11 and S14 to S16 of the supplementary file give the entries and the remaining $41$ scales.

\paragraph{A lower cubic.}
For $f$ on $[0,L]$ take $A=f(0),D=f(L)$ and choose $B,C$ so that $(1-y)B+yC$ is tangent at $y=\mu/L$ to
\[
 \frac{f(Ly)-(1-y)^3A-y^3D}{3y(1-y)} .
\]
The cubic $\mathcal C_\mu(f)$ with these four coefficients interpolates at $0,\mu,\mu,L$. If $f^{(4)}\le N$, $N\ge0$, the remainder formula and $\lambda(L-\lambda)\le L^2/4$ give
\begin{equation}\label{eq:cubic}
 f(\lambda)\ge\mathcal C_\mu(f)
           -\frac{NL^2}{96}(\lambda-\mu)^2 .
\end{equation}

\subsection{Moving one side to the switch}\label{sub:onelong}
Suppose $p\ge c$, $.5\le q\le c$ and $l\le z\le c$, where $l=.314$ in $\mathrm O$, $.37$ otherwise. Keep the long-side credit at $p$ and the short-side credits at $q,z$. Hold $z$ and the lifts fixed, and move $(p,q)$ with velocity $(s,1)$, $s=13/20$. The lower end $a$ has $p=c$ or $q=.5$, the upper end $b$ has $q=c$. Separation persists since $p,q\ge.5$. I use the following four ranges.
\begin{equation}\label{eq:pbrange}
\begin{array}{c|rrrr}
 z&[.314,.37]&[.37,.41]&[.41,.5]&[.5,c]\\\hline
 U&1.175&1.195&1.232&1.258\\
 \tau&.21&.21&.175&.15
\end{array}
\qquad c\le p\le U,\quad .5\le q\le c.
\end{equation}
Indeed, for $h$ the upper end of the $z$ range, \eqref{eq:longheight} gives $p_b\le m(q+h)+s(c-q)\le m(.5+h)+s(c-.5)<U$, since $m$ increases up to $2c$ and $m'(.5+h)<s$.

At $a$ the height bound holds. For $p=c$ or $q=.5$ with $p\le1.07$, check $H\ge0$ by separate concavity at the corners with $z=.314,c$. If $p\ge1.07$, then
\[
 H'=p(.7-3.316z)-q(.7+3.316s z)+3.3z
 \le .7(.57)+(3.3-3.316\cdot1.395)z<-.017 .
\]
Thus a negative value at $a$ would persist up to the given triangle. Both checks work also for the original height condition, with $3.316$ replaced by $2/.6031$.

I claim that, writing $\lambda$ for the fraction of the segment traversed,
\begin{equation}\label{eq:seg}
 R(\lambda)\ge(1-\lambda)R(a)+\lambda(R(b)-n),\qquad
 \begin{array}{c|ccccc}
 &\mathrm O,\mathrm S,\mathrm P,\mathrm I&\mathrm{ACX}&
 \mathrm{ABC,ABE,BBD}&\mathrm{BDE}&\mathrm{BBC,DDE}\\\hline
 n&.009&.015&.004&.0066&.007
 \end{array}
\end{equation}
This reduces the lower end to three short sides or to $p\ge c$ with $q,z\le .5$. If $q=.5<z$, repeat the argument with $q,z$ interchanged. The second lower end has $p=c$ or $q=z=.5$.

\paragraph{Proof of the claim.}
It suffices to bound $R''$ above by $2n/(c-.5)^2$, by the usual chord error bound and $\lambda(1-\lambda)\le\lambda$. I give the coefficient calculation. For a polynomial $\sum d_\mu X^\mu$ in coordinates scaled to $[0,1]$, write
\[
 [P]_\nu=\sum_{\mu\le\nu}d_\mu\prod_i
 \frac{\binom{\nu_i}{\mu_i}}{\binom{m_i}{\mu_i}}
\]
for its Bernstein coefficients in degrees $m_i$. They bound $P$ by the binomial theorem.

For the edge transfer put $y=p-c$, $u=q+z-p$, $K=p+s q$, $w=pq$ and
\[
 J(f)=w^2 M(f/M)''=w^2 f''-w K f'
       +\left(\tfrac14K^2+\tfrac12(p^2+s^2q^2)\right)f.
\]
One needs the positivity of
\[
 A_0=J(yu)+\tfrac38 w^2(p+2z),\qquad
 B_0=J(y^2u)-\tau w^2(\tfrac34w+\tfrac23z).
\]
Use the whole box $[c,1.258]\times[.5,c]\times[.314,c]$ and $\tau=.21$ for the moment. Subscripts on $A_0,B_0$ denote partial derivatives. Since
\[
 (A_0)_{ppp}=-18p+2.25q^2+4.35q+4.5z+8/3<0 ,
\]
$(A_0)_p$ is concave in $p$. In degrees $(3,1)$ in $q,z$ the entries of $A_0(c),(A_0)_p(c),A_0(1.258)$ exceed $.006,.373,.08$, respectively. Thus $(A_0)_p$ starts positive and can change sign at most once, so $A_0$ takes its minimum at an end.

For $(B_0)_q$ the entries in degrees $(4,2,1)$ exceed $.0149$. At $q=.5$ take degrees $(5,1)$ in $p,z$. At either end in $z$ the first five entries in $p$ exceed $.00169$. Decreasing $\tau$ adds a polynomial with nonnegative entries to both $B_0$ and $(B_0)_q$. Shortening the $p$ interval from the right replaces each entry by an average of itself and earlier ones. Thus only the last entry remains. At $p=U,q=.5$, using the stated $\tau$ and both endpoints in $z$ from \eqref{eq:pbrange}, the four columns give $B_0>.0069,.0028,.00153,.00546$, respectively. Since $(p+2z)/3\le\sqrt{pz}\le M\le 3w/4+2z/3$ by $1\le p/z\le4$ in each column and AM--GM, the transfer contributes at most $9b_1/8-\tau a_1$ to $R''$. All remaining nonangular terms are affine.

For the angles put $\phi(x,J,d)=3J/x-2-d^2/x^2$. By partial fractions in \eqref{eq:longids}, with $J=q+z-qz$, one has
\[
 F^3 A_{pp}=-W_1\xi_1+\tfrac12(W_2-W_3)(q-z)\phi(p,J,q-z)
 -\tfrac12(W_2+W_3)(2-q-z)\phi(2-p,2-J,2-q-z).
\]
Interchange $p,q$ and the first two weights for $A_{qq}$. Thus
\[
 Y=W\cdot V=F^3 A''=s^2F^3 A_{pp}+F^3 A_{qq}
   -2s(W_1\xi_2+W_2\xi_1-W_3D_3).
\]
I bound $A''$ by a number $\sigma$ satisfying
\[
 .93<\sigma\le 2n/(c-.5)^2-9b_1/8+\tau a_1 .
\]
It suffices to work at the lift vertices by affinity. Sort the three weights as $m\le w\le N$. The table gives bounds $m\ge m_0$, $a\le w\le b$, $N\le N_0$, and a choice of $\sigma$. Write $\sigma_0=.93312$, $\sigma_1=\sigma_0+.15(1.25)=1.12062$.
\[
\begin{array}{l|rrrr|rr}
 &m_0&a&b&N_0& b_1\le&\sigma\\\hline
 \mathrm O&1&1&1.44&1.44&.5901&1.435\\
 \mathrm S,\mathrm P,\mathrm I\ (\text{except HMX,RRT})&1&1&1.501&1.501&.7234&1.285\\
 \mathrm{BDE,DDE}&1.26&1.26&1.725&1.725&0&1.539\\
 \mathrm{HMX}&.6464&1.0133&1.152&1.501&0&2.099\\
 \mathrm{RRT}&.2986&1&1&1.094&.2689&1.797\\
 \mathrm{ACX}&.19&.5467&.72&1.1645&0&3.499\\
 \mathrm{BBC}&.5467&1.2625&1.2625&1.296&0&1.632\\\hline
 \mathrm{ABC}&.5467&1.1645&1.1645&1.29552&0&\sigma_0,\sigma_1\\
 \mathrm{ABE}&1.1645&1.2625&1.296&1.6795&0&\sigma_0,\sigma_1\\
 \mathrm{BBD}&1.2625&1.2625&1.296&1.725&0&\sigma_0,\sigma_1
\end{array}
\]
In the last three rows use $\sigma_1$ if $W_1=N$ and $\sigma_0$ otherwise. Indeed $a_1\ge1.25$ in the former case, by the face tables. For later use every line gives $5.1(N_0-m_0)+1.3N_0-.6\sigma<5.1$. Put $\Delta=N-m$.

\paragraph{Reduction to four corners.}
Throughout the four boxes $F^2>.128$ by separate concavity and the corners. Take $L=.55(2-p)$ in the first three and $L=.9-.2p$ in the last. Set
\[
 D=L(3F^2-L^2)/2,\qquad \mathcal G=\sigma D-Y.
\]
Since $2(F^3-D)=(F-L)^2(2F+L)\ge0$ and $\sigma>.93$, it suffices to show $\mathcal G\ge0$. I bound its chord error in $q,z$. Put
\[
 \psi(x,J,d)=\frac{d(xJ-d^2)}{x^4},\qquad
 H_{ij}^{\pm}(x)=\frac{W_i+W_j}{(2-x)^2}\pm\frac{W_i-W_j}{x^2}.
\]
Differentiating with $J=p+z-pz$ gives
\[
\begin{aligned}
 Y_{qq}/3={}&s^2\xi_2H_{23}^+(p)+(W_1-W_3)\psi(q,J,p-z)\\
 &\hspace{18mm}-(W_1+W_3)\psi(2-q,2-J,2-p-z),\\
 Y_{zz}/3={}&\xi_3\bigl(H_{13}^-(q)+s^2H_{23}^-(p)\bigr)-4sW_3/3 .
\end{aligned}
\]
The two $\psi$ terms are below $2.8,.25$, respectively. Indeed for $d\ge0$ the maximum in $d$ is $2J^{3/2}/(3\sqrt3\,x^{5/2})$, and $J\le1+.258(.686)$, $2-J\le1+(1-c)(.686)$. The first term also exceeds $-2.8$, since $0\le d=p-z\le.861$ and $d^2-qJ\le d^2-(d+.314(.742))/2$, a convex quadratic. Using $0<\xi_2<.68$ and $0<\xi_3\le.815$ one gets
\[
\begin{aligned}
 -Y_{qq}/2&\le\tfrac32\bigl((.68s^2/c^2+2.8)\Delta+.5N\bigr),\\
 -Y_{zz}/2&\le\tfrac32(.815)(4+s^2/c^2)(N-W_3)+1.3W_3 .
\end{aligned}
\]
Both are at most $5.1\Delta+1.3N$. As $D_{qq}=D_{zz}=-3L$ and $L\ge.4$, the table gives $\mathcal G_{qq},\mathcal G_{zz}\le10.2$. Hence for $z\in[l,h]$ the bilinear interpolant at the $q,z$ corners is a lower bound for $\mathcal G$ after subtracting
\[
 5.1\bigl((q-.5)(c-q)+(z-l)(h-z)\bigr).
\]

\paragraph{The corner cubics.}
At each corner the components of $V$ are cubic in $p$ apart from terms $f(x)=\beta/x+\gamma/x^2$ with $x=p,2-p$. On the corresponding interval $[a,b]$ put $r=(x-a)/(b-a)$, $k=\beta+\gamma(1/a+1/b)$. The chord $I f$ satisfies
\[
 I f-f=\frac{(b-a)^2}{ab}r(1-r)(k/x+\gamma/x^2).
\]
Bound the parenthesis below by the least $m$ of its three quadratic Bernstein entries in $1/x$, namely $k/a+\gamma/a^2$, $k(1/a+1/b)/2+\gamma/(ab)$ and $k/b+\gamma/b^2$. This gives an upper cubic for $f$ with entries
\[
 (1-i/3)f(a)+(i/3)f(b)-i(3-i)(b-a)^2m/(6ab),\qquad 0\le i\le3 .
\]
Reverse them for $2-p$. The resulting vector $\widehat V$ bounds $V$ above componentwise. Round each cubic entry $d$ of $D$ down and the corresponding vector $v$ of $\widehat V$ up to multiples of $10^{-4}$. These $64$ pairs and the $72$ transfer entries are printed on sheet~S17 of the supplementary file.

Let $g$ be a reserve for the chord loss. In the first three columns of \eqref{eq:pbrange} take $.015,.015,.0215$, respectively, each larger than $5.1((c-.5)^2+(h-l)^2)/4$. In the last take
\[
 g=.005+.033y+.019u,\qquad y=\frac{q-.5}{c-.5},\quad
 u=\frac{c-z}{c-.5}.
\]
Indeed $5.1(c-.5)^2<.044$, and $g>.044(y(1-y)+u(1-u))$ since $.011^2+.025^2<4(.044)(.005)$. As $g$ interpolates bilinearly and the cubic basis sums to one, it remains to show $d>(W\cdot v+g)/\sigma$.

\paragraph{One comparison for all weights.}
For column one ($\mathrm O$) use $T=(g+\sum_j\max(v_j,1.44v_j))/1.435$. Elsewhere put the three components of $v$ in decreasing order $X(1,r,-t)$, and set $e=g/X$. The rounded entries give
\[
\begin{gathered}
 X>0,\qquad -.62\le r\le.68,\qquad e\ge\pos{-r-.57},\\
 \max\{.57,.623+.16r,.623+.22r\}\le t\le1.15+.85r .
\end{gathered}
\]
Put $P=1.29552+1.1645r-.5467t$ and $Q=1.1645+1.2625r+.03302\pos r-.5467t$. Use
\[
 \boxed{\displaystyle T=\frac{g}{\sigma_0}+X
 \begin{cases}
 P/\sigma_0&v_1<X,\\
 \max\{P/\sigma_1,Q/\sigma_0\}&v_1=X .
 \end{cases}}
\]
Here are lower bounds on $10^6(d-T)$, taking the four corners together.
\[
\begin{array}{c|rrrr}
 z&i=0&1&2&3\\\hline
 {[.314,.37]}&145164&205633&25851&1711\\
 {[.37,.41]}&24159&121777&4344&612\\
 {[.41,.5]}&6671&131340&350&206\\
 {[.5,c]}&216&104002&24566&2010
\end{array}
\]

To prove that $T$ suffices, first consider the last three weight rows. By rearrangement $W\cdot v/X\le N+wr-mt\le P$. For ABC the second bound is immediate. For ABE and BBD substitute $N_0+\max(ar,br)-m_0t$ and $t\ge.623+\max(.16r,.22r)$, checking $r=-.62,0,.68$. If $v_1=X$ and $W_1<N$, the first bound improves to $w+Nr-mt$. This is at most $Q$ in ABC since $1.2625\le N\le1.29552$. In ABE and BBD it is at most $1.296+1.2625r+.4625\pos r-1.1645t\le Q$ by the same three substitutions. Here $r\ge-t$, and $P>0$ follows from the bounds on $r,t$. Thus $T$ works in these rows.

For the first seven weight rows it suffices to check
\[
 \frac{N_0+\max(ar,br)-m_0t+e}{\sigma}
 \le \frac{P}{\sigma_1}+\frac e{\sigma_0}.
\]
Take $e=\pos{-r-.57}$ since $\sigma>\sigma_0$. On either side of $r=-.57$ the left side minus the right is convex. Take $r=-.62,-.57,.68$, each with $t=.57,1.15+.85r$. In table order the right side exceeds the left by more than $.076,.004,.098,.004,.058,.031,.108$, respectively. This proves $\sigma d-W\cdot v>g$ in every case, hence $\mathcal G\ge0$ and \eqref{eq:seg}.

\subsection{Three long sides}\label{sub:alllong}
I prove $R>0$ on the whole cube $c\le u_i\le1.207$ with all three long-side credits. Put $T=11/27$, $\sigma_i=t_j^2+t_k^2$ and
\[
 A_i=.33983-\xi_i(1+.6\sigma_i)-.35\xi_i^3-.06(\xi_i-.25)^2 .
\]
Then $\delta_i\ge A_i$ and $\delta_i>-.25$. Indeed, $-.208\le t_i\le T$ and $C_i=\cos\alpha_i=\xi_i/\sqrt{(1-t_j^2)(1-t_k^2)}\le.552< \cos(\alpha_0-.25)$. Take $t_i=T$, then endpoints in the other two variables, as the derivative in $t_j$ has sign $Tt_j-t_k$.

The factor multiplying $\xi_i$ in $C_i$ lies between $1+\sigma_i/2$ and $1+.6\sigma_i$ by the binomial series and AM--GM, since $1/(2(1-T^2))<.6$. For $0\le x\le.552$, $\arcsin x\le x+.2x^3$, as $(\arcsin x-x)/x^3$ increases by the power series and the endpoint follows from the sine series through degree seven. This gives the claim for $\xi_i\ge0$ as $.2/(1-T^2)^3<.35$ and $\arcsin(1/3)>.33983$. For $\xi_i=-v\le0$ use $\arcsin C_i\le C_i+C_i^3/6$ and, for $v\le.375$, $\sigma_i\le.333$,
\[
 .06(v+.25)^2-.1\sigma_i v-(.35-1/6)v^3
 \ge .00375-.0033v-.00875v^2>0.
\]

By the tables $P_i-s_i/4+\sum_{j\ne i}\min\{(c-.5)l_j,.707l_j\}\ge0$ except in $\face{ABC}$, where it exceeds $-.015$. Thus one may set the lifts to zero on subtracting $\epsilon=.0045$ in that row, zero otherwise. Put $h=.615$, $m=.645$, $\lambda=.4275$, $r_i=(u_i-c)/h$ and $N=m\prod_i(1+\lambda r_i)$. Then $0\le r_i\le1$ and $.95M<N<M$, since for $0\le s\le1$ the discriminant and convexity give
\[
 .968(1+hs/c)<(1+\lambda s)^2\le1+hs/c,\qquad
 m^2\cdot.968^3>.95^2\,2c^3,\qquad m^2<2c^3 .
\]
Write $E_i=d_i+e_i$, $C=c_T-.12839\sum g_i+(c-.5)\sum d_i-\epsilon$. Since $\gamma_*<.12839$,
\[
 NR+.001\ge P:=N\Big(C+\sum_i(w_i A_i+hE_i r_i)\Big)
 -\sum_i(a_i h r_i+b_i)h r_i\big(c+h(r_j+r_k-r_i)\big).
\]
At most one last factor is negative, then of magnitude at most $h-c$. Thus replacing $N/M$ by $1$ costs at most $.05\cdot.83(h-c)<.001$, as $(a_i h+b_i)h<.83$ throughout the tables.

\paragraph{One calculation for all rows.}
Let $\Delta_J$ select the monomials with support exactly $J$ and divide by $\prod_{j\in J} r_j$. Use normalized cubic Bernstein entries in each remaining variable, indexed $0$ to $3$. For $U=NA_1$ one expansion gives $U(0)>.02927$ and
\[
 \begin{gathered}
 {}[\Delta_1 U]_n\ge V_n,\quad [\Delta_2 U]_n\ge V'_n,\quad
 [\Delta_{123}U]\ge.054,\qquad
 [\Delta_{12}U]_{nk}\ge X_n+Y_k,\quad
 [\Delta_{23}U]_{nk}\ge Z_n+Z_k,\\
 10^4\begin{pmatrix}V\\V'\\X\\Y\\Z\end{pmatrix}=
 \begin{pmatrix}
 5120&5577&6100&6914\\
 -1442&-1664&-2019&-2679\\
 949&849&686&556\\0&211&531&886\\1251&1422&1640&2130
 \end{pmatrix}.
 \end{gathered}
\]
To shorten this expansion, replace each power $t_i^a$ in $A_1$ by $T^a$ off $J$, and on $J$ by the cubic entry of $\big((1+\lambda r)(T-hr)^a-T^a\big)/r$ at the indicated index. Keep the factor $m$. All five bounds have slack exceeding $.00001$.

Write $W=\sum w_i$, $J_i(n)=mh E_i(1+\lambda n/3)$. Permutation and linearity now give
\[
\begin{aligned}
 \Delta_{123}P&\ge T_*:=.054 W+m\lambda^3 C+
                  \lambda^2\sum_i\min_n J_i(n),\\
 \Delta_{ij}P&\ge k_{ij}:=m\lambda^2 C+f_{ij}+f_{ji},\\
 f_{ij}&=\min_n\{X_n w_i+Y_n w_j+Z_n w_k+
                    \lambda J_i(n)-h^2(b_i+h a_i n/3)\}.
\end{aligned}
\]
The table below gives $T_*>0$. Use $2r_i r_j\le r_i^2+r_j^2$ for negative $k_{ij}$ and put $d_i'=\tfrac12\sum_{j\ne i}\pos{-k_{ij}}$. Then $P$ is bounded below by $mC+.02927 W$ plus three quartics. Their degree-four Bernstein entries are $v_{i0}=0$ and
\[
 v_{i,n+1}=\frac{n+1}{4}\left(
 V_n w_i+V'_n(W-w_i)+m\lambda C+J_i(n)-hc b_i
 +\frac n3\big(h^2(b_i-ca_i)-d_i'\big)
 +\frac{n(n-1)}6 h^3 a_i\right).
\]
Indeed the parentheses bound the cubic entries of $\Delta_i P-d_i' r_i$, and multiplication by $r_i$ gives the factor $(n+1)/4$.

Use $b_i'=\min_n v_{in}$, now over $0\le n\le4$. For each H in $\mathrm P\face{HHH}$, each D in $\mathrm I\face{DDF}$, B in $\face{ABC}$ and D in $\face{BBD}$, take instead
\[
 b_i'=\min_{\substack{0\le a\le4\\ j=0,\,4-a}}
 2^{-a}\sum_{k=0}^a\binom ak v_{i,j+k}.
\]
These are the two end entries after each successive averaging of neighbors, hence the quartic coefficients on the two halves by the binomial theorem. Substitution gives the lower bounds
\[
 \begin{array}{c|rrrrr}
 &\mathrm O&\mathrm S&\mathrm P&\mathrm I&\mathrm C\\\hline
 T_*&.161&.115&.128&.102&.112\\
 mC+.02927W+\sum b_i'&.0158&.0202&.0018&.0363&.0065
 \end{array}
\]
which prove $P>.001$ for all orders at once.

\subsection{Two long sides and the upper end of the segment}\label{sub:twolong}
Drop $a_*$ from $R$ for this subsection. Take $p\ge q\ge c$, $l\le z\le c$. Write the three letters in the order opposite $(p,q,z)$, preceded by the family letter, using $\mathrm C$ for the split icosahedron. I prove two assertions.
\begin{itemize}
\item With long credits at $p,q$ and a short credit at $z$, $R>0$ for $p\le P:=1.207$ and $p+q+.6z\le2.433$.
\item At the switch $q=c$, with its short credit, $R>n$ for the ranges of \eqref{eq:pbrange}. Denote this score by $R_s$.
\end{itemize}
I take a chord in $z$. At its ends one calculation on a triangle in $p,q$ gives both assertions, the second by restricting to an edge.

\paragraph{The lifts.}
At fixed sides write $R=R_0+\pi\cdot x$. To bound the endpoint scores use the relaxed conditions
\[
 x_i\ge0,\qquad \sum x_i\le B_x,\qquad x_1+x_2\ge r=\pos{1-2z},
 \qquad B_x=\begin{cases}.78&(\mathrm O),\\ .26&\text{otherwise}.\end{cases}
\]
The last constraint follows from separation. The minimum is
\begin{equation}\label{eq:long-V}
 V(z)=R_0+B_x\min(0,\pi_1,\pi_2,\pi_3)+r\,m(z),\quad
 m(z)=\min(\pi_1,\pi_2)-\min(0,\pi_1,\pi_2,\pi_3).
\end{equation}
Indeed $r$ is assigned first to a cheaper end, and any remaining budget is used only if it lowers the value. The same formula holds for $R_s$.

Here and below the intervals for $z$ are $[.314,.5]$ in $\mathrm O$, $[.37,.5]$ elsewhere, and $[.5,c]$ in every family. For $R_s$ in $\mathrm O$ also use $[.37,.5]$. The respective upper bounds for $p$ are $1.207,1.233,1.258$ for $R_s$ and $P$ throughout for $R$.

All prices $\pi_i$ are positive, with possible exceptions $\pi_2$ in $\face{CBCA}$ and $\pi_3$ in $\face{CABC},\face{CBAC}$. Indeed if $G_i=g_i$ on the short credits and zero otherwise,
\[
 \pi_i=P_i+s_i\delta_i-.31\sum G_j-.193G_i+
             \sum_{j\ne i}l_j\pos{u_j-.5}.
\]
Lower bounds for $(\delta_1,\delta_2,\delta_3)$ in the three intervals are
\[
 (.0793,-.5419,-.6998),\quad (.0793,-.4841,-.6151),\quad
 (.0461,-.3561,-.4159).
\]
For the first angle take $q=p$, then $p=c$ and $z$ largest. For the second take $p$ largest, $q=c$, $z$ least. This follows from the angle derivatives and the cosine rule at $p=q$. For the third take $z$ least and the four corners in $p,q$, since $(T-XY)/\sqrt{(1-X^2)(1-Y^2)}$ for $T=1-z$ has derivative in $X$ of sign $TX-Y$, and similarly in $Y$. Substitute in the price formula using the appropriate end in each affine term. For $z\le.5$ in the four orders
\begin{equation}\label{eq:cheap2}
 \face{SHHM},\quad\face{CEBA},\quad\face{CDBB},\quad\face{CEDB}
\end{equation}
one has $\pi_1\ge\pi_2$ by $\delta_1\ge\delta_2$ and $\delta_1\ge.0793$.

At the \emph{endpoints} $z=.314,.37$ it therefore suffices to test $r{\bf e}_1,r{\bf e}_2$, just the second in \eqref{eq:cheap2}. Indeed $r=B_x$ outside $\mathrm O$, and in $\mathrm O$ every price is positive. The trial lift at $z=.314$ may exceed $.26$ because I relaxed the constraints. At $z=.5,c$ test $x=0$ and $.26{\bf e}_i$ for each possible exception $\pi_i$ above. In the interior retain \eqref{eq:long-V}.

\paragraph{The angle bounds in the short variable.}
With $p,q$ fixed, let primes denote $z$-derivatives. Put
\[
 a=1-c=11/27,\quad b=P-1,\quad
 (X,Y,T)=(1-p,1-q,1-z),\qquad\delta=T-XY.
\]
Write $J=-\alpha_3''=\delta/F^3$ and $K_i=\alpha_i''/J$ for $i=1,2$. On $c\le q\le p\le P$, $l\le z\le h$, one has $K_2\le.125$, $-\alpha_2'\le.38$ and
\begin{equation}\label{eq:zshape}
\begin{array}{ccc|ccccc}
 l&h&P&K_1\le&K_1+K_2\le&J\ge&J\le&-\alpha_1'\le\\\hline
 .314&.5&1.207&2&.25&.74&8.4&2.3\\
 .37&.5&1.233&1.82&.20&.74&5.4&1.8\\
 .5&c&1.258&1.82&.25&.47&2.3&1.12
\end{array}
\end{equation}
In the middle row $J\le4.7$ if $P=1.207$.

Indeed $\alpha_3'=1/F$ and $-\alpha_1'=(Y-TX)/((1-T^2)F)$, with $X,Y$ exchanged for $-\alpha_2'$. The minimum of $F^2=1-X^2-Y^2-T^2+2XYT$ on $[-b,a]^2$ occurs at $(-b,a)$ by concavity and $b\ge a(1-2T)$. At this corner and $T=1-l$ the minimum is positive and one gets the upper bounds for $J,-\alpha_1'$. On the middle interval the same corner and convexity of $1/F$ give
\[
 \frac{\alpha_3(.5)-\alpha_3(.37)}{.13}
 \le \tfrac12\left[\frac1{F(-b,a,.5)}+\frac1{F(-b,a,.63)}\right]
 \le\begin{cases}1.76&P=1.233,\\1.68&P=1.207.\end{cases}
\]
If $X>TY$, increasing $X$ to $Y$ and then both to $a$ decreases $F$. Hence $-\alpha_2'\le a/((1+T)F(a,a,T))<.38$ by log-concavity of this denominator and the ends $a,.686$. For the lower bound on $J$, take $T=1-h$ and put $s=\max(0,XY)$. Then $J\ge(T-s)/[(1-T)(1+T-2s)]^{3/2}$. Check $s=0,a^2$, since the derivative has sign $2T-1-s$.

For the two ratios set $u=(X+Y)/2$, $v=(Y-X)/2$, $w=v/z$ and $r=F^2/\delta$. Differentiation gives
\[
 K_1=k+D,\quad K_2=k-D,\qquad
 k=\frac{u(1+T-r)}{(1+T)^2},\qquad
 D=w\Big(3+\frac{z(1-4w^2)}{\delta}\Big)=w(1+r/z)\ge0 .
\]
I claim $k\le.125-.1v$ throughout, and $k\le\min(.10,.14-.3v)$ on the middle box. The coefficient of $u$ in $k$ increases in $T,v^2$ since $r_T=-2-r/\delta$ and $r_{v^2}=(4u^2-(1+T)^2)/\delta^2$. For $u<0$ take $T=a,v=0$ in this coefficient, then $u^2=.258^2$ as $r$ then increases in $u^2$. This gives $k\le.41|u|\le.41(b-v)$. For $u\ge0$ first raise $T$ to $t=.686$ (or $.63$ for the middle box), then raise $v$ to $a-u$. The first step keeps $F^2>0$ even for $b=.258$, and the second uses the sign of $r_{v^2}$ alone. Thus $k\le C-mv$ follows from $A_{t,C,m}(u)\ge0$ on $[0,a]$, where
\[
 A_{t,C,m}(u)=(1+t)^2(t+a^2-2au)(C-m(a-u))
 -u\big((1+t)(2t-1+3a^2-6au)+4u^2\big).
\]
For $(t,C,m)=(.686,.125,.1),(.63,.10,0)$, substitution gives $A(a)>0$ and $A(u)-A(a)\ge(a-u)(.49-2.36u+4u^2)\ge0$. The third test is given below.

For $w\le1/2$ use $z/\delta\le1/a<2.5$ to get $D\le w(5.5-10w^2)<1.60$. Otherwise
\[
 D\le w\Big(3-\frac{l(4w^2-1)}{1-l+l^2w^2}\Big),
\]
since $\delta\le1-z+z^2w^2$ and $z/(1-z+z^2w^2)$ increases for $zw<1$. The last bound is at most $1.89,1.68+.111w,1.59$ in the three rows. Combined with $v\ge lw$ and the bounds on $k$ this proves \eqref{eq:zshape} and $K_2\le.125$. In the first row $1.89+.125-.1(.314)/2<2$.

Here are the four remaining cubic tests. In order, take $A_{.63,.14,.3}$ and the three differences between the stated bounds for $D$ and the displayed rational function, multiplied by $1-l+l^2w^2$. For these cubics $B(x)=\sum b_jx^j$, use $x=u$ for the first, $x=w$ for the others, and take respectively $y=.125,.84,.75,.63$. Direct substitution gives
\[
 B(y)>.001,\quad |B'(y)|<.03,\quad
 b_2+b_3(2y+x)>.70
\]
using $x\le a$ in the first case and $x\ge1/2$ otherwise. Taylor expansion at $y$ now gives $B(x)>0$.

\paragraph{The chord in $z$.}
For $[l,h]$ in \eqref{eq:zshape} put $t=(z-l)/(h-l)$. Let $V_l,V_h$ be lower bounds on \eqref{eq:long-V} at the ends. I will use
\begin{equation}\label{eq:zpay}
 R(z,x)\ \ge\ (1-t)V_l+tV_h-t(1-t)Z,\qquad
 Z=(h-l)^2(\kappa/2+Z_e+X).
\end{equation}
The same estimate works for $R_s-n$ and for any addition affine in $z$ and independent of $x$, using corresponding endpoint bounds. Here $X,\kappa,Z_e$ bound the changes in the lift constraint, angles and edges, respectively.

For fixed lifts $x$ admissible under the original constraints at $z$, the two endpoint minima with $r(l),r(h)$ replaced by $r=r(z)$ change the chord by $-t(1-t)(r(l)-r(h))(m(l)-m(h))$. Thus $X=0$ on $[.5,c]$. For $h=.5$, let $L$ be the last column of \eqref{eq:zshape}. Take
\[
 X=2\max(Ls_1,.38s_2)
       +2s_3J_3,\qquad
 J_3=\begin{cases}
 1.68\ \text{for }R,\ 1.76\ \text{for }R_s
             &(\face{CABC},\face{CBAC}),\\
 0&\text{otherwise}.
 \end{cases}
\]
Omit $Ls_1$ for \eqref{eq:cheap2}. Indeed $m=\pos{\min(\pi_1,\pi_2)-\min(0,\pi_3)}$. In this interval only the angles in the prices vary with $z$, so the derivative and secant bounds just proved give $m(l)-m(h)\le(h-l)X/2$.

Let $A,B,D$ bound $K_1,K_2,K_1+K_2$ from above, and $J_-,J_+$ bound $J$ from below and above in \eqref{eq:zshape}. Put $\sigma=\max((D-B)s_1,Bs_2)$, using the sum instead in $\mathrm O$. One may take $\kappa=\max(J_-L_*,J_+L_*)$, where
\[
 L_*=\max\{A(w_1+Es_1)+(D-A)w_2,\,
              (D-B)w_1+Bw_2+E\sigma\}-w_3 .
\]
Indeed $K_1 W_1+K_2 W_2$ is at most the larger of $A W_1+(D-A)W_2$ and $(D-B)W_1+B W_2$, by subtracting $\min(W_1,W_2)$ from both weights. Maximizing each form less $W_3$ over the original lift cube or simplex gives $L_*$.

For the edge terms set $a=\sqrt l$, $b=\sqrt h$, $C_0=1/(2a(a+b)^2)$, $\beta=(2a+b)/(a^2 b)$. Write $P'$ for the upper bound on $p$ and define
\begin{equation}\label{eq:ze}
 Z_e=\frac{C_0}{\sqrt2}\max\left\{
 \frac{Q_1(P')(1+\beta(P'-c))}{\sqrt{P'c}},
 \frac{Q_1(P')+Q_2(P')}{P'}\right\}.
\end{equation}
Indeed the chord minus the value, divided by $(h-l)^2t(1-t)$, equals, for $-\sqrt z$ and $1/\sqrt z$ respectively,
\[
 C=\frac1{(a+b)(a+\sqrt z)(b+\sqrt z)},\qquad
 C\frac{a+b+\sqrt z}{ab\sqrt z}.
\]
Both decrease. Thus the first is at most $C_0$ and the second lies between $C_0\beta_-$ and $C_0\beta$ for $\beta_-=(2+a/b)/h$. After removing $C_0/\sqrt2$ the error is bounded by
\[
 \frac{Q_1(p)(1+\beta(p-q))+
       Q_2(q)\pos{1+\beta_-(q-p)}}{\sqrt{pq}}.
\]
This is convex in $q\in[c,p]$. The first term is immediate. For the second, $(q-c)^2/\sqrt q$ and the positive part are increasing and convex. For its linear part, the second derivative of $(q-c)(1+\beta_-(q-p))/\sqrt q$ times $4q^{5/2}$ is $\beta_-q(3q+c)-(1-\beta_-p)(q+3c)>0$. At $q=c,p$ the bounds increase with $p$. This proves \eqref{eq:ze}. One can also interpolate its two entries with weights $1-y,y$ where $y=(q-c)/(p-c)$.

It remains to provide endpoint bounds $d_l,d_h>0$ satisfying
\begin{equation}\label{eq:zrule}
 Z\le(\sqrt{d_l}+\sqrt{d_h})^2 .
\end{equation}
Indeed substituting this cost into \eqref{eq:zpay} leaves the square of $(1-t)\sqrt{d_l}-t\sqrt{d_h}$. I use strict bounds, so the result is positive.

\paragraph{Endpoint targets.}
In thousandths the first line gives $d$ for $R$, the second $d_s$ for $R_s-n$. Use the default except for the replacements shown.
\begin{equation}\label{eq:targets}
\begin{array}{c|rrrr}
 z&.314&.37&.5&c\\\hline
 1000d&42&22&12&3\\
 1000d_s&42&35&8&1
\end{array}
\qquad
\begin{array}{c|ll}
 &.37&.5\\\hline
 d&18:\face{SHHH},\face{CBAC}&27:\mathrm O,\quad16:\face{CBAC}\\
  &12:\face{CAEB},\face{CDEB}&9:\face{IDDF},\quad1:\face{PHHH}\\
  &10:\face{PHHH},\face{CBCA}&\\
  &5:\face{CEDB},\quad3:\face{CBEA},\face{CEBA}&\\
 d_s&18:\face{CDED},\face{CEDD}&27:\mathrm O,\quad10:\face{CDBB}\\
  &16:\face{CBCA},\quad10:\face{CAEB}&5:\text{all orders of }\face{BDE}\\
  &9:\face{CBEA},\face{CDEB},\quad8:\mathrm O&\\
  &5:\face{CDBB},\face{CEBA},\quad3:\face{CEDB}&
\end{array}
\end{equation}
Use $.314$ only in $\mathrm O$, where $.37$ is needed only for $R_s$. At $.314$ take $d=d_s=.022$ in $\face{OLLH}$.

On $[.37,.5]$ the switch in $\face{CEBA},\face{CDBB}$ admits a slightly better bound. Here $X=.76s_2$ comes from the second lift alone by \eqref{eq:cheap2}. When $p\ge1.1$ one may take $X=-s_2$, since $q=c$, $F^2\le1-(1-c)^2-.5^2<.777^2$, and
\[
 \alpha_2'=\frac{p-1+(1-z)(1-c)}{z(2-z)F}
 \ge\frac{.1+.5(1-c)}{.75\cdot.777}>.5 .
\]
When $p\le1.1$ the same improvement follows from the edge term. Use only the first entry of \eqref{eq:ze} as $q=c$. Replacing $P'=1.233$ by $1.1$ there gains more than $1.76s_2$. Thus $Z<.0247,.0284$, respectively.

In $\face{SHHM}$ only, at $.37,.5$ replace $d$ by $.0045(1-y)+.001y$ and prove it for
\begin{equation}\label{eq:ztilt}
 R^\flat=R+\frac{\eta(q-c)}{\sqrt{pq}}(p+q+.6z-2.433),
 \qquad \eta=.26 .
\end{equation}
Elsewhere put $\eta=0$ and $R^\flat=R$. For $p=c$ use $y=0$. The addition is affine in $z$ and nonpositive on the required region. For $\face{SHHM}$ interpolate $R^\flat$ on $[.37,.5]$ and $R$ on $[.5,c]$. In the latter case $R(.5)\ge R^\flat(.5)$ by the height bound at the given $z$. The interpolated form of \eqref{eq:ze} gives respectively $Z\le.01736(1-y)+.00303y$ and $Z\le.00426(1-y)+.00055y$. On the first interval these are below $4d$. On the second use $(\sqrt{.001}+\sqrt{.003})^2>.00746$. For the remaining rows substitute directly in \eqref{eq:zrule}. In the three intervals of \eqref{eq:zshape} the excess of the right side of \eqref{eq:zrule} over the left exceeds respectively $.0068,.00064,.0032$ for the first assertion including $\face{SHHM}$, and $.0068,.0008,.0012$ for the second.

\paragraph{The common end $z=c$.}
Use Section~\ref{sub:alllong}, whose $C$ already omits $a_*$. With $r_3=0$ the third quartic vanishes. Put $J=mC+.02927W+b'_1+b'_2$. Thus $J>.0158$ outside $\mathrm C$. Indeed only $\face{PHHH}$ needs attention in $\mathrm P$, and there $mC+.02927W>.068$, so symmetry gives $J>(.068+2\cdot.0018)/3$. In $\mathrm C$ one has $J>.0065$, and $J>.020$ except for $\face{ABC},\face{ABE},\face{BBD}$.

At $x=0$ each change to a short credit at $c$ costs less than $\rho=.0026\cdot.3954$, as $\sqrt2(c-.5)-\gamma_*<.0026$. The possible extra lift trials cost no more. Indeed $g_3=0$ in all three exceptional orders, and at $q=z=c$ also $g_2=0$ except in $\face{CABC}$, where $\pi_3\ge.6912-.6642\cdot.4159-.31\cdot.2842-.763(c-.5)>0$. Since $N\le m(1+\lambda)^2<1.315$ in the notation of Section~\ref{sub:alllong},
\[
 R>(.0065-.001)/1.315-\rho>.003 .
\]
For $R_s$ with $p\le2c$, the transfer has no sign loss and $N\le m(1+\lambda c/h)<.911$. Hence $R_s>J/.911-2\rho>n+.001$.

For $R_s$ with $2c\le p\le1.258$ the transfer is nonnegative and
\[
 -.281<\delta_2=\delta_3<-.225,\qquad \delta_1+2\delta_2>.31 .
\]
In fact the $p$-derivatives of $\delta_2$ and the sum are $(c-1)/((2-p)F)$ and $(2c-p)/((2-p)F)$, so it suffices to use the cosine rule at the two ends. Put $V=w_2+w_3-2w_1$, $E_1=d_1+e_1$. At zero lifts one linear estimate now suffices, by the row tables,
\[
\begin{aligned}
 R_s&\ge c_T+(c-.5)\sum d_i-.131\sum g_i+.31w_1\\
    &\hspace{9mm}+\min(-.281V,-.225V)+\min(cE_1,.666E_1)>.029 .
\end{aligned}
\]
The only possible extra trials are in $\face{CBAC},\face{CBCA}$, where the corresponding price is at least $.6912-.6642\cdot.281-.763\cdot.758>-.075$. Thus even there $R_s>.029-.26\cdot.075>n+.001$.

For the rest of this subsection only $z=.314,.37,.5$ remain.

\paragraph{A quartic for both assertions.}
At each remaining value of $z$ use the triangle
\[
 s=p-q=hX,\qquad r=q-c=hY,\qquad X,Y\ge0,\quad X+Y\le1,
\]
with $h=.615,.641,.666$, in order. Put
\[
 N=\frac{p+q}{2}-\frac{s}{90}-\frac{2s^2}{15},
 \qquad .99\sqrt{pq}<N\le\sqrt{pq}.
\]
For the upper bound divide $(p+q)/2-\sqrt{pq}$ by $s>0$. The quotient is at most $(u-1)/(2u+2)$ for $u=\sqrt{1+s/c}$, and
\[
 \frac1{90}+\frac{2s}{15}-\frac{u-1}{2u+2}
 =\frac{(4u-5)^2(4u+14)}{810(u+1)}.
\]
For the lower bound put $v=s/(p+q)$. Use $\sqrt{1-v^2}\le1-v^2/2$ and $p\le1.259$ to obtain
\[
 \frac{(1+v)(N-.99\sqrt{pq})}{p+q}
 \ge(1+v)(.005-v/90+.2475v^2)-\tfrac4{15}(1.259)v^2
 >(v-.3)^2(.2475v+.0485).
\]

I give three quartics $K_i$ below satisfying
\begin{equation}\label{eq:tri-angle}
 N\sum W_i\delta_i\ge\sum W_iK_i(X,Y)
\end{equation}
for every trial lift. Let $C$ be the value of \eqref{eq:allscore} at $(c,c,z)$, omitting $a_*$ and $\sum W_i\delta_i$. Keep the specified credits, the prices and all affine terms. In the credits round $\gamma_*$ up to $.128389$ and $\sqrt2(c-.5)$ up to $.130946$. Write $E_i=d_i+e_i+l_i(x_j+x_k)$. With $d'=d$ for the first assertion and $d'=n+d_s$ for the switch define
\begin{equation}\label{eq:tri-score}
\begin{aligned}
 B={}&\sum_i W_iK_i+N\big(C-d'+E_1(s+r)+E_2r\big)\\
     &+\frac{1}{\sqrt{2z}}\left\{
       Q_1(p)\left(s-z-\frac{(s-z/2)^2}{200z}\right)
           -Q_2(q)(s+z)\right\}.
\end{aligned}
\end{equation}
This bounds $N(R-d)$ or $N(R_s-n-d_s)$ from below, since $(s-z/2)^2/(2z)\ge\pos{s-z}$. Indeed subtracting $s-z$ leaves $(s-3z/2)^2/(2z)$. In the first assertion for $\face{SHHM}$ take $d'=.0045$ and add to $B$ the polynomial
\[
 .0035N r/.615+.26r\big(p+q-b-.01(2(c+h)-b)\big),
 \qquad b=2.433-.6z .
\]
This bounds $N(R^\flat-d)$ from below, by $y\ge r/.615$ and the two bounds on $N/\sqrt{pq}$.

\paragraph{Three common angular polynomials.}
Write $[P]_{ij}$ for triangular Bernstein entries in degree $m$. Thus the basis functions are $\binom mi\binom{m-i}j X^iY^j(1-X-Y)^{m-i-j}$. Here are the entries of $K_i$ in degree four, in millionths. {\small\setlength{\arraycolsep}{3.7pt}
\[
\begin{array}{cc|rrr|rrr|rrr}
\toprule
 &&\multicolumn{3}{c|}{z=.314}&\multicolumn{3}{c|}{z=.37}&
 \multicolumn{3}{c}{z=.5}\\
 i&j&K_1&K_2&K_3&K_1&K_2&K_3&K_1&K_2&K_3\\\midrule
0&0&86580&86580&-197565&74463&74463&-148250&47014&47014&-42798\\
0&1&161704&160124&-291703&155247&155226&-238063&137633&137423&-118074\\
0&2&256999&244163&-383534&259335&259389&-319906&257276&257594&-181867\\
0&3&374879&352023&-453959&385688&385461&-381796&407811&407703&-221018\\
0&4&502270&507128&-480338&559768&559911&-394174&619592&619342&-185132\\\midrule
1&0&236873&10429&-244033&220929&8079&-192590&182535&1753&-80218\\
1&1&346439&68744&-334559&343742&69618&-277852&315467&78813&-149611\\
1&2&448314&150309&-404955&489990&155462&-354284&478897&184969&-200744\\
1&3&692381&226402&-477817&677125&260120&-380138&694804&330613&-216346\\\midrule
2&0&425999&-91126&-315208&407042&-82511&-260710&354642&-62686&-137146\\
2&1&599396&-66179&-406365&565318&-37440&-366045&525653&-22602&-198259\\
2&2&601530&-15313&-469912&786239&12340&-454626&709322&86445&-234737\\\midrule
3&0&650889&-213933&-402187&626474&-194447&-345531&561162&-149640&-212742\\
3&1&705614&-218696&-487701&793152&-203875&-455621&793731&-197294&-278118\\\midrule
4&0&966280&-458339&-590518&931835&-413715&-524649&820187&-306082&-362710\\
\bottomrule
\end{array}
\]
}

By the row tables $11W_i\ge\sum W_j$. It is therefore enough to prove \eqref{eq:tri-angle} for $W=(8{\bf e}_i+{\bf1})/11$. Indeed the coefficients of these three vectors are $(11W_i-\sum W_j)/8$. For one such vector put $\psi=W\cdot K$, $\mathcal D=X\partial_X+Y\partial_Y$, $D=D_1D_2$ and $J=DF\mathcal D(W\cdot\delta)$. By the angle derivatives,
\[
\begin{aligned}
 J/h={}&W_1D_1\big((X+Y)D_2-Y\xi_3\big)
       +W_2D_2\big(YD_1-(X+Y)\xi_3\big)\\
       &-W_3\big((X+Y)D_2\xi_2+YD_1\xi_1\big).
\end{aligned}
\]

I approximate $1/F$ once. Use the constants
\[
\begin{array}{c|rrrr}
 z &h&a&b&\epsilon\\\hline
 .314&.615&.59&.139&.00121\\
 .37&.641&.6445&.1325&.00076\\
 .5&.666&.754&.114&.000275
\end{array}
\]
Then $a-b<F<a+b$ by concavity of $F^2$ at the three corners and $F^2\le z(2-z)$. Put $g=3b^2/4$, $U=F^2+3a^2-g$, $V=a(3F^2+a^2-g)$. One has
\[
 |FU-V|=|(F-a)^3-g(F-a)|\le b^3/4<\epsilon F U
\]
by the two endpoints and the extrema at $F-a=\pm b/2$. Consequently, with $A=N^2DV$,
\[
 \begin{aligned}
 A\mathcal D(W\cdot\delta-\psi/N)&\ge L,\qquad
 P_{ij}=[N^2 JU]_{ij},\\
 [L]_{ij}&=P_{ij}-\epsilon|P_{ij}|-
       [DV(N\mathcal D\psi-\psi\mathcal DN)]_{ij},
 \end{aligned}
\]
using degree twelve. Here the absolute value is taken on each entry, by nonnegativity of the Bernstein basis.

Put $t=X+Y$. For a polynomial of degree at most twelve write $\widehat P_{ij}=\binom{12}i\binom{12-i}j[P]_{ij}$, the ordinary coefficient of $X^iY^jZ^{12-i-j}$ after homogenizing with $X+Y+Z=1$. Degrees below twelve are raised by multiplication by powers of $X+Y+Z$. With $d=i+j$, take $\widehat H_{00}=0$ and
\begin{equation}\label{eq:tri-rec}
 d\widehat H_{ij}=\widehat L_{ij}
    +\tfrac56(13-d)(\widehat H_{i-1,j}+\widehat H_{i,j-1})
    \qquad(1\le d\le12),
\end{equation}
omitting missing terms. This is just a running sum on a triangle. Equivalently, without the multinomial factors,
\[
 d[H]_{ij}=[L]_{ij}+\tfrac56(i[H]_{i-1,j}+j[H]_{i,j-1}).
\]
Since $[L]_{00}=0$, this is equivalent to
\[
 L=(1-t/6)\mathcal DH+2tH .
\]
Indeed on homogeneous forms of degree twelve, $\mathcal DH=12H-\partial_Z H$ when restricted to $X+Y+Z=1$.

For each factor $Q=N,D_1,D_2,V$ put $k_Q=\min_{(1,0),(0,1)}\mathcal DQ/Q$. Here are the bounds by substitution, taking all three weights.
\[
\begin{array}{c|ccc}
 z&.314&.37&.5\\\hline
 10^6(cW\cdot\delta-\psi)(0,0)>&1&1&1\\
 10^8\min_{i+j>0}[H]_{ij}\ge&9&12&4\\
 2k_N+k_{D_1}+k_{D_2}+k_V>&-1.96&-1.74&-1.29
\end{array}
\]
No edge minimization is needed. Each $Q$ is a positive concave quadratic, so $Q-\mathcal DQ\ge Q(0,0)>0$. Thus $k_Q<1$ and $\mathcal DQ-k_Q Q$ is concave, hence nonnegative on $t=1$. On each ray, with primes denoting derivatives in $t$, the product $A$ is log-concave. It follows that $A'/A\ge (A'/A)(1)>-2$.

Finally put $\Delta=W\cdot\delta-\psi/N$. Then
\[
 A\mathcal D\left(\Delta-\frac{(1-t/6)H}{A}\right)
 \ge tH\left(\frac{13}6+(1-t/6)\frac{A'}A\right)\ge0.
\]
Since $H(0,0)=0$ and $H\ge0$, one has $\Delta\ge\Delta(0,0)>0$. This proves \eqref{eq:tri-angle}.

\paragraph{The remaining signs.}
For the first assertion take the degree-four entries of $B$ in $s/.615,r/.615$. For the switch take the degree-four entries at $r=0$ in $s/h$. In both cases take the minimum of each entry over the trial lifts. The following minima for the orders with all entries positive allow for the rounding below.
\[
\begin{array}{c|rr|rr}
  &\multicolumn{2}{c|}{\text{first assertion}}
  &\multicolumn{2}{c}{\text{switch}}\\
 z&\#&\min&\#&\min\\\hline
 .314&9&.005461&9&.015513\\
 .37&70&.000075&78&.000093\\
 .5&78&.000100&79&.000215
\end{array}
\]
There is no need to expand each row. With $h'=.615$ or $h$ and $(i)_a=i(i-1)\cdots(i-a+1)$, the binomial theorem gives
\[
 [s^a r^b(s+r)^k]_{ij}=(h')^{a+b+k}\,
       \frac{(i)_a(j)_b(i+j-a-b)_k}{(4)_{a+b+k}} .
\]
Thus one may collect the ten coefficients of $(W_1,W_2,W_3,C-d',E_1,E_2,a_1,b_1,a_2,b_2)$ once and take a dot product for each row, adding the correction in $\face{SHHM}$. For the switch take $j=0$. For the first assertion the common angular entries in this scale are obtained with $v=.615/h$ by
\[
 [K(vX,vY)]_{ij}=\sum_{\mu\le i,\ \nu\le j}
 \binom i\mu\binom j\nu v^{\mu+\nu}(1-v)^{i+j-\mu-\nu}
 [K]_{\mu\nu}.
\]

Sheet~S3 of the supplementary file lists each of these ten common factors rounded down in millionths. Add one unit to a factor when its multiplier is negative. Add the $\face{SHHM}$ correction rounded down when applicable. Round the resulting dot product down to a whole number of millionths.

In the remaining orders for the first assertion take the minimum in each block of fixed $i$ to obtain a quartic lower bound in $s/.615$. In $\face{SHHM},\face{IDDF}$ take instead fixed $j$, giving a quartic in $r/.615$. These follow by summing the Bernstein basis within each block. In $\face{PHHH}$ use $(r+s/2)/.615$ and these lower entries in millionths,
\[
 \begin{array}{c|rrrrr}
 .37&61160&22404&-7176&-21143&39417\\
 .5&37853&-778&-19197&-125&96814
 \end{array}
\]
since the triangular entry of this quartic with entries $v_k$ is $2^{-i}\sum_{a=0}^i\binom ia v_{j+a}$, below the corresponding entry of $B$ by substitution.

For eighteen of the remaining twenty-eight quartics use $\tau=1$ in \eqref{eq:integer-square}. Here are the ten changes.
\[
\begin{array}{c|ll}
 z&\text{first assertion}&\text{switch}\\\hline
 .37&\face{SHHM}\ 10,\ \face{PHHH}\ 5/3&
       \face{CBCA}\ 5/2,\ \face{CEBA}\ 3/2,\ \face{CDBB}\ 4/3\\
 .5&\face{SHHM}\ 3,\ \face{PHHH}\ 3/4,\ \face{IDDF}\ 23&
        \face{CEBA}\ 6/5\\
 &\face{CEBA}\ 3/2&
\end{array}
\]
This proves both endpoint assertions and completes the chord in $z$.

\subsection{The region below the switch}\label{sub:noside}

Suppose $K\le t_i\le\contact(1+x_j,1+x_k)$ for each $i$. Use the short-side credit also at the switch $K$. I reduce each dot to contact or to $K$, with one further possibility, $.5$, in the last family. Put $E=.26$.

\paragraph{A test for concavity.}
Write $t=t_1,X=t_2,Y=t_3$ and $W_i=w_i+s_i x_i$. The transfers and credits are affine between the indicated break points, so only the angles enter the second derivative. Here is a test involving just the three weights. Outside family $\mathrm O$ one has $K\le t,X,Y\le.63$. Put
\[
 m=(W_2+W_3)/2,\qquad d=|W_2-W_3|/2 .
\]
If $X,Y\ge l$, then $R$ is concave in $t$ on each piece whenever $W_1\ge um+vd$, with either line of
\[
\begin{array}{c|cc}
 l&u&v\\\hline
 K&.257&2.186\\
 .5&.217&1.417
\end{array}
\]
Indeed put $a=1-t,b=1+t,h=t-XY$, $s=X+Y$ and, interchanging the last two positions if necessary, $D=Y-X\ge0$. Thus $h>0$. Writing $d'=(W_2-W_3)/2$, the angle derivatives give
\[
\begin{aligned}
 P:=-F^3R''&=W_1h+ms\,U-d'D\,V,\\
 U&=F^2/b^2-h/b=3(1+XY)/b-2-s^2/b^2,\\
 V&=F^2/a^2+h/a=3(1-XY)/a-2-D^2/a^2 .
\end{aligned}
\]
Since $V>0$ replace $d'$ by $d$. By linearity and $0\le d\le m$ one needs only $(W_1,m,d)=(u,1,0),(u+v,1,1)$.

In the first case $P_t=u-(s/b)(1+h/b+2F^2/b^2)<0$. Also
\[
 P_{XX}=-6(X-tY)(m/b^2+d/a^2),\qquad
 P_{YY}=-6(Y-tX)(m/b^2-d/a^2).
\]
In the first case the three unordered corners in $X,Y$ at $t=.63$ therefore suffice. They give $P>.00015$. In the second, $P_{XX}<0$, so take $X=Y$ or $X=l$. Equality was covered by the first case. At $X=l$ one has $P_{YY}>0$ and, at $Y=.63$,
\[
 P_Y=-(u+v)l+3\left(
 \frac{1+l^2+2lY}{b}-\frac{s^2}{b^2}
 -\frac{1+l^2-2lY}{a}+\frac{D^2}{a^2}\right)<-.84
\]
by bounding each denominator separately. Hence take $Y=.63$. At $(X,Y)=(l,.63)$ one has
\[
 P_{tt}/6
 =s\,\frac{(1+XY)b-s^2}{b^4}
 -D\,\frac{(1-XY)a-D^2}{a^4}<0 .
\]
Both fractions decrease in their displayed arguments $b,a$, respectively, since $4s^2<3(1+XY)(1+K)$ and $4D^2<3(1-XY)(.37)$. Thus $t=K$ gives the upper bound. At $t=K,.63$ the values of $P$ exceed $.0005$. This proves the test.

\paragraph{Applying the test.}
Sort the three weights as $a\le b\le h$. Since $0<v-u<2$, the least of the three values $W_1-um-vd$ occurs with $W_1=a$ and equals
\[
 a+\tfrac12(v-u)b-\tfrac12(v+u)h .
\]
Bound $a,b$ below by the two smallest unlifted weights and $h$ above by $\max_i(w_i+Es_i)$. The following triples make the display positive in the indicated line of the test.
\[
\begin{array}{c|l|rrr}
 &\text{rows}&a\ge&b\ge&h\le\\\hline
 1&\mathrm S,\mathrm P,\mathrm I\text{ except }\face{HMX},\face{RRT}&1&1&1.501\\
 1&\face{ABC},\face{BBC}&.5467&1.1645&1.296\\
 1&\mathrm C\text{ except }\face{ABC},\face{BBC},\face{ACX}&1.1645&1.1645&1.725\\
 2&\mathrm S\face{HMX}&.6464&1.0133&1.501\\
 2&\mathrm I\face{RRT}&.2986&1&1.094
\end{array}
\]

In $\mathrm S\face{HMX}$, $\mathrm I\face{RRT}$ and $\face{ACX}$ first move to contact the dots opposite $\face H$, both $\face R$'s and $\face A$, respectively. Their transfer slopes and credits vanish. In
\[
 -F R'=W_1-\frac{W_2(Y-tX)+W_3(X-tY)}{1-t^2}
\]
both fractions are below $.62$, by taking $Y=.63,X=K$ or the reverse and checking the two ends in $t$. Hence $-FR'>0$ for all four moves. For $\mathrm I\face{RRT}$ the second line of the test now covers the remaining dot. It also covers the last two dots in $\mathrm S\face{HMX}$ when both fixed dots are at least $.5$. Otherwise the smaller fixed dot is opposite the lighter of the two fixed corners, so $d'\le0$ and $W_1>.257m$ suffices.

\paragraph{The small weight in $\face{ACX}$.}
Keep the dot opposite $\face A$ at contact. For either of the two remaining dots I show
\[
 R''\le 4.8x_{\face A}.
\]
In this paragraph write $X$ for the fixed dot opposite $\face A$ and $Y$ for the other fixed dot, so $D=Y-X$ may be negative and $d'=(W_{\face A}-W_{\rm other})/2$ is in $[.2,.5]$. At $X=Y=r=s/2$ one has $P\ge0$ since $W_1\ge.2m$. Indeed the coefficient needed to replace $.2$ is nonpositive for $t\le.5$, and otherwise it is at most $4(2t-1)^{3/2}/b^2<.2$. For the latter inequality put $y=\sqrt{2t-1}$ and use
\[
 4y^3(t-r^2)-2r\bigl((2t-1)b+(1-3t)r^2\bigr)
 =2(r-y)^2\bigl((3t-1)r+2ty\bigr).
\]

Returning to the given $X,Y$ at fixed sum, $h$ increases by $D^2/4$ and $U$ decreases by $3D^2/(4b)$. Hence $P\ge-.64D^2-d'DV$, since $m<.95$. Throughout this box $F>.594$. To see this, the dots are at most $.63$ and sum to at most $1.76$ by separation. Increase them to sum $1.76$, which decreases $F^2$. At fixed sum of two dots $F^2$ is concave in one, so the minimum occurs at $.63,.63,.5$. If $D\le0$ then $P\ge0$ since $d'V\ge .2(.594)^2/(1-K)^2>.64(.223)$. For $D>0$ the dots $X,Y$ share one neighbor of lift $x$. By \eqref{contact}, $2X\ge1+x$ and $2Y\le1+x+x_{\face A}$, so $D\le x_{\face A}/2\le.13$. Thus
\[
 R''\le D\left(
 \frac{.64(.13)}{.594^3}
 +\frac12\left(\frac1{.37^2(.594)}
 +\frac{.465}{.37(.594)^3}\right)\right)<4.8x_{\face A}.
\]
On an interval of width $h$, subtract $Mt^2/2$ to see that $R''\le M$ costs at most $Mh^2/8$ below the chord for $M\ge0$. Each smooth piece has width at most $.63-K<.2226$. Since $2(4.8)(.2226)^2/8<.06$, deduct $.06$ from the price at $\face A$ in this row for the endpoint calculations below.

\paragraph{The five basic rows.}
Here $t,X,Y\le .6851$, with $F>0$ by separate concavity of $F^2$ and the corners. Put $N=-F R'$. In this family there are no transfers or credits. Direct differentiation gives
\[
 \bigl((1+t)N\bigr)'=W_1+\frac{(W_2-W_3)(X-Y)}{(1-t)^2}.
\]
This is positive, so $R'$ can only change from positive to negative. Indeed the difference of the two weights is at most $.2288$ in absolute value unless one of them is of type $\face F$, and $.2288(.6851-K)/.3149^2<1$. In the exception let $x$ be the lift at the other corner. By convexity of $\contact(1.26,1+x)$ in $x$, $t\le.63+.212x$. The possible loss is therefore at most
\[
 \frac{(.4388-.3857x)(.6851-K)}{(.37-.212x)^2}
 \le .949<1,
\]
using the increasing function at $x=E$.

\paragraph{Endpoints.}
Thus every dot may be taken at contact or at $K$, with the additional choice $.5$ only at a convex kink. In the last family the slope in $z_i$ jumps by $l_i(x_j+x_k)-(\sqrt2-.62)g_i$ at $z_i=0$. The only possible extra choices are therefore the dots opposite $\face X$ in $\face{ACX}$ and $\face C$ in $\face{ABC},\face{BBC}$.

\paragraph{Two or three switches.}
Write $P_i$ for the corner price including the preceding deduction. Here and at three contacts absorb the credits by setting
\[
 p_i=P_i-.503g_i-.31(g_j+g_k),\qquad
 \widehat d_i=d_i-
 \begin{cases}\sqrt2\,g_i&\text{at a switch},\\ .62g_i&t_i\ge.5.
 \end{cases}
\]
Put $k=c-.5$. Three switches give equal deviations $>.04615$. Thus the constant and the coefficient of $x_i$ are bounded below by
\[
 a_*+c_T+.04615\sum_i w_i+k\sum_i\widehat d_i,\qquad
 p_i+.04615s_i+k(l_j+l_k).
\]

Now let $t_1=t_2=K$ and $t_3=.5+v$ with $0\le 2v\le x_1+x_2$. Here $v\le .186$ in the cube and $v\le.13$ otherwise. I use
\[
 \delta_1=\delta_2\ge .079339+.35v,\qquad
 \delta_3\ge -.072219-1.405v .
\]
Indeed with $z=.5-v$, $F^2=z(2(1-K^2)-z)$, the first derivative in $v$ is $K/((2-z)F)>.35$ since the concave denominator lies below its tangent at $.47$, at most $1.16$. The derivative of $\delta_3$ is $-1/F$, decreasing, so use the chord at $0,.186$. At $v=.186,.13$ the values of $\delta_3$ exceed $-.3334,-.2502$ respectively.

Put $b_0=.3334$ in the cube, $.2502$ otherwise. The constant term is bounded below by
\[
 a_*+c_T+.079339(w_1+w_2)-.072219w_3+k(\widehat d_1+\widehat d_2).
\]
The lift coefficients are bounded below by the entries of
\[
 (p_1,p_2,p_3)+(.0793s_1,.0793s_2,-b_0s_3)
 +k(l_2,l_1,l_1+l_2)
 -\tfrac12[1.405w_3-.35(w_1+w_2)+\widehat d_3]_+(1,1,0).
\]
Here are lower bounds by substitution, in thousandths, allowing each choice of the third corner. The three-switch lift coefficients all exceed $.346$.
\[
\begin{array}{l|rrrrr}
 &\mathrm O&\mathrm S&\mathrm P&\mathrm I&\mathrm C\\\hline
 \text{three switches, constant}&138&106&110&133&33\\
 \text{two switches, constant}&54&53&54&55&11\\
 \text{two switches, least lift coefficient}&53&47&47&108&10
\end{array}
\]
This leaves three contacts and the cases in which one dot is $K$ or $.5$ and the other two are at least $.5$.
\subsection{When the three neighbors touch one another}\label{sec:three-contacts}

A single quadratic estimate suffices on the whole lift region. Keep the adjusted prices $p_i$ and use $\widehat d_i=d_i-.62g_i$. Write $\rho=\sqrt2/3$.

\paragraph{The contact identity.}
Write $u_i=1+x_i$, $D_i=u_i^2-1$ and
\[
 B=2+\sum_iD_i-\tfrac12\sum_{i<j}(D_i-D_j)^2,\qquad
 P_{ij}=3+2(D_i+D_j)-(D_i-D_j)^2.
\]
Here $2\le B<3.77$ since $0\le D_i\le.5876$ and $B-2=\sum_i D_i(1-D_i)+\sum_{i<j}D_iD_j$. At contact $t_k=(1+D_i+D_j)/(2u_i u_j)$ and $F^2=B/(4\prod u_i^2)$. The cosine law and one differentiation give
\[
 \cot\alpha_i=
 \frac{1+D_j+D_k+D_i(D_j+D_k)-D_i^2-D_jD_k}
 {2u_i\sqrt B},\qquad
 -\partial_{x_j}\alpha_i
 =\frac{2u_i u_j(1+D_i+D_j-2D_k)}{P_{ij}\sqrt B}.
\]
Indeed $1+\cot^2\alpha_i=P_{ij}P_{ik}/(4u_i^2B)$. Now $4B+(1+D_i+D_j-2D_k)^2=3P_{ij}$, so a second differentiation gives the same function for every corner,
\[
 \partial_{x_j}\partial_{x_k}\alpha_i=
 J(u_i,u_j,u_k):=\frac{6u_i u_j u_k}{B^{3/2}}.
\]

Let $U(a),-V(a),-V(a)$ be the deviations with lifts $(a,0,0)$. Let $L(a,b)$ be $-\partial_{x_j}\alpha_i$ at $(x_i,x_j,x_k)=(a,b,0)$ and $T(a,b)=\int_0^a\int_0^b\partial_1L(s,t)\,\dd t\,\dd s$. Integrate the mixed derivative first with $x_i$ fixed, then express the two boundary differences by integrating $\partial_1L$. This gives
\begin{equation}\label{eq:contact-id}
\begin{aligned}
 \delta_i={}&U(x_i)-V(x_j)-V(x_k)-T(x_i,x_j)-T(x_i,x_k)\\
 &+\int_0^{x_j}\int_0^{x_k}J(u_i,1+s,1+t)\,\dd t\,\dd s .
\end{aligned}
\end{equation}

\paragraph{Bounds on the integrals.}
Write $W_i=w_i+s_i x_i$ and $\bar w_i=w_i+Es_i$. After multiplication by $W_i$, the double integral in \eqref{eq:contact-id} is at least $J_i^*x_jx_k$, with
\[
 J_i^*=\begin{cases}
 1.74 w_i&(\mathrm O),\\
 \min(1.976w_i,1.885\bar w_i)&\text{otherwise}.
 \end{cases}
\]
Indeed, for $S=\sum D_i$,
\[
 J\ge 6\left(\frac{1+S/3}{2+S}\right)^{3/2}.
\]
To see this, equalize two $D$'s at fixed sum. If their values are $m\pm\sqrt y$, then $J^2$ is proportional to $((1+m)^2-y)/(B|_{y=0}-3y)^3$, increasing in $y$ since $B<3.77$ and $(1+m)^2-y\ge1$. Thus the minimum occurs at equality. The bound is decreasing and convex in $S$. Use Jensen's inequality with the mean of $S$ at most $.5876+2(E+E^2/3)$ in the cube. Under the additional budget, with $a=x_i$, the mean is at most $2a+a^2+(E-a)+(E-a)^2/3\le .5876-1.17(E-a)$ by the chord. The tangent to the lower bound at $.5876$ thus gives a mean of at least $1.885+.35(E-a)$ for $J$. Its product with $w_i+s_i a$ is concave in $a$, giving the stated minimum.

There is also
\begin{equation}\label{eq:T-bound}
 T(a,b)\ge0,\qquad T(a,b)+T(b,a)\le \tau ab .
\end{equation}
Here $\tau=1.262$ in family $\mathrm O$ and $1.21$ otherwise. Put $u=1+a,v=1+b$, $z=(u^2+v^2-1)/(uv)$ and $J_0=J(u,v,1)$. Then $1\le z<1.371$ by monotonicity and $L=2z/((4-z^2)uv\sqrt{3-z^2})$. Differentiation yields
\[
 L_a+L_b=J_0(u+v)\frac{z^3+6}{3(z+2)^2},\qquad
 L_a-L_b=J_0(u-v)\frac{6-z^3}{3(2-z)^2}.
\]
The first fraction lies between $1/4$ and $7/27$ by $z^3-\tfrac34z^2-3z+3>0$ (use the tangent at $1.28$) and $(z-1)(26-2z-9z^2)\ge0$. The second is positive, increasing and below $2.93$.

Both $J_0$ and $(u+v)J_0$ are separately convex. For the latter the second derivative in $u$, multiplied by $u^2/((u+v)J_0)$, is
\[
 12u^4/B+2h-(9+6h)r+15r^2,\qquad
 h=u/(u+v),\qquad r=u^2(1+D_j-2D_i)/B .
\]
For $J_0$ put $h=0$ and use the multiplier $u^2/J_0$. Both expressions are positive by $B<3.77$, $h<.56$ and completing a square. Thus $1.74<J_0<2.252$ by the bound at $S\le2(.5876)$ and the corners of the square. At fixed $a$ the integral of $2L_a$ from $0$ to $b$ is therefore at least $1.74b/2-2.252(2.93)b^2/2\ge0$. For the sum in \eqref{eq:T-bound}, average $\tfrac7{27}(u+v)J_0$ on the rectangle. Its values at the corners of the full square are below $1.100,1.320,1.308$ for zero, one and two nonzero lifts. Integrating their bilinear interpolant bounds the average by
\[
 1.100+.110(a+b)/E-.058ab/E^2.
\]
This is increasing in both lifts and at most $1.262$. For $a+b\le E$ it is at most $1.210$.

\paragraph{One lift.}
With only $a=x_i$ positive the deviations are $U(a),-V(a),-V(a)$ in cyclic order, vanishing at zero. With $\rho=\sqrt2/3$,
\[
 V'(a)=m(a)=\frac{2}{(4-(1+a)^2)\sqrt{3-(1+a)^2}},
 \qquad U'(a)=(1+a)m(a).
\]
For the second identity use $\alpha_i=2\arcsin(1/\sqrt{4-(1+a)^2})$. The bounds needed are
\begin{equation}\label{eq:contact-ray}
\begin{aligned}
 U(a)&\ge\rho a+.51a^2+.45a^3,\\
 V(a)&\le\rho a+.275a^2+.37a^3\le .568a,\\
 2V(a)-U(a)&\le\rho a+.04a^2+.111a^3 .
\end{aligned}
\end{equation}
Indeed $m/\rho$ is the product of $(1-(2a+a^2)/3)^{-1}$ and $(1-a-a^2/2)^{-1/2}$. Its coefficients are positive and the first three are $1,7/6,125/72$. Also $(1-a)m(a)=2/((3+a)\sqrt{2-2a-a^2})$ has nonnegative coefficients. In the second factor above each coefficient is at least half its predecessor by differentiation of the series, so the alternating terms from $(1+a/3)^{-1}$ can be paired. Integrating gives the lower bound and bounds the two upper remainders by their endpoint values after division by the first omitted power. The quadratic coefficients of $V,2V-U$ are $7\rho/12,\rho/12$. At $.26$ the values of $V,2V-U$ are below $.147604,.127164$, respectively, by the cosine rule and Section~\ref{num:round}.

\paragraph{A single quadratic test.}
At contact $z_i\le0$, so after absorption of the credit the remaining transfer is $\widehat d_i z_i$. Put $h_i=w_j+w_k$, $m_i=\min(w_i,h_i/2)$ and $\chi=0$ in family $\mathrm O$, $1$ otherwise. Define
\begin{equation}\label{eq:contact-test}
\begin{aligned}
 A_i&=p_i-\tfrac12(\widehat d_j+\widehat d_k)+\rho(w_i-h_i),\\
 B_i&=\rho s_i+.51w_i-.275h_i,\qquad
 G_i=.51s_i+.45w_i-.37h_i+.179m_i,\\
 N_i&=B_i+[A_i]_+/E-
 \min\bigl(E[-G_i]_+,[-G_i]_+^2/(1.8s_i)\bigr),\\
 C_i&=J_i^*-\tau\max(\bar w_j,\bar w_k)
 -.568(s_j+s_k)+\min(1.276\widehat d_i,1.5\widehat d_i)+\chi(A_j+A_k)/E .
\end{aligned}
\end{equation}
Omit the quotient in the minimum when $s_i=0$. I claim that
\begin{equation}\label{eq:contact-quadratic}
 R\ge a_*+c_T+\sum_i\bigl(-[-A_i]_+x_i+N_i x_i^2+C_i x_jx_k\bigr).
\end{equation}

To see this, insert \eqref{eq:contact-id}. The pure angular terms at $x_i=a$ are $(w_i+s_i a)U(a)-h_iV(a)$. Use $m_i$ copies of the last line of \eqref{eq:contact-ray} and the first two lines for the remainder. Adding the prices and the linear part of $z_i=-(x_j+x_k)/2+c_{\rm sep}x_jx_k/2$ gives the lower bound
\[
 A_i a+B_i a^2+G_i a^3+.45s_i a^4 .
\]
For $G_i a+.45s_i a^2$, use $a\le E$ or complete a square, taking the better bound. The budget enters through
\[
 [A_i]_+x_i\ \ge\
 [A_i]_+x_i^2/E+\chi A_i x_i(x_j+x_k)/E .
\]
For the remaining mixed terms use \eqref{eq:T-bound} and $V(a)\le .568a$. In the budgeted case $1.276<c_{\rm sep}/2\le1.5$ by $(1+x_j)(1+x_k)\le(1+(x_j+x_k)/2)^2$. In the cube all $\widehat d_i$ vanish. This proves \eqref{eq:contact-quadratic}.

Substitution gives $N_i>.002$ everywhere. Here are all cases with $C_i<0$, up to symmetry. In thousandths, I round the magnitude up and the two available squares down.
\[
\begin{array}{c|rrrrr}
 &\mathrm O\face{HLL}&\mathrm O\face{LLL}&\mathrm O\face{FLL}
 &\face{BDE}&\face{DDE}\\\hline
 i&\face L&\face L&\face L&\face B&\face D\\
 -C_i&62&87&295&260&49\\
 \min(N_j,N_k)&91&150&160&253&154\\
 \max(N_j,N_k)&104&150&1070&277&178
\end{array}
\]
Thus $[-C_i]_+\le\sqrt{N_jN_k}$, so each negative mixed term uses at most half the squares at its two endpoints. All $A_i\ge0$ except in $\mathrm P\face{LLL}$, where $A_i>-.000205$, $N_i>.134$ and all $C_i>0$. Completing three squares costs at most $3(.000205)^2/(4\cdot .134)<a_*$.

\subsection{Two demands on the lifts}\label{sec:dem20}

I have reached $q,z\le .5$ with $p\ge c$. At $p=c$ use the stronger short-side credit if required. Also include the three cases $p=.5$ left by the short-side argument. Fix the order of the letters, writing e.g.\ $\mathrm S\face{XHM}$ for the order opposite $p,q,z$. For the last seven rows I use $\mathrm C$ as family letter. I put a superscript $c$ or $h$ on their orders to distinguish the short-side evaluations at $p=c$ or $p=.5$ from the long-side formula. In these evaluations retain the deduction of $.06$ at $\face A$ in $\face{ACX}$.

Write $X=1-q$, $Y=1-z$, $v=X+Y-1$, $g=1-v$, $d=X-Y$ and $t=1-p$. Thus $1-2q=v+d$ and $1-2z=v-d$. At a long side put
\[
 \lambda=(p-c)/g,\qquad
 0\le\lambda\le 2-2\sqrt{.829c}<L:=.59821,\qquad
 p\le m(g)-.024d^2.
\]
These follow from \eqref{eq:longheight} since $p\le m(g)\le1.171$ and $1/1.171-.829>.024$. In the budgeted families separation gives $0\le v-|d|\le v+|d|\le E=.26$, so $X,Y\in[.5,.63]$. In the two short-side evaluations put $\lambda=0$, keeping $p$ at the specified value.

\paragraph{Angles and prices.}

Let $\delta_i=\alpha_i-\alpha_0$, $\Omega=\sum\alpha_i-\pi$, $\beta=\arctan((g-p)/F)$ and
\[
 \Psi=\tfrac12\left(\arctan((p+d)/F)-\arctan((p-d)/F)\right).
\]
The identities needed below are
\begin{align}
 F^2&=(2-p)(g^2-d^2)/2-(g-p)^2,\qquad
 \Omega=2\arctan(F/(4-g-p)),\nonumber\\
 \alpha_1&=(\Omega+\pi)/2-\beta,\qquad
 (\alpha_2,\alpha_3)=\bigl((\Omega+\pi)/4+\beta/2\bigr)(1,1)
                         +(-\Psi,\Psi).                     \label{eq:angles20}
\end{align}
The two arctangents in $\Psi$ and the angle $\beta$ are the three angles $\beta_i=\arctan((p+q+z-2u_i)/F)$ with $(u_i)=(p,q,z)$. Tangent addition and the cosine rule give $\alpha_i=\beta_j+\beta_k$ since these sums lie in $(0,\pi)$. Adding the three arctangents gives the formula for $\Omega$ by the same rule. Hereafter $h'=4-g$. The following reduction is for the families with $\sum x_i\le E=.26$. I give the argument for the five rows without this budget separately.

To extend the test to the same interval $[0,L]$ at every point, subtract from $R$ the nonnegative quantity
\begin{equation}\label{eq:allowance}
 \nu\left(m(g)-p-.024d^2\right)+\eta\left(E-\sum x_i\right).
\end{equation}
Both coefficients vanish in short-side evaluations. On the long side use $\nu=0$ except for $\lambda\ge .575$ in these orders, with the family letter understood for the last four.
\[
\begin{array}{c|rrrrrrrr}
 &\mathrm S\face{XHM}&\mathrm P\face{LHH}&\mathrm I\face{DFR}&
 \mathrm I\face{RRF}&\face{ABE}&\face{BDE}&\face{BBD}&\face{EDD}\\\hline
 \nu&.15&.26&.1&.1&.88&.28&.49&.38
\end{array}
\]
For $\lambda\ge.45$ use $\eta=1.25(\lambda-.45)$ in $\mathrm C\face{BCA}$ and $\eta=.2$ in $\mathrm C\face{ABE}, \mathrm C\face{BDE}$, otherwise $\eta=0$.

Let $P'_i=P_i-.503G_i-.31(G_j+G_k)$, where $G_i=g_i$ except that $G_1=0$ on the long side. These are the prices after absorbing the credits. The coefficients of the lifts in the reduced score are
\[
 P'_i+s_i\delta_i+\eta+
 \begin{cases}0&i=1,\\ l_1(p-.5)&i=2,3.\end{cases}
\]
They are nonnegative. Indeed $P'_1\ge.2779$ and $\delta_1\ge0$ by the cosine rule. For $i=2,3$ a lower bound on the coefficient is
\begin{equation}\label{eq:piouter}
 \pi_i=\left[P'_i-s_i b+\eta+
 l_1\bigl(k+\lambda r\bigr)\right]_+,\quad
 r=\begin{cases}.74&l_1\ge0,\\1&l_1<0,\end{cases}
\end{equation}
where $k=c-.5$ except that $k=0$ at $p=.5$ and
\[
\begin{array}{c|rrrr}
 \lambda&0& (0,.234)&[.234,.45)&[.45,L]\\\hline
 b&.23&.354&.513&.661 .
\end{array}
\]
For $\delta_i\ge-b$ take $X,Y$ at the four corners of $[.5,.63]^2$ and $\lambda$ at the upper end. This works by separate concavity (Lemma~\ref{lem:square}) and monotonicity in $\lambda$. At $p=.5$ simply increase $p$ to $c$ first. Outside $\mathrm C\face{BCA}$ the argument of the positive part exceeds $.027$ by substitution at the ends of the indicated intervals, using both limits at a jump. In $\mathrm C\face{BCA}$ check the actual coefficients at the same four corners at $\lambda=.45,L$, obtaining lower bounds $.015,.020$, respectively. Up to $.45$ they decrease since $l_1=-.763$. Thereafter they are concave. Indeed $t<XY$, so both $1/F$ and $(Y-tX)/(1-t^2)$ increase with $p$ in $-\partial_\lambda\alpha_2=g(Y-tX)/(F(1-t^2))$. For the second factor use $2tY<2XY^2<X$. The other angle is symmetric.

Four orders can be omitted before doing any more arithmetic. Here $\delta_1>.128$ and $\delta_2,\delta_3\le0$ on the long side. The latter follows by taking $t=K$ in $\cos\alpha_2=(X-tY)/\sqrt{(1-t^2)(1-Y^2)}$, then $X=.5$ and $Y=.63$. Subtract the score on the right from that on the left in this table.
\[
\begin{array}{cc|l}
 \face{SHLL}&\face{SLLL}&(.4571-.565x_1)\delta_1-.048x_1\\
 \face{PHLL}&\face{PLLL}&(.4434-.3708x_1)\delta_1-.0743x_1\\
 \face{IFDD}&\face{IDDD}&(.4345-.5328x_1)\delta_1-.095x_1\\
 \face{IFRD}&\face{IDDD}&(.4345-.5328x_1)\delta_1+.125x_1
\end{array}
\]
The last column gives positive lower bounds for the differences. Indeed the signed edge terms cancel and the omitted lift terms are nonnegative.

\paragraph{Six triangles.}
Let $a=x_1$. By \eqref{contact} the lift $x=x_2$ satisfies $v-d\le a+x-ax\sigma(a,x)$, with $\sigma(a,x)=(3+a+x)/((1+a)(1+x))$. Since $a\sigma\le3E<1$, $x_2,x_3$ are at least $(1+2.58a)[v-d-a]_+,(1+2.58a)[v+d-a]_+$, respectively, since
\[
 1/\sigma(a,x)-a=\frac{1+x-2a-a^2}{3+a+x}
 \le\frac{1.26}{3.26}<1/2.58 .
\]
Adding the demands gives $a\ge\max(0,2v-E)$, and $\max(0,2v-E)\le v-|d|$ since $v+|d|\le E$. The reduced cost at fixed dots with these lower lifts is piecewise concave in $a$ and increasing beyond $v+|d|$. Hence take $a=\max(0,2v-E),v-|d|,v+|d|$. One only needs a lower bound, so a trial point may exceed the original budget.

Write $e=E/2=.13$. The first two choices give the four faces of the tetrahedron
\begin{equation}\label{eq:tet20}
\begin{gathered}
 o+A+B+C=1,\qquad o,A,B,C\ge0,\qquad oABC=0,\\
 v=EA+e(B+C),\quad d=e(C-B),\qquad
 (x_1,x_2,x_3)=E(A,B,C).
\end{gathered}
\end{equation}
Indeed $EA=a$, $EB=v-d-a$ and $EC=v+d-a$. For the extra lifts add $2.58 E^2A(B\pi_2+C\pi_3)$ to the reduced score. Name the vertices $O,A,B,C$ by their unit coordinates. The last choice gives the triangles $OAB',OAC'$, where $B',C'$ have the dots of $B,C$ but the lifts of $A$ and there is no extra term. Denote by $T$ the resulting function, with $\lambda$ fixed. The proof will use a chord on each triangle and one-variable bounds on its edges.

\subsection{The derivative estimates}\label{sub:PureLift-3}

Put $t=K-\lambda g$, $0\le\lambda\le .6$, $D=F^2$, $Z=1/F$ and $S=1+t$. Primes denote $Y$ derivatives at fixed $X,\lambda$. The larger square below includes the five rows without the lift budget.

\begin{lemma}\label{lem:square}
On $[.5,.686]^2$ one has $\Omega'',\alpha_3''<0$ and $\alpha_1'>0$ increasing in both variables. On $[.5,.63]^2$ one also has
\begin{equation}\label{eq:square20}
\begin{gathered}
 \alpha_2''<0,\qquad
 \alpha_1'\le1.2,\qquad \alpha_1''\le7.1,\\
 -\alpha_3'\le1.75,\qquad \alpha_2'\le.37,\qquad
 \alpha_2'<0\ \text{ for }\lambda\ge.234 .
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
On the larger square $.086<D\le.75^2$ by separate concavity in $X,Y,\lambda$ for the lower bound and $D\le(1-X^2)(1-Y^2)$ for the upper. Put
\[
  H=\frac{Z'}Z=\frac nD,\quad
  n=(1-X^2)Y+(\lambda-X)(t-XY),\qquad
  H'=2H^2+\frac{1-2\lambda X+\lambda^2}D .
\]
I claim $H>\max(1/2,\lambda/S)$, and $H>2/3$ for $\lambda\ge.36$. Take $Y=.5$ by monotonicity. There $D(H-1/2)$ is concave in $\lambda$. At $0$ it is at least $(1-5K^2)/8$, and at $.6$ at least $(1-X^2)/8-.1|t-X/2|>0$. Also
\[
 D(H-2/3)=(t-X/2)\bigl(\lambda-X+2(t-X/2)/3\bigr).
\]
For $\lambda\ge.36$ both factors are negative. For $\lambda\ge.56$ they are below $-.39,-.195$, giving $H>.8$. This proves the claim by splitting at $.36,.56$.

Differentiate the cosine rule to get
\[
 F(\alpha_1',\alpha_2',\alpha_3')=(A+B,N,-C-J),\qquad
 N=-A+B+C-J,\qquad F\Omega'=2(B-J),
\]
\[
  A=\frac{X-K+\lambda(1-X)}{2(1-Y)},\quad
  B=\frac{X+K-\lambda(3-X)}{2(1+Y)},\quad
  C=\frac{c+2\lambda(1-X)}{2p},\quad J=\frac{1+K-2\lambda}{2S}.
\]
Thus $-F\alpha_3''=(H+\lambda/p)C+(H-\lambda/S)J>0$ and
\[
 -\tfrac12 F\Omega''=J\Bigl(H-\frac{\lambda}S\Bigr)
             -B\Bigl(H-\frac1{1+Y}\Bigr)>0 .
\]
Indeed $B<0$ requires $\lambda>.36$. If $B\ge0$, then $2B\le.73-1.54\lambda<2J$ and $\lambda(3-X)\le X+K<1+K$, giving $\lambda/S<1/(1+Y)$. Also $A+B>.19$ and $A'+B'>-.06$ by taking $\lambda=0,.6$. Hence $\alpha_1',\alpha_1''>0$, and $\alpha_1'$ increases in $X$ since $A+B$ increases and $F$ decreases.

For $N$ one has
\[
 \begin{aligned}
 N'&=-A/(1-Y)-B/(1+Y)+\lambda C/p+\lambda J/S\\
 &\le-.344-.088\lambda+\frac{.56\lambda}{c+.628\lambda}
      \le\min(0,-.344+.86\lambda),\\
 N_X&=\frac{\lambda-Y}{1-Y^2}
       +\lambda\bigl((C-1)/p+J/S\bigr)\le\frac{\lambda-Y}{1-Y^2}.
 \end{aligned}
\]
Use $C\le(c+\lambda)/(2(c+.814\lambda))<.56$, $J/S<.356$, $A/(1-Y)\ge2(.5-K)+\lambda$ and $B/(1+Y)\ge.159-.556\lambda$. At $X=Y=.5$, $N=-.5+K+(.5+K)/3-4\lambda/3+\lambda/(2(1+K-\lambda))$ decreases and is negative at $.25$, below $-.18$ at $.5$. Thus $N<0$ for $\lambda\ge.25$ since $N_X\le0$ up to $.5$ and $N_X\le.134$ thereafter. For $\lambda\le.25$ use the chord at that corner and integrate to get
\begin{equation}\label{eq:Nbound}
 N\le .21-.90\lambda-\tfrac{2-4\lambda}3(X-.5)
               -(.344-.86\lambda)(Y-.5).
\end{equation}

\emph{On the smaller square.} At $X=Y=.63$, $D=p(2-p-2(.63)^2)>.175$ by checking $\lambda=0,.6$. Thus $Z<2.4$ by monotonicity. To bound $H$ from above take $Y=.63$. There $hD-n$ is concave in $X$ and in $\lambda$ for $h=2.24,1.36$, as the respective second derivatives are $h(2.52\lambda-2\lambda^2-2)+2\lambda$ and $2g(1-hg)$. The four corners give $H<2.24$ and, on $\lambda\le.25$, $H<1.36$. Thus $N'+HN<0$ by $N'<0$ and, when $N>0$, \eqref{eq:Nbound} with $N'\le-.344+.86\lambda$. For $\lambda\le.234$ one has $F>.58$, giving also the two bounds on $\alpha_2'=ZN$.

Both $A+B$ and $A'+B'$ are largest at $X=Y=.63$. Indeed $A'+B'$ increases in $X$ by $(1-\lambda)/(1-Y)^2>(1+\lambda)/(1+Y)^2$ and in $Y$ by $A/(1-Y)^2+B/(1+Y)^2>0$. At that corner check $(A+B)^2\le1.2^2D$ and $A'+B'+2.24(A+B)<2.8$ at $\lambda=0,.6$, using concavity of the differences. In particular $\alpha_1''<2.7$ at $\lambda=0$ by $F>.6$, $A+B<.62$ and $A'+B'<.68$ there. For $\lambda\le.234$ one has $F>.58$, $H<1.36$, $A+B<.62$ and $A'+B'<1.04$, giving $\alpha_1''<3.3$.

Finally $-\alpha_3'$ is largest at $Y=.63$. There
\[
 C+J\le1-\frac{\lambda}{2(1+K-\lambda)}+\frac{\lambda(.63-X)}{2c},
\]
and $1.75^2D$ less the square of the right side is concave in $X$. At $X=.5$ replace the right side by $1-.245\lambda$. At $X=.63$ put $m=1+K-\lambda$, $e=1-\lambda/(2m)$. In both cases the difference is concave in $\lambda$, since $\partial_\lambda^2 e^2\ge-2(e/m)^2\ge-2(.8)^2$. It is positive at $\lambda=0,.6$.
\end{proof}

For $p=.5$ on the smaller square use $K=c=.5,\lambda=0$ in the differentiation formulas. Now $.594<F\le\sqrt{.5}$, $.37\le H<1.08$ and $C=J=.5$. Using $0\le A\le.13/.74$, $B\le1.13/3$ and $N\le1/3$ gives
\begin{equation}\label{eq:half-square}
 (\alpha'_1,\alpha'_2,-\alpha'_3)\le(1.1,.6,1.75),\qquad
 (\alpha''_1,\alpha''_2,\alpha''_3)\le(2,.65,-.5).
\end{equation}

\paragraph{The edge term.}
At fixed $X,\lambda$ put $E_i=(\lambda g)^i(p-g)/\sqrt{2pqz}$ for $i=1,2$. The exact edge contribution in \eqref{eq:allscore} is $a_1E_2+b_1E_1$. I allow
\[
 .37-.214a\le q,z\le.5-.5a\qquad(0\le a\le E),
\]
which includes the smaller square at $a=0$ and will cover \eqref{eq:basicbox} as well. I claim
\begin{equation}\label{eq:signedmixed}
 E_2''\le0,\qquad E_1''\le2.6\lambda,\qquad
 \tfrac12 e^2 E_1''\le.012\quad(a=0).
\end{equation}
Write $s=g/z$, $r=c/g$, $u=r+\lambda-1$, $\xi=\lambda g/p$, $U_i=i-(s+\xi)/2$ and $V_i=U_i^2-i+(s^2+\xi^2)/2$. Then
\[
 E_i''=\frac{\lambda^i g^{i-1}}{\sqrt{2pqz}}
            \bigl(uV_i-2(1-\lambda)U_i\bigr).
\]
One has $1.74\le s\le2.352$, $0\le\xi<.51$ and $z\ge.156+.428q$, giving
\[
 s+r\le \frac{1.428}{.428+.156r/c}+r\le3.06
 \qquad(.592\le r\le.944)
\]
by convexity. Here $V_2>.409$ increases in $s$ and $-1.13\le\partial_\xi V_2<0$. So $uV_2$ increases in $\lambda$ where $u\ge0$, since $u\partial_\lambda\xi\le.544/1.544$. Thus for $E_2''$ it suffices to take $\lambda=.6$, where $.38<\xi<.51$. For $E_1''$ use
\[
 \sqrt{2pqz}\, E_1''\le\lambda
 \bigl([u]_+ V_1(s,.51)+(1-\lambda)(s-1.49)\bigr).
\]
Indeed $V_1$ is positive and convex in $\xi$, larger at $.51$ than at $0$. The parenthesis is convex in $\lambda$, so compare it to $2.6(.314)\sqrt{2(c+.628\lambda)}$ at $0,.6$. At zero use $s\le2.352$. At $.6$ both claims follow from
\[
 \begin{aligned}
 .4(3.49-s)-(r-.4)V_2(s,.38)&>.04,\\
 (r-.4)V_1(s,.51)+.4(s-1.49)&<1.08 .
 \end{aligned}
\]
Insert $s=3.06-r$ by monotonicity. The four cubic Bernstein coefficients in $r$ on $[.592,.944]$ give the displayed bounds. At $a=0$ the same comparisons with $2.2(.37)\sqrt{2(c+.74\lambda)}$ give $E_1''\le2.2\lambda$, as required.

\subsection{Interpolation on the six triangles}\label{sec:polar20}

Call $T_I$ the value at a vertex $I$. If the second derivative in direction $IJ$, parametrized from 0 to 1, is at most $2M_{IJ}$, the chord loses at most $M_{IJ}x_Ix_J$, where the $x_I$ here denote barycentric coordinates. I will use
\begin{equation}\label{eq:pairtest}
 T_I+T_J\ge M_{IJ}.
\end{equation}
This simple test leaves only two edges to treat directly, $OA$ and $BC$.

Write $U_I=T_I$ unless specified otherwise. More generally it suffices to have nonnegative $U_I\le T_I$ with $U_I+U_J\ge M_{IJ}$ on ordinary edges and
\begin{equation}\label{eq:two-ray}
 T_{IJ}(r)\ge\big((1-r)\sqrt{U_I}-r\sqrt{U_J}\big)^2
\end{equation}
on the direct edge, where $r$ is the coordinate of $J$. Write $IJ$ for the direct edge, $K$ for the remaining vertex and $i,j,k$ for their coordinates. Order the vertices as
\[
 (I,J,K)=(O,A,B),\ (O,A,C),\ (C,B,A),\ (B,C,O),\ (O,A,B'),\ (O,A,C').
\]
Interpolate first parallel to $JK$. For $h=j+k>0$ the two chords give
\[
\begin{aligned}
 T&\ge\frac jh T_{IJ}(h)+\frac kh T_{IK}(h)-M_{JK}jk\\
  &\ge\frac jh(i\sqrt{U_I}-h\sqrt{U_J})^2+
       \frac kh(i^2U_I+h^2U_K)-(U_J+U_K)jk\\
  &=(i\sqrt{U_I}-j\sqrt{U_J})^2+k^2U_K .
\end{aligned}
\]
Thus only $JK$ needs a bound inside the triangle. In particular $OB$ is used only on the edge itself, at $X=.5$, and $OC$ is used throughout $OBC$. The bounds $U_I,U_J,U_K$ may depend on $h$.

\paragraph{The ordinary directions.}
Put $u=w_1$, $v'=w_2$, $w=w_3$, $x=s_1$, $y=s_2$, $l=l_1$, $\bar u=u+Ex$. Define
\[
 D(u,v',w)=7.1[u-\min(v',w)]_+,\qquad
 a=1.2,\quad b=.37\,{\bf1}_{\lambda<.234},\quad
 J_0=.012 b_1{\bf1}_{p>c}+.01442\nu .
\]
For $\lambda<.234$ replace $7.1$ by $3.3$, and at $p=c$ use $2.7$. At $p=.5$ use instead $D=2u+.65(v'+.19)-.5w$, $a=1.1,b=.6$. The following entries are upper bounds on $M_{IJ}$, in the sense that one may take them for $M_{IJ}$.
\begin{equation}\label{eq:ordinary}
\begin{array}{c|l}
 IJ&(M_{IJ}-J_0)/(.5e^2)\\ \hline
 OB&D(u,v',w)+4(by-\lambda l)\\
 AB&D(\bar u,w,v')+4(ax+1.75 y+\lambda l)-8(2.58)\pi_2\\
 OB'&D(\bar u,v',w)+4ax\\
 AB'&D(\bar u,w,v')
\end{array}
\end{equation}
Exchange 2 and 3 for $C,C'$. In fact the direction $OB$ increases $Y$ at speed $e$, and $AB$ with the opposite orientation increases $X$ at speed $e$. The angular second derivatives cost at most $D$ by Lemma~\ref{lem:square}, subtracting the smallest weight times $\Omega''$, or by \eqref{eq:half-square} and $Es_i<.19$ in the half-side cases. The products of first derivatives give the terms with factor $4=2E/e$. The remaining terms are the extra lift, \eqref{eq:signedmixed}, and $e^2(.829+.024)\nu<.01442\nu$ for $\nu>0$.

\paragraph{Sharper bounds next to $O$.}
In the $OB$ line replace $D(u,v',w)+4by$ by $k$ for the following orders, and likewise for $OC$ after interchanging 2 and 3. The bounds apply also at $p=c$.
\[
\begin{array}{lccrrr}
 \mathrm C&& k&L_0&L_1&R_0\\\hline
 \face{CXA}&OB&.14-1.5\lambda&.07&-.70&0\\
           &OC&0&(-.28,-.14)&(-.10,-.28)&.70\\
 \face{XAC}&OC&0&-.05&-1&0\\
 \face{BCA}&OB&.10-.63\lambda+.5\lambda^2&.058&-.075&-.18\\
 \face{EAB}&OC&.63&-.45&.322&.55\\
 \face{DBB}&OB,OC&1.5\lambda&-.43&.44&.55
\end{array}
\]
Here $(X,Y)$ lies in the triangle with vertices $(.5,.5),(.5,.63),(.63,.5)$, just the first two for $OB$. The minimum of $F$ is at the second or third vertex by monotonicity and \eqref{eq:angles20}. Thus $F>.517$, even $F>.6$ for $\lambda\le.43$. I use
\[
 h_-:=.54+.57\lambda\le H\le.97+1.07\lambda=:h_+ .
\]
Indeed $H$ increases in $Y$. At $Y=.5$ for the lower bound and $Y=1.13-X$ for the upper, $n-h_-F^2$ and $h_+F^2-n$ have Bernstein coefficients above $.00024,.0021$ respectively in degrees $2,3$ on $[.5,.63]\times[0,.6]$.

With $Q=(A,B,C,J)$ from Lemma~\ref{lem:square}, put
\[
\begin{array}{ll}
 d=(1-Y,1+Y,p,1+t),&r=(1,-1,\lambda,-\lambda),\\
 \mu=(u-v',u+v',v'-w,-v'-w),&\tau=4y(-1,1,1,-1).
\end{array}
\]
By the signs of $\alpha_2'',\alpha_3''$ it suffices to show
\[
 F(u\alpha_1''+v'\alpha_2''+w\alpha_3''+4y\alpha_2')
 =\sum_i T_i(H)\le kF,\qquad
 T_i(h)=\big(\mu_i(h+r_i/d_i)+\tau_i\big)Q_i .
\]
Take $h=h_- ,h_+$ in turn, using the paired entries in this order in line 2. In line 4 use only $h_-$ and subtract $.76(Y-.5)$ from $T_1$. Indeed there $X=.5$ and $\sum\mu_i Q_i<-.4$ by $C\ge.5$, $J\ge.5-.64\lambda$, $A\le(.5-K+\lambda/2)/.74$ and $B\le(.5+K)/3-2.5\lambda/3.26$. Also $H'\ge2(.54)^2+4/3>1.9$.

For $s=\lambda/.6$ the last three columns give
\[
 \sum T_i(h)\ \le\ (1-s)L_0+sL_1+s(1-s)R_0\ \le\ k F.
\]
The last comparison is quadratic using the bounds for $F$ above and $F\le.75$ for negative $k$. For $L_0,L_1$ substitute $\lambda=0,.6$, bounding each $Q_i,r_i/d_i$ independently by its vertex range. There are just two refinements. In line 4 take the larger endpoint value of the modified $T_1$, which is convex in $Y$ since $\mu_1(h+3/d_1)+\tau_1>0$. In line 2 at $.6$ let $x=X-.5$, $v=Y-.5$, and let subscript $0$ denote $x=v=0$. Use
\[
\begin{aligned}
 T_1&\le\mu_1(h+2)(A_0+.4x+.785v),\\
 T_2&\le\mu_2\big((h-2/3)B_0+(h-1/1.63)(.534x+.132v)\big),\\
 T_3&\le\mu_3(h+.539)(.5+.27v).
\end{aligned}
\]
These follow immediately from the fractions for $A,B,C$, with $B_0<0$. Maximize their sum at the vertices.

For $R_0$ subtract the chord of each $T_i$ in $\lambda$ and divide by $s(1-s)$. Writing $h=h_0+h_1\lambda$, the result is $\mu_i m_i+\tau_i n_i$, where
\[
 m_1=-.18h_1(1-X)/(1-Y),\qquad m_2=.18h_1(3-X)/(1+Y),
 \qquad n_1=n_2=0.
\]
For $C,J$ write $d=d_i=d_0+b\lambda$, $Q_i=(1+a\lambda/d)/2$, $r_i=\sigma\lambda$, so $(b,a,\sigma)=(g,Y-X,1),(-g,g-2,-1)$ respectively. With $d_*=d_0+.6b$, cancellation gives
\[
 (m_i,n_i)=\frac{.18}{d d_*}
 \left(\sigma b+a\Big(bh_0-h_1d_0-\sigma
   \big(\tfrac{d_0}d+\tfrac{d_0}{d_*}-1\big)\Big),\,ab\right).
\]
Thus $.10\le m_3\le.27$, $n_3\le.034$ since the large parentheses multiplying $a$ have magnitude below $.4$ and $g/d_*\le1/(c+.6)$. For $J$, $m_4$ is concave in $1/d$ and $n_4$ linear, with
\[
\begin{array}{c|rrr}
 \lambda&m_4(h_-)\ge&m_4(h_+)\ge&n_4\ge\\\hline
 0&.045&.21&.141\\
 .6&-.04&.21&.225
\end{array}
\]
For $m_4$ clear the denominators and take the four cubic Bernstein coefficients in $g$ on $[.87,1]$. Since $\mu_4<0$ take the larger of the two resulting bounds for $\mu_4m_4+\tau_4n_4$. Substitution gives the stated $R_0$.

For the half-side cases use $k=.73$ on $OC$ in $\mathrm C\face{XAC}^{h}$ and $k=0$ on $OB,OC$ in $\mathrm C\face{CBB}^{h}$. To see this put $V=v'+s_2x_2$, $W=w+s_3x_3$ after the interchange. In both cases $u<V$. The angular expression, multiplied by $F$, is
\[
 (u-V)A'+(u+V)B'+4yN+
 H\bigl((u-V)A+(u+V)B-W\bigr).
\]
Use $B'\le-1/(2(1.63)^2)$, $B\le1.13/3$, $N\le1/3$, $H\ge.37$, $F>.646$. With $V\in[v',v'+Es_2]$, $W\ge w$ the displayed expression is less than $.443$ and $-.381$, respectively.

\subsection{The common lift}\label{sec:PureLift}

On $OA$ put $v=Ex$, $d=0$, $0\le x\le1$. This calculation also applies in family $\mathrm O$ with lifts $(Ex,0,0)$ and $\nu=\eta=0$. A dot denotes differentiation in $x$ with $\lambda$ fixed. On the triangles meeting $OA$ take $U_O=T_O$, $U_A=T_A$ except in the six short evaluations below.

The quadratic matching $T(0),\dot T(0),T(1)$ exceeds $T(x)$ by $x^2(1-x)T[0,0,x,1]$ in divided-difference notation. Thus any nonnegative upper bound $E_A$ on $T[0,0,x,1]$ gives
\begin{equation}\label{eq:common}
 T\ge(1-x)^2T_O+x^2T_A+x(1-x)K_A,\qquad
 K_A=2T_O+\dot T(0)-E_A .
\end{equation}
It remains to show $K_A+2\sqrt{T_OT_A}\ge0$ for \eqref{eq:two-ray}.

\begin{lemma}\label{lem:diagonal}
Let $h_n,k_n$ be the coefficients of $v^n$ in $\alpha_1,-\Omega$ on $OA$, with $p=c+\lambda(1-v)$, $0\le\lambda\le.6$. Then $h_n$ is positive and increasing in $\lambda$ for $n\ge2$, and $k_n\ge0$ for $n\ge3$. Also
\begin{equation}\label{eq:improve20}
 E^3(h_2/2-k_3)\le \varepsilon(\lambda):=.0033-.008\lambda^3 .
\end{equation}
\end{lemma}
\begin{proof}
Put $p_0=c+\lambda$, $q_0=1.5-p_0$, $m=2-p_0$, $Q_0=p_0q_0$, $Z=1/F$. Expand at $v=0$ using
\[
 F^2=(p_0-\lambda v)(q_0-(1-\lambda)v-v^2/2)
      =Q_0(1-2hv-jv^2+kv^3),
 \qquad \sqrt{Q_0}Z=\sum z_nv^n .
\]
Both factors give convergent binomial series beyond $v=.26$. Here $2h=\lambda/p_0+(1-\lambda)/q_0$, $j=(p_0/2-\lambda(1-\lambda))/Q_0$, $k=\lambda/(2Q_0)$. I first show
\begin{equation}\label{eq:PureLift-2}
 z_n\ge\max(1,5h/3)z_{n-1}\qquad(n\ge2).
\end{equation}
Indeed $h,k$ increase, $.55<h<.91$ and $j>\max(.41,k)$ by two quadratics. Also $h>\lambda/m$ and $4hj>3k$. For $\lambda\le.32$ use $k<.30$, $\lambda/m<.30$, and thereafter use $h>.75>\lambda/m$.

Differentiating gives $z_0=1$, $z_1=h$, $z_2=(3h^2+j)/2$, which starts \eqref{eq:PureLift-2}, and for $n\ge3$,
\[
 z_n=(2-1/n)h z_{n-1}+(1-1/n)jz_{n-2}
                   -(1-3/(2n))kz_{n-3}.
\]
The last two terms together are positive, by $4hj>3k$ at $n=3$, then by induction and $j>k$. This proves the $5h/3$ bound. If $h<.6$, then $\lambda<.1$, $j<.56$ and $k<.09$. The same two terms then exceed $.19z_{n-2}$, since $2j/3-k/(2h)>.19$ and $2(j-k)/3>.19$. As $z_{n-1}\le(2h+j/h)z_{n-2}<2.22z_{n-2}$, one gets $z_n/z_{n-1}>5(.55)/3+.19/2.22>1$.

By the cosine rule $\partial_\lambda\alpha_1=(1-v)Z$, so \eqref{eq:PureLift-2} gives the asserted monotonicity. With primes denoting $v$ derivatives the same rule gives
\[
 \alpha_1'=ZP,\quad -\Omega'=ZM,\qquad
 P=\frac c{1-v}+\lambda-\frac{c+4\lambda}{3+v},\qquad
 M=\frac{2(c+4\lambda)}{3+v}+\frac{2-c-2\lambda}{m+\lambda v}-(1+\lambda).
\]
Here $P_0=(2c-\lambda)/3>0$ and all higher coefficients of $P$ are positive. For $u=1/3,\lambda/m$, pair successive terms in the geometric series. Since $u<h$, for $n\ge2$ this gives
\[
 [v^n]\frac{\sqrt{Q_0}Z}{1+uv}\ge z_n-u z_{n-1}
 \ge (1-3u/(5h))z_n .
\]
Thus $[v^n]\sqrt{Q_0}ZM\ge Gz_n$, with
\[
 G=\frac{2(c+4\lambda)}3\left(1-\frac1{5h}\right)
    +\frac{2-c-2\lambda}{m}\left(1-\frac{3\lambda}{5hm}\right)-(1+\lambda).
\]
For $G\ge0$ and \eqref{eq:improve20} the two polynomial checks are as follows. With subscripts denoting coefficients of $v$, put
\[
 H=\sqrt{Q_0}(h_2/2-k_3)=
 \frac{P_1+hP_0}4-\frac{M_2+hM_1+z_2M_0}3 .
\]
For the two polynomials
\[
 hQ_0m^2G,\qquad
 Q_0^2m^3\bigl(4Q_0\varepsilon(\lambda)/3-E^3H\bigr)
\]
the Bernstein coefficients in $\lambda/.6$, of degrees $5,12$, exceed the following millionths respectively,
\[
 (147705,123020,90882,46151,25209,17830),\qquad
 (32,56,74,83,79,64,44,26,14,8,6,5,3).
\]
Now use $\sqrt{Q_0}\le.75$.
\end{proof}

\paragraph{One bound for all the rows.}
Write $U=w_1$, $m_0=(w_2+w_3)/2$, $s=s_1$, and $L_r(a)=\max(ra,.016a)$. For $p\ge c$ use
\begin{equation}\label{eq:errorOA}
\begin{aligned}
 E_A={}&.00185b_1+\big[\,m_0\varepsilon(\lambda_0)+
       L_{.0104}(s-m_0/2)\\
 &\hspace{21mm}+ L_{.0097}(U-m_0+2Es)
      +.026[U-m_0+3Es/2]_+\,\big]_+ ,
\end{aligned}
\end{equation}
where $\lambda_0=.575$ if $\nu>0$, and $0$ otherwise. To see the bound, write $R_n=1+x+\cdots+x^{n-3}$ for the divided difference of $x^n$, $n\ge3$. The angular part of $T$ is $(U-m_0+sv)\alpha_1+m_0\Omega$ up to affine terms. Collecting the two occurrences of each $h_n$, its divided difference is at most
\begin{equation}\label{eq:PureLift-1}
 E^3(sh_2-m_0k_3)+
 \sum_{n\ge3}E^nh_n\big((U-m_0)R_n+EsR_{n+1}\big).
\end{equation}
Now $R_4\le2R_3$ and $R_{n+1}\le3R_n/2$ for $n\ge4$. From the two ends $\lambda=0,.6$ in Lemma~\ref{lem:diagonal},
\[
 .0104<E^3h_2<.016,\qquad .0097<E^3h_3<.016,\qquad
 \sum_{n\ge4}E^nh_n R_n<.026 .
\]
For the last bound take $\lambda=.6$, $x=1$. Then $\alpha_1[0,0,1,1]=\dot\alpha_1(0)+\dot\alpha_1(1) -2(\alpha_1(1)-\alpha_1(0))<.0416$ and $E^3h_3>.01595$ by $\cot\alpha_1=(t-X^2)/F$ and $\dot\alpha_1=EZP$. These inequalities and \eqref{eq:improve20} give the bracket in \eqref{eq:errorOA}.

Outside the angles all terms are at most quadratic except $\sqrt2(\lambda^2 a_1 G+\lambda b_1 H_b)$, where $H_b=(p-g)/\sqrt p$ and $G=gH_b$. In derivatives in $g=1-v$, with $\zeta=\lambda g/p\le.51$,
\[
\begin{aligned}
 p^{3/2}G'''&=\lambda(3-9\zeta/2+15\zeta^2/8-3\lambda/4+
                        3\lambda\zeta/8)\ge0,\\
 -p^{5/2}H_b'''&=\lambda^2(9/4-3\lambda/8-15\zeta/8).
\end{aligned}
\]
The first term therefore costs nothing. The second costs at most $.00185b_1$ by $p\ge c+.74\lambda$ and $E^3\sqrt2\lambda(-H_b''')/6<.00185$ after dropping the negative terms and taking $\lambda=.6$.

At $p=.5$ set $E_A=.016s$. Here $U<m_0$ in all three cases. Taking $c=.5,\lambda=0$ in the series gives $z_n\ge z_{n-1}/2$ and $M=1/(3+v)$, so $h_n,k_n$ are nonnegative for $n\ge1$ by pairing as before. It remains to use $(v\alpha_1)[0,0,1,1]=E(\dot\alpha_1(1)-\alpha_1(1)+\alpha_1(0))<.016$.

\paragraph{Six short evaluations.}
In the following orders of family $\mathrm C$ at $p=c$, set $U_O=U_A=0$ on the four triangles meeting $OA$. One needs only $T\ge0$ on this edge. Lower bounds in thousandths on the first four coefficients of $T(x)$ are
\[
\begin{array}{c|rrrr}
 &1&x&x^2&x^3\\\hline
 \face{EAB}&.078&5.038&30.127&6.979\\
 \face{DEB}&6.079&-6.784&18.318&3.548\\
 \face{EBD}&.198&-2.951&20.011&4.278\\
 \face{DBB}&.146&-2.315&23.977&5.059\\
 \face{DDE}&3.953&-13.057&10.376&1.427\\
 \face{EDD}&1.795&-9.224&12.068&2.157
\end{array}
\]
Use the values at $O$ given in Section~\ref{sec:numbers20}. The linear coefficient is $E(P'_1-(d'_2+d'_3)/2+s\delta_1(0)+(U-m_0)h_1-m_0k_1)$ with $d'_i=d_i-.62g_i$. For $n\ge2$ the coefficient is $E^n((U-m_0)h_n+s h_{n-1}-m_0k_n)$ at $\lambda=0$. That of $x^4$ exceeds $.00051$ in every row. At $x=1$ the tails of $\alpha_1,-\Omega$ from degree five on are below $.00110,.00017$ by subtracting the first five terms. Since these tails have nonnegative coefficients, $U-m_0\ge-.103$ and $m_0\le1.621$, their possible loss is below $.00039x^5$. The displayed cubics are therefore lower bounds. Drop the cubic term except in $\face{DDE}$, where $x^3\ge1.2x^2-.36x$. The resulting quadratics are positive on $[0,1]$.

\paragraph{The edge $BC$.}\label{par:bc-proof}
Only rows with the lift budget occur here. Set $e=.13$, $M=e^2$, $g=1-e$, $c=16/27$, $L=.59821$. On this edge
\[
 (q,z)=\tfrac12(g-d,g+d),\qquad (x_1,x_2,x_3)=(0,e-d,e+d),
 \qquad B=\frac{e-d}{2e},\quad C=1-B.
\]
Write $T$ for the score with the exact edge correction and the subtraction $\nu(m(g)-p-.024d^2)$, where $\nu=0$ before $\lambda=.575$. I use $p=c+g\lambda$, $0\le\lambda\le L$, and also the short-credit cases with $\nu=0$. These are $p=c$ in the split family, plus $p=.5$ in $\mathsf{CXAC},\mathsf{CCAB},\mathsf{CCBB}$. Write $T_B=T(-e)$ and $T_C=T(e)$. The term $d^2$ varies separately from $d$.

Put $u=d^2$, $A=g(4-g)/2$, $h=(4-g)^2$ and
\[
 F^2=p(A-p)-(1-p/2)u,\qquad D=F(g^2-u)(h-u).
\]
Use $\phi=\alpha_1$, $U=(\alpha_2+\alpha_3)/2$, $\psi=(\alpha_3-\alpha_2)/2=d f(u)$. Direct differentiation gives
\[
\begin{aligned}
 D\phi_u &= X=(8-2A)p-4A+(2-p)u,\\
 DU_u &=Y=(2-g)(A-2p+u/2),\\
 D\psi_d&=Z=4A(A-p)-2(4-A-p)u .
\end{aligned}
\]
Indeed $\phi=\beta_2+\beta_3$, $U=\beta_1+\phi/2$ and $2\psi=\beta_2-\beta_3$ where $(\tan\beta_1,\tan\beta_2,\tan\beta_3)=(g-p,p+d,p-d)/F$ and $|\beta_i|<\pi/2$.

To bound $f'$ use $f(u)=\int_0^1 (Z/D)(p,t^2u)\,dt$. On $.5\le p\le1.114$ the concave function $r=2p(A-p)/(2-p)=g^2-2(p-g)^2/(2-p)$ lies in $[.574,g^2]$. Thus $3.74<D(p,M)\le D<5.05$ by checking the lower bound at the ends in $p$, and
\[
 2.08<-\partial_u\log D
  =\frac1{2(r-u)}+\frac1{g^2-u}+\frac1{h-u}<2.36 .
\]
With $k=4-A-p$, subscripts $0,M$ denoting $u$, $D\,\partial_u(Z/D)$ lies between $2.08Z_M-2k$ and $2.36Z_0-2k$. Integrating against $t^2\,dt$ gives
\[
 -.04\le f_-:=\min_{\rho=3.74,5.05}\frac{2.08Z_M-2k}{3\rho}
 \le f'\le\frac{2.36Z_0-2k}{3D_M}\le.5 .
\]
Check the outer bounds at the ends in $p$ by concavity of $D_M$. Also $f_->.29$ at $c$, and $f'\le.52-.8\lambda$ on the long side by $D_M>3.74$ and the ends $0,L$.

Set $s=s_2+s_3$, $b=s_3-s_2$, $S=w_2+w_3+es$, $W=w_3-w_2+eb$, $y=\pos{p-c}$. Up to an affine function of $d$, $T$ is
\[
 w_1\phi+(S+bd)U+(Wd+su)f+
 \frac{\sqrt2(a_1y+b_1)y(p-g)}{\sqrt{p(g^2-u)}}+.024\nu u .
\]
Indeed the short credits at 2 and 3 reduce to $.503x_i$. Regard $u$ as independent, keeping $d$ fixed. Since $f+2uf'=Z/D$,
\[
 T_u=\frac{w_1X+(S+bd)Y+s Z}{D}+(Wd-su)f'
  +\frac{(a_1y+b_1)y(p-g)}{\sqrt{2p}(g^2-u)^{3/2}}+.024\nu .
\]
At $u=M$ the score is $BT_B+CT_C$. Hence if $T_u\le H$ on $[d^2,M]$ then
\begin{equation}\label{eq:bc-chord}
 T\ge BT_B+CT_C-4MBC H .
\end{equation}
For nonnegative lower bounds $T_B\ge P$, $T_C\ge Q$ it suffices that $4MH\le(\sqrt P+\sqrt Q)^2$. Indeed this gives \eqref{eq:two-ray} with $U_B=T_B$, $U_C=T_C$ by subtracting $BC(\sqrt{T_B}+\sqrt{T_C})^2$ from the linear interpolation.

\paragraph{Two substitutions per row.}
Let $\bar\nu$ be the largest $\nu$ used in the row, zero with short credit. Set
\[
\begin{aligned}
 N&=\max_{u=0,M}\{w_1X+S Y+s Z+e|bY|\}
       +2.10(a_1y+b_1)\pos{p-g},\\
 J&=.065|W|+.001s+.024\bar\nu,\qquad
 H_\rho=J+\max\{N/\rho,N/5.05\}.
\end{aligned}
\]
Then $T_u\le H_\rho$ for $0<\rho\le D_M$. For the edge term multiply by $D$ and use $hy\sqrt{A-p}/\sqrt{1.48}<2.10$, maximized at $p=(2A+c)/3$. The remaining numerator is convex in $u$. As $N$ is convex in $p$, an affine upper bound for $H_{3.74}$ requires only the two ends in $p$. For a constant upper bound $v$ on $T_u$ one can use different lower bounds $\rho$ at the two ends. Indeed $N\le(v-J)D_M$ suffices if $v\ge J$ and $N\le5.05(v-J)$ otherwise.

Here and below the first letter gives the family, $\mathsf C$ denoting the split icosahedron, and the next three give the corners in order. The middle columns give sufficient endpoint lower bounds in thousandths. Replace negative entries there by zero. The last two columns bound $1000M H_\rho$ at $0,L$, using $\rho=3.74$ except that at $0$ one takes $4.82$ for constant lower bounds.
\[
\begin{array}{lccrr}
 &1000P&1000Q&0&L\\ \hline
 \left.\begin{array}{@{}l@{}}
 \mathsf{SHHL,\ SHHM,\ SHMX,\ PLLL}\\
 \mathsf{IRRT,\ IFRR,\ CACX,\ CABC}\\
 \mathsf{CBBC,\ CDEB,\ CBBD}
 \end{array}\right\}&12&12&11.87&7.10\\
 \mathsf{SLLL,\ IDDD,\ ITRR}&20-31\lambda&20-31\lambda&19.30&1.32\\
 \mathsf{SXHM,\ CABE,\ CBEA,\ CBDE,\ CDDE,\ CEDD}
 &10-20\lambda&10-20\lambda&9.31&-2.22\\
 \mathsf{IDDF,\ IRDF}&2&2&1.96&-1.71\\
 \mathsf{CCBB}&1.2&1.2&1.16&-4.54\\
 \mathsf{SMXH}&0&40&7.75&-.55\\
 \mathsf{CBCA}&0&8&1.42&1.07\\
 \mathsf{CXAC}&48&0&10.13&-.59\\
 \text{remaining rows except }\mathsf{SLLH,CCXA}&0&0&-.34&-2.18
\end{array}
\]
At the three main arguments the following bound holds
\[
 1000N\le n_1w_1+n_2S_*+n_3s+\pos{n_4w_1+10S_*-n_5s}+n_6a_1+n_7b_1 .
\]
Here $S_*=S+\operatorname{sgn}(n_2)e|b|$. In each line $Y$ has constant sign. Round its contribution and the others upward, first at $u=0$ and then for the change to $u=M$.
\[
\begin{array}{c|rrr|rr|rr}
 p&n_1&n_2&n_3&n_4&n_5&n_6&n_7\\\hline
 .5&-2807&409&4693&26&72&0&0\\
 c&-2319&200&4188&24&69&0&0\\
 c+gL&428&-976&1354&15&51&266&511
\end{array}
\]

In $\mathsf{SLLH}$ take $1000P=1000Q=\pos{10-20\lambda}$. Using $e(.52-.8\lambda)|W|$ in $J$, since $.52-.8L>.04$, the bounds for $1000M H_{3.74}$ at $0,.5,L$ are $9.44,-.19,-1.07$.

In $\mathsf{CCXA}$ with long credit take $U_B=U_C=0$ on both triangles, $1000P=.45$ and $1000Q=\max(3.3,27-50\lambda)$. Drop the absolute-value terms from $N,J$. At $0,.474,L$ this gives $H_\rho<.474,.089,.018$ for $\rho=4.28,4.28,3.74$. Thus $4MH_\rho\le(\sqrt P+\sqrt Q)^2$ with $\rho=4.28$ on the first piece by concavity of the right side. On the constant piece use the constant-bound argument above.

The omitted term in $T_u$ is $d(bY/D+W f')\le\pos d$, since $b<0<W$ and $0<\min_{\rho=3.74,5.05} bY_M/\rho+W f_-\le bY/D+Wf'<1$. For the lower bound check $p=c,1.114$ by concavity. This costs at most $M\pos d$ in \eqref{eq:bc-chord}, covered by
\[
 (B\sqrt P-C\sqrt Q)^2\ge(Q-P)\pos d/e\ge M\pos d ,
\]
by applying $(a+b)^2\ge4ab$ to $2(C\sqrt Q-B\sqrt P)=(\sqrt Q-\sqrt P)+(\sqrt Q+\sqrt P)d/e$.

\paragraph{The two short-credit endpoints on $BC$.}
Use $\rho=4.82$ at $p=c$, $4.67$ at $p=.5$. To check the endpoint scores take $(p,q,z)=(p,.5,.37)$ and use the lower bounds for $(\delta_1,\delta_2,\delta_3)$
\[
 \begin{array}{c|rrr}
 c&.202002&-.010377&-.229419\\
 .5&.061172&.061172&-.191478
 \end{array}
\]
from the cosine rule. For instance put $v_i=t_i-t_jt_k$ and apply the alternating series through degree eleven with the next term as error to $\arctan((F-\sqrt8 v_i)/(v_i+\sqrt8 F))$. For $T_C$ exchange corners 2 and 3. Include the deduction $.06x_{\mathsf A}$ on $\mathsf{ACX}$. Apart from the following cases both scores exceed $.0184$ and $1000M H_\rho<11.87$.
\[
 \begin{array}{lc|rrr}
 &p&1000T_B>&1000T_C>&1000M H_\rho<\\\hline
 \mathsf{CXAC}&c&42&0&10.13\\
 &.5&52&0&12.74\\
 \mathsf{CCBB}&c&1.2&1.2&1.16\\
 &.5&2.65&2.65&2.63\\
 \mathsf{CBDE}&c&6&8&\text{see below}
 \end{array}
\]
For the last row retain the sign in the coefficient of $d$. Here $s>1$, $|bY/D+W f'|<.029$ using $.29\le f'\le.5$, and $w_1X+SY+sZ<1.9982-.55u$. Using $D\ge D_M(g^2-u)/.74$ yields
\[
 T_u<\frac{.74(1.9982-.55u)}{4.82(g^2-u)}+.13\cdot.029-.29u
 <.412<\frac{(\sqrt{.006}+\sqrt{.008})^2}{4M}.
\]
The middle bound follows at $0,M$ by convexity. This proves the bound on the edge $BC$.

\subsection{The scalar arithmetic}\label{sec:numbers20}

Only three shapes occur in the endpoint angles. I give their common coefficients so that each comparison reduces to four rational numbers.

\paragraph{A common fourth derivative bound.}\label{par:four-endpoints}
Use the original weights $W_i=w_i+s_i x_i$ throughout. For the derivative estimate put
\[
 \rho=\pos{w_1+Es_1-.8(w_2+w_3)},\qquad
 U=W_1-\rho,\quad S=W_2+W_3,\quad V=W_2-W_3 .
\]
Then $0\le U\le.8S$. Only $\face{SHMX},\face{IRRT},\face{CACX}$ have $\rho>0$. Put aside \eqref{eq:allowance} until after interpolation. For $p=c+g\lambda$, $0\le\lambda\le L$, one has
\begin{equation}\label{eq:four-endpoints}
 \frac{d^4T}{d\lambda^4}\le N:=260\rho+M\pos{b_1-.75a_1},
 \qquad
 \begin{array}{c|rr|rr}
 &g&|d|&M&n\\\hline
 O&1&0&75&7\\
 A,D&.74&0&24&7\\
 B,C,B',C'&.87&.13&44&11
 \end{array}
\end{equation}
Here $D$ denotes the vertex with both outer lifts in family $\mathrm O$.

First set aside $\rho\delta_1$. The remaining angular sum has $p$ derivative
\[
 \frac1F\left(U-\frac{(2-g)S}{2(2-p)}+\frac{d V}{2p}\right),
 \qquad R=F^2=p(2g-g^2/2-p)-(1-p/2)d^2 .
\]
Put $H=2-p$ when $d=0$, $H=p(2-p)$ otherwise. Differentiate three more times, using primes for $p$ derivatives,
\[
 P_0=H\left(1,\frac{2-g}{2(2-p)},\frac d{2p}\right),\qquad
 P_{j+1}=HRP_j'-\big((j+1)H'R+(j+\tfrac12)HR'\big)P_j.
\]
Thus the fourth $\lambda$ derivative is $g^4 P_3\cdot(U,-S,V)/(H^4 F^7)$. It is nonpositive if $|V|\le.8U+.16S$, a condition unnecessary at $d=0$. Indeed for each degree-$n$ Bernstein coefficient $(X,Y,Z)$ of $P_3(c+g\lambda)$ on $[0,L]$ it suffices to have $Y\ge.16|Z|+.8\pos{X+.8|Z|}$. In the order of \eqref{eq:four-endpoints} the differences exceed, in thousandths,
\[
 \begin{array}{r|rrrrrrrrrrrr}
 1&108&984&994&826&743&653&541&424\\
 .74&609&420&283&214&169&128&90&58\\
 .87&1&34&68&106&148&194&245&278&287&293&291&277
 \end{array}
\]

Put $Z=1/F$. Both $Z$ and $Z/p$ have positive even derivatives in $p$. Indeed $R$ factors into two positive affine factors. Write each inverse square root $l^{-1/2}$ as a constant times $\int_0^\infty\exp(-lt^2)\,dt$ and differentiate the product integral. Thus $g^4 Z'''$, the fourth $\lambda$ derivative of $\delta_1$, is bounded above at the right endpoint by $91,245,126$, respectively. For $|d|=.13$ the absolute values of $g^4 d(Z/p)'''/2$ at the two ends are below $4.61,5.58$. Consequently the possible cost in restoring the full $V$ is at most $6\pos{|V|-.8U-.16S}$. The rows give
\[
 \pos{|V|-.8U-.16S}\le\tfrac12\pos{.75a_1-b_1}.
\]
Only $\face{CXA}$ and $\face{XAC}$ in the split family, up to exchanging the last two positions, have a positive left side. Their maxima are $.32042,.192008$ against $.384675,.4691625$.

Finally the exact edge term has fourth $\lambda$ derivative $J(b_1\mathcal B-a_1\mathcal A)$, where
\[
\begin{aligned}
 J&=\frac{\sqrt2\,g^4}{16p^{9/2}\sqrt{g^2-d^2}},&
 \mathcal B&=9p^2+15(g+c)p+105cg,\\
 \mathcal A&=4p(6p^2+6(g+c)p+30cg)-(p-c)\mathcal B .
\end{aligned}
\]
All coefficients of $\mathcal A-.75\mathcal B$ in $p-c$ are positive. Also $J\mathcal B$ decreases, is below $M$, and exceeds $3$ when $d\ne0$, by the two endpoints. This absorbs the excess and proves \eqref{eq:four-endpoints}.

One also needs $Q=2T_O+\dot T(0)$ before the loss in \eqref{eq:common}. The bound in \eqref{eq:four-endpoints} holds with $M=75$ here as well. Put $U=w_1-\rho$, $S=w_2+w_3$, $H=2-p$, $R=p(1.5-p)$. The angular part of $Q$ is
\[
 (2U+Es_1)\delta_1+2S\delta_2+
 E(U P-S B)Z+\rho(2\delta_1+EPZ),
\]
with $P=c-p/3$, $B=(4p+3)/6-(2-c)/(2H)$ by Lemma~\ref{lem:diagonal}. Here $Z^{(4)}<1043$ by convexity and both endpoints. Thus
\[
 (2\delta_1+EPZ)^{(4)}=(2-4E/3)Z'''+EPZ^{(4)}
 \le (2-4E/3)91+.4E(1043)<260 .
\]
For the other terms use the same recurrence on $\widetilde P_0=H(P,B)$ through $\widetilde P_4$. To check the sign it suffices that
\[
 HR(P_{3,2}-uP_{3,1})+.13(\widetilde P_{4,2}-
 v\widetilde P_{4,1})\ge0,\qquad
 u=(U+.13s_1)/S,\quad v=U/S.
\]
At $(u,v)=(0,0),(.8,.8),(.4,0)$ the least degree-ten Bernstein coefficients in $\lambda/L$ exceed $.291,.068,.242$ respectively. These suffice since $0\le v\le u$ and $2u-v\le.8$.

For the $a_1,b_1$ terms put
\[
 V_j=2\sqrt2(p-c)^j p^{-1/2}
 \left((1-.13(j-1))(p-1)+
 .13\big(1+c-p+(p-1)(p-c)/(2p)\big)\right).
\]
The edge part of $Q$ is $a_1 V_2+b_1V_1$. With $B_j=8p^{11/2}V_j^{(4)}/\sqrt2$, all coefficients of $B_1,11B_1-2pB_1'$ and $-B_2-.75B_1$ in $p-c$ are positive. For example the coefficients of $B_1$ in ascending order are between $(23,94,36,8)$ and $(24,95,37,9)$. Thus $0<V_1^{(4)}\le V_1^{(4)}(c)<74$, as required.

\paragraph{The shared coefficients.}
For each block use the following functions and weights in order, with $E_j=(\lambda g)^j(p-g)/\sqrt{2pqz}$.
\[
\begin{array}{c|l|l}
 & f&\text{weight}\\\hline
 O,A,D&(\delta_1,\delta_2,E_2,E_1)&(W_1,W_2+W_3,a_1,b_1)\\
 B&(\delta_1,\delta_2,\delta_3,E_2,E_1)&(W_1,W_2,W_3,a_1,b_1)\\
 Q&(2\delta_1+EP/F,2\delta_2-EB/F,E\delta_1,V_2,V_1)
   &(w_1,S,s_1,a_1,b_1)
\end{array}
\]
For $C$ use $B$ with 2 and 3 interchanged. For $D$ use $A$ with its own lifts. In the $Q$ line the data are at $O$ and $P,B,S,V_j$ are as in the fourth derivative calculation. Use $(v,d)=(0,0),(E,0),(e,-e)$ for $O,A,B$. To reproduce the numbers take $\delta_i=\operatorname{atan2}(F,\xi_i)-\alpha_0$ and use the derivative formulas following \eqref{eq:longheight}. Only the values of the angles require inverse trigonometry. Section~\ref{num:round} gives the rounding rule.

The next two arrays give the Bernstein coefficients of $\mathcal C_\mu(f)$ in millionths, rounded down. The first two lines $f_0,f_1$ give the two ends. The lines subscripted $1,2$ give the two interior coefficients at the indicated center. All interpolants use $[0,L]$.
\[
\begin{array}{c|rrrr}
 \mu&O&A,D&B,C&Q\\\hline
 \mathtt m&.315&.335&.365&.285\\
 \mathtt l&.24&.24&&\\
 \mathtt r&.39&&&\\
 \mathtt h&.51&.51&.48&.51
\end{array}
\]
{\small\setlength{\arraycolsep}{2.6pt}
\[
\begin{array}{@{}c|rrrr|rrrr@{}}
&\multicolumn{4}{c|}{O}&\multicolumn{4}{c}{A}\\\hline
f_0&128388&-44166&0&0&322413&-214522&0&0\\
f_1&968095&-436089&88488&147922&1138720&-658123&108678&245504\\\hline
\mathtt{m}_1&402532&-144882&-8466&-139494&573461&-330095&-3878&-49542\\
\mathtt{m}_2&645084&-240450&-59759&-39149&798260&-438156&-11962&60221\\
\mathtt{l}_1&401155&-142729&-5583&-142700&569528&-326453&-2261&-51354\\
\mathtt{l}_2&646648&-242909&-63116&-35411&802415&-442012&-13727&62201\\
\mathtt{r}_1&405135&-148536&-11540&-136175&&&&\\
\mathtt{r}_2&643299&-237936&-57601&-41483&&&&\\
\mathtt{h}_1&414098&-160097&-16644&-130863&595301&-349379&-7294&-45873\\
\mathtt{h}_2&640512&-234315&-55883&-43278&790157&-430960&-10490&58631\\
\end{array}
\]
\[
\begin{array}{@{}c|rrrrr|rrrrr@{}}
&\multicolumn{5}{c|}{B}&\multicolumn{5}{c}{Q}\\\hline
f_0&202002&-10377&-229419&0&0&396850&-228406&33380&0&0\\
f_1&1029704&-493648&-583860&102579&197100&2020027&-1053957&251704&208196&386492\\\hline
\mathtt{m}_1&467701&-149430&-312358&-7162&-94598&913279&-441233&104485&-9103&-192654\\
\mathtt{m}_2&700971&-267162&-396256&-32920&8063&1385362&-654724&167893&-64239&17162\\
\mathtt{h}_1&476586&-158983&-321735&-10627&-90912&940653&-470919&107665&-21747&-179017\\
\mathtt{h}_2&697441&-263359&-392505&-31455&6500&1373541&-641667&166533&-57467&9782\\
\end{array}
\]
}

For each shape $I$ let $F_I$ be the affine part
\[
\begin{aligned}
 F_I={}&a_*+c_T-.128389g_1+\sum P'_ix_i+
 (k+g\lambda)\big(d_1+l_1(x_2+x_3)\big)+e_1g\lambda\\
 &-((v+d)d'_2+(v-d)d'_3)/2,\qquad
 d'_i=d_i-.62g_i,\quad k=c-.5 .
\end{aligned}
\]
Here $.128389$ bounds the subtracted $\gamma_*$ from above. Write $C_I$ for \eqref{eq:allowance}. On the $Q$ line use $F_Q=F_O+F_A$ and $C_Q=C_O+C_A+.829\nu E^2$, by applying $2+\partial_x$ at zero on $OA$.

For each order form \emph{one integer vector} per shape and center. With $f_{Ij}$ the four rows above in Bernstein order (left, two interior, right), $\omega_I$ their weight vector and $u=jL/3$, take
\[
 H_{Ij}=\left\lfloor
 \frac{f_{Ij}\cdot\omega_I}{10}
 +10^5\left(F_I(u)-\frac{NL^2}{96}
     \left((u-\mu)^2-\frac{u(L-u)}2\right)\right)
 \right\rfloor,\qquad 0\le j\le3 .
\]
Indeed the last parentheses are the cubic Bernstein coefficients of $(\lambda-\mu)^2$ in \eqref{eq:cubic}. Use $N$ from \eqref{eq:four-endpoints}, with the $O$ value at $Q$.

Read $H_I$ as the cubic with these coefficients on $[0,L]$. With $\mathcal B$ the four entries in \eqref{eq:scalar-test} on any subinterval, use units of $10^{-5}$ and set
\[
 \mathbf T_I=\left\lfloor\mathcal B(H_I-10^5 C_I)\right\rfloor,
 \qquad [M]=\left\lceil10^5\mathcal B(M)\right\rceil.
\]
At $Q$ add $E_A$ to $C_Q$, so that $\mathbf T_Q$ estimates $K_A$. The entries for affine terms are simply their values at four equally spaced arguments including the ends. All floors, ceilings and maxima of vectors act entry by entry. Since the Bernstein basis is nonnegative, the maximum of upper vectors bounds every corresponding function.

\paragraph{The vertex bounds.}
Use $\mathtt m$ throughout, with the following changes. Each order starts at $p$ and runs cyclically from its first occurrence in the coefficient table.
\[
\begin{array}{c|ll}
 &\text{column}&\text{orders}\\\hline
 \mathtt l &O&\face{PHHH}\\
 &A&\face{SHHH},\face{SMHH}\\
 \mathtt h &O,Q&\face{IDFR}\\
 &A&\face{SXHM},\face{CABE},\face{CBDE},\face{CBBD}\\
 &B,C&\face{SLLH},\face{CCXA},\face{CEDD}\\
 &D&\face{OLLH}
\end{array}
\]
For $\face{PLHH}$ at $A$ use $\mathtt l$ through $\lambda=.42$, then $\mathtt h$. In $\face{CBCA}$ switch $O$ to $\mathtt r$ at $.35$, and $B,C$ to $\mathtt h$ at $.45$. At $D$ in $\face{OLLH},\face{OLLL}$ subtract the correction $.5[\lambda-.58574]_+$ of the basic family from $C_D$ before rounding.

Test $\mathbf T_I$ for positivity by \eqref{eq:integer-square} or \eqref{eq:cubic-discriminant} for $I=O,A,Q,D$ ($D$ only in family $\mathrm O$). In $\face{IDFR}$ first subtract $32,550,-230$ at $O,A,Q$, respectively. Thus $230^2<4(32)(550)$ handles \eqref{eq:common}. In family $\mathrm O$ test $B,C$ after subtracting $300,3300,3300,10$ in $\face{OLHH,OLLH,OLLL,OLLF}$, respectively. For example $\mathbf T_Q$ in $\face{PLLH}$ is $(3831,160,-3920,7686)$. Taking $\tau=1$ in \eqref{eq:integer-square} gives $15591^2<4(7686)(8142)$.

\paragraph{The remaining comparisons.}
At $B'$ the side lengths agree with those at $B$, and changing the lifts gives
\[
 T_{B'}-T_B\ge \Delta_2:=
 E\big(P'_1-P'_2+s_1(.202+1.29\lambda)+s_2(.0103+.55\lambda)
       -l_1(c-.5+.87\lambda)\big).
\]
Indeed at $B$ one has $\delta_1>.202$, $\delta_2<-.0103$ at $\lambda=0$. Thereafter use $F\le\sqrt{.75(1-.63^2)}$, $\partial_\lambda\delta_1=g/F$ and $-\partial_\lambda\delta_2=g(.63-.5t)/(F(1-t^2))$. Exchange 2 and 3 for $C'$.

In \eqref{eq:ordinary} retain $\nu,\eta$ and the sharper $k$ where given, and drop the positive part in \eqref{eq:piouter}. For upper bounds use $7.1$ in $D$, $b=.37$ in \eqref{eq:ordinary} and $b=.661$ in \eqref{eq:piouter} throughout, except that I retain the stated piecewise values for
\[
\begin{array}{ll}
 OB,OC & \face{SLLH,PLLH,IDDF,IDFR,IRDF}\\
 AC & \face{CXAC}\\
 OB,OC,AB,AC,OB' & \face{CCXA}.
\end{array}
\]
Since $M_{OB'}$ bounds both $0$ and the original $M_{AB'}$, the condition $T_B\ge M_{OB'}-\Delta_2$ suffices at $B'$.

Put $\mathbf X_I=\mathbf T_I$ for $I=O,A$ if all its entries are nonnegative on every formula interval for that vertex, and $\mathbf X_I=0$ otherwise. Either is a lower bound by the vertex test. For the budgeted families test
\[
 \boxed{\quad
 \mathbf T_B-\max\{0,[P],[M_{OB'}-\Delta_2],
       [M_{OB}]-\mathbf X_O,[M_{AB}]-\mathbf X_A\}\quad}
\]
and similarly for $C$ with $P$ replaced by $Q$ from the edge $BC$. Here $P,Q$ are the affine pieces of the bounds on $BC$, before taking positive parts. The letter $Q$ in this comparison is unrelated to the shape used for $K_A$. These tests give positivity, the endpoint bounds on $BC$ and \eqref{eq:pairtest}. Make two changes.
\begin{itemize}
\item In $\face{CCXA}$ take $U_B=U_C=0$ on $BC$ as required. Omit the last two terms of each maximum and subtract $\max\{0,[M_{IB}],[M_{IC}]\}$ in the vertex test for $I=O,A$.
\item In $\face{SLHH,PLLH,CCBB,CDBB}$ for both $B,C$ and in $\face{CBCA}$ for $B$ alone, omit the term involving $\mathbf X_O$ and test $\mathbf T_B+\mathbf T_O-[M_{OB}]$ or its counterpart at $C$ separately.
\end{itemize}

Form every vector in a comparison on that comparison's interval, restricting $H_I$ before the final rounding. Use maximal intervals on which the terms of each test have a single polynomial formula before taking maxima. Include both limits at jumps. Split both boxed tests in $\face{SLLH}$ also at $.45$. Where the last two letters agree, $B$ covers $C$ by symmetry.

Of the 100 boxed tests, 58 follow just by comparing the smallest entry of $\mathbf T_B$ or $\mathbf T_C$ with the largest charge. For this comparison ignore the credits $\mathbf X_I$ and take the affine charges at both ends, rounded up. For example, at $B$ in $\face{SLLH}$ on $[0,.234]$ the maximum is $(1000,918,918,918)$ and the difference is $(8019,5946,3987,2455)$. The counts use signs first, then $\tau=1$ in \eqref{eq:integer-square}. For the others one may use $\tau=1/3,3/7,1/2,2/3,3/2,2,3,4$ as indicated in the tables.
\[
\begin{array}{l|rrr}
 &\text{signs}&\tau=1&\text{other scales}\\\hline
 O,A,K_A,D&127&35&13\\
 B,C&82&10&14\\
 OB,OC\text{ separately}&2&3&4
\end{array}
\]

\paragraph{Short evaluations.}
Use the $f_0$ lines at $p=c$ in the split family, with the short-side prices. Omit $-.128389g_1$ and replace $d_1$ by $d_1-1.414214g_1$. At $p=.5$ omit the same constant term, set $k=0$ and use instead, in the same units,
\[
 \begin{aligned}
 O&=(0,0,0,0),& A&=(168043,-147604,0,0),\\
 B&=(61172,61172,-191478,0,0),&
 Q&=(122565,-122566,0,0,0).
 \end{aligned}
\]
For $B',C'$ keep the dots of $B,C$ and take the lifts of $A$. Use the original piecewise costs \eqref{eq:ordinary} with their sharper bounds. Evaluate directly in millionths, with neither the interpolation loss nor rounding to $10^{-5}$. The following are strict lower bounds in millionths. The last column bounds the least surplus in \eqref{eq:pairtest}, including $U_O=U_A=0$ in the six cases treated directly on $OA$. Omit the $K_A$ test in those six cases.
\[
\begin{array}{c|rrrr|r}
 p & T_O&T_A&\min_{I\in\{B,C,B',C'\}} T_I &K_A&\text{surplus}\\\hline
 c&63&285&336&3246&396\\
 .5&29&10977&2709&6036&612
\end{array}
\]
Together with the direct edges this proves the assertion for the families with a lift budget.

\subsection{Two demands without a lift budget}\label{sec:basic20}

\begin{proposition}\label{prop:onebasic20}
In family $\mathrm O$, suppose $0\le x_i\le E$ with the stated separations, $q,z\le.5$ and $c\le p\le m(q+z)$. Then $R>0$.
\end{proposition}

Keep $\lambda$ fixed throughout, so $0\le\lambda\le L<.6$. The height bound is needed only at the initial triangle. Write $(x_1,x_2,x_3)=(a,b,b')$ and $w=1-2.2a$. I first reduce to
\begin{equation}\label{eq:basicbox}
 X=(1+a+wb')/2,\qquad Y=(1+a+wb)/2 .
\end{equation}
Then two chords in $b,b'$ leave four edges of the lift cube. One is $OA$. On the others the common lift $a$ is exchanged for an outer lift or removed altogether.

\paragraph{Meeting the demands.}
Use the notation of Lemma~\ref{lem:square} on the larger square. Since $\sin\alpha_i\ge F>.29$, all lift coefficients $P_i+s_i\delta_i$ are positive at the initial dots. By \eqref{eq:pair-lift} one may therefore lower $b$ until $Y=(1+a+wb)/2$ or $b=0$, and likewise for $b'$. If position 1 is $\face F$, change it to $\face L$. This lowers the outer prices, preserves the edge term and lowers the total by $(.4388-.3857a)\delta_1+.0214a>0$, since $\delta_1\ge\gamma_*>.128$.

Suppose $b=0$ and $Y<(1+a)/2$. I show that increasing $Y$ to $(1+a)/2$ lowers the score. With $1\le w_1+s_1a\le1.2288$, $1\le w_2\le1.4388$ and $w_3+s_3b'\ge1$, the negative angular derivative times $F$ is at least
\[
 2(J-B)-.2288(A+B)-.4388[N]_+>\min(.06+.6\lambda,.26).
\]
Indeed replace $[N]_+$ by the positive part of \eqref{eq:Nbound} without its last term, valid even for $\lambda\ge.25$. This lower bound decreases in $X$ since $2B_X\ge.6$. Take $X=.686$, $Y=.63$ in $A,J$ and the larger endpoint value for $B$ on $[.5,.63]$. The result is concave in $\lambda$ and exceeds $.063,.270,.265$ at $0,1/3,.6$.

For the exact edge term $\mathcal E=a_1E_2+b_1E_1$, put $\xi=\lambda g/p$, $h=d/(g+d)$ and $u=p/g-1$. Directly
\begin{equation}\label{eq:basic-first}
 \mathcal E'=\frac{\sqrt2\lambda(a_1\lambda U+b_1V)}
                     {\sqrt{p(1-d^2/g^2)}},\quad
 U=g(2-1.5\lambda-\xi/2)-c-(p-g)h,\quad
 V=1-(\lambda+\xi)/2-uh .
\end{equation}
Here $g\ge.684$, so $|u|<.467$, $|h|\le.186/.74$ and $\xi>.68\lambda$ for $\lambda>0$. Thus $V\le1.12-.84\lambda$. The $g$ derivative of $g(2-1.5\lambda-\xi/2)$ is at least $.59$, while $|(p-g)h|\le.408(1-g)/.74$. Taking $g=1$ therefore gives $U\le1.408-1.919\lambda$. Also \eqref{eq:angles20} gives $F^2/(p(1-d^2/g^2))\le (2-\lambda)g-g^2/2-c\le.908-\lambda$. Hence
\[
 F\mathcal E'\le\lambda(1.408-\lambda)
 \bigl(a_1\lambda(1.408-1.919\lambda)+b_1(1.12-.84\lambda)\bigr)
 <\min(.06+.6\lambda,.26).
\]
For $(a_1,b_1)=(1.961,.092),(0,.591)$ the least degree-four Bernstein coefficients of the last difference on $[0,1/3]$ and $[1/3,.6]$ exceed $(.043,.008)$ and $(.029,.067)$ respectively. These two cases suffice since $\lambda(1.408-1.919\lambda)<.26$ and $1.12-.84\lambda>.61$. This proves the claim. By symmetry in $X,Y$ I reach \eqref{eq:basicbox}.

If position 1 is $\face H$, now change it to $\face L$. At $\lambda=0$, $\alpha_1'>.52$ by the lower corner, and $\partial_\lambda\alpha_1=g/F>0$. Thus $\delta_1>.128+.52a$. Again the edge is unchanged, the outer prices fall, and the decrease at position 1 is at least $(.2142-.3296a)(.128+.52a)-.1076a>0$ by concavity. This leaves $\face{LHH},\face{LLH},\face{LLL},\face{LLF}$ and their reversals of positions 2 and 3.

\paragraph{The two chords.}
Write $T(a,b,b')$ for the score on \eqref{eq:basicbox}. Both partial derivatives of $\alpha_1$ increase in both variables. Thus
\[
 \delta_1\ge\ell:=\left(\delta_1+\tfrac w2(b+b')\alpha_1'\right)
                    \Big|_{X=Y=(1+a)/2}.
\]
Replace just $s_1a\delta_1$ by $s_1a\ell$, giving $\widetilde T\le T$ with equality for $a=0$ or $b=b'=0$.

At fixed $a$ the angular part of $\widetilde T$ is separately concave in $b,b'$. Indeed with $W_i=w_i+s_ix_i$ its second derivative in $b$, times $4F/w^2$, is
\[
 F\Omega''+(W_2-1)(N'+HN)+(W_3-1)F\alpha_3''+4s_2N/w .
\]
This is negative for $N\le0$. Otherwise $\lambda<.25$ and $N\le w(.21-.90\lambda)$ by \eqref{eq:Nbound}. The coefficient $2(B-J)+(W_2-1)N$ of $H$ is negative. Take $H=1/2$, use $B\ge0$, $J\ge.5-\lambda/(1+K)$ and $J/S<.356$ to bound the expression above by
\[
 -.5+1.43\lambda+1.6(.21-.90\lambda)<0,
 \qquad \tfrac12(W_2-1)+4s_2<1.6 .
\]
The same proof works for $Y$ derivatives with constant weights $1,W_2,W_3$ in these ranges, dropping the last derivative term.

Write $r=b/E$, $s=b'/E$. By \eqref{eq:signedmixed} the two chords give a bilinear lower bound for $\widetilde T$ using its four corner values, less
\[
 \varepsilon\bigl(r(1-s)+s(1-r)\bigr),\qquad
 \varepsilon=.022 b_1\lambda .
\]
Indeed $Ew/2\le e$, $2.6e^2/2<.022$, and $r(1-r)+s(1-s)\le r(1-s)+s(1-r)$.

\paragraph{Trading the common lift.}
Let $\theta=.21\lambda$ in $\face{LHL},\face{LLH},\face{LLL}$, and $.01\lambda$ otherwise. I claim
\begin{equation}\label{eq:trade}
 \widetilde T(a,E,0)\ge T(0,E,a)+a\theta,\qquad
 \widetilde T(a,E,E)\ge T(0,E,E).
\end{equation}
The other single lift follows by symmetry. In these comparisons set $n=1,2$ respectively. Removing the common lift lowers the total by $a(P_1+s_1\ell)$. By using the derivatives at $X=Y=.5$, for every $0\le y\le a$ one has
\[
 \ell\ge L_n(y)=.128+
 \bigl(\lambda+(.13n+(1-.286n)y)(.395-\lambda/3)\bigr)/.75 .
\]
Indeed $\partial_\lambda\alpha_1=1/F$ there and $A+B>.395-\lambda/3$.

For $n=1$ the dot $X=(1+a)/2$ is unchanged and $Y$ falls from $.63+.214a$ to $.63$. Here $\mathcal E'\ge0$ by \eqref{eq:basic-first}. Indeed $h\le0$ and $V>0$ since $\xi<.51$, $|h|\le.13/.628$ and $|u|<.467$. The first part $g(2-1.5\lambda-\xi/2)-c$ of $U$ increases in $g$ and decreases in $\lambda$. It exceeds $.019$ at $g=.684,\lambda=.6$ and $.24$ for $\lambda\le K$, covering also the case $u<0$ since $|u|\le K$ then. The added lift costs $a(P_3+s_3\delta_3)$ at $Y=.63$, with $-\delta_3\ge.21+.35\lambda$. At $\lambda=0$ use the upper corner $X=.63$ by $N>.017$ with the indices exchanged. For the slope,
\[
 -\partial_\lambda\alpha_3=\frac{g(X-tY)}{(1-t^2)F}
 \ge\frac{.87(.5-.63K)}{(1-K^2)\sqrt{.75(1-.63^2)}}>.35
\]
by taking $t=K$ and minimizing the numerator in $X$.

For $n=2$ both dots fall from $.63+.214a$ to $.63$. Here $d=0$ and $U>-.024$ by $g\ge.628$. The edge can cost at most $.428a\sqrt2(.6)^2(2.09)(.024)/\sqrt c<.015a$ by \eqref{eq:basic-first}.

It remains to bound the angular cost of these changes of dots. Set $j=w_3-1$, $v_2=w_2+Es_2-1$, $k=v_2+j+Es_3$ and put
\[
\begin{array}{c|ll}
 n&P&\Lambda\\ \hline
 1&P_1-P_3+s_1L_1(y)+s_3(.21+.35\lambda)-\theta&
    2(J-B)+j(C+J)-v_2N\\
 2&P_1+s_1L_2(y)-.015&4(J-B)+k(A-B+2J).
\end{array}
\]
For $n=1$ take $y=a$, $X=(1+y)/2$, $Y=.63+.214y$. The negative angular derivative is $\Lambda/F$, at its largest at this $Y$ by the constant-weight concavity above. For $n=2$ take $X=Y=.63+.214y$, $0\le y\le a$. The negative derivative along the diagonal is again $\Lambda/F$. Hence in both cases it suffices that
\begin{equation}\label{eq:basic-trade-test}
 PF-.214\Lambda\ge0 \qquad (0\le y\le E,\ 0\le\lambda\le.6).
\end{equation}

\emph{One four-corner test.} In $\Lambda$ increase $(j-v_2)C$ to $(j-v_2)/2+.11\lambda[j-v_2]_+$ in the first line since $C=.5+\lambda(Y-X)/(2p)$. Now $\Lambda$ is convex in $y$, since $A,-B,J$ are convex by their linear fractions. The positive affine $P$ increases in $y$, and $F$ is decreasing and concave in $y$. Indeed, with dots denoting $y$ derivatives, $D=p(2-p-2XY)-d^2$ gives
\[
 \ddot D\le-(\dot X+\dot Y)^2
 (2\lambda^2-2.116\lambda+c)-(2-p)\dot d^2<0.
\]
Thus take $y=0,E$. At each end replace $J$ by its upper tangent in $\lambda$ at $.2n$, and $F$ by its lower chord from $0$ to $.6$. This chord decreases since $2(K-XY)<.6g$, so its product with the increasing affine $P$ is concave. Only the four corners remain. The following lower bounds in thousandths are the minima over the four substitutions, rounded down.
\[
\begin{array}{c|rrrrrr}
 &\face{LHH}&\face{LHL}&\face{LLH}&\face{LLL}&\face{LFL}&\face{LLF}\\\hline
 1&36&9&13&7&17&5\\
 2&36&30&30&30&24&24
\end{array}
\]
This proves \eqref{eq:trade}.

\paragraph{Finishing on the cube.}
Write $T_B=T(0,E,0)$, $T_C=T(0,0,E)$, $T_D=T(0,E,E)$. Let $\Delta=.5[\lambda-.58574]_+$ in $\face{LHL},\face{LLH},\face{LLL}$ and zero otherwise. By \eqref{eq:common} and the scalar bounds of Section~\ref{sec:numbers20},
\[
 T(a,0,0)>0,\qquad T_D+\Delta>0,\qquad
 \min(T_B,T_C)>
 \begin{cases}
 .003&\face{LHH},\\
 .033&\face{LHL},\face{LLH},\face{LLL},\\
 .0001&\face{LFL},\face{LLF}.
 \end{cases}
\]
Put $y=a/E$. A chord from $B$ to $D$ and \eqref{eq:trade} give
\[
 \widetilde T(a,E,0)-\varepsilon
 \ge(1-y)(T_B-2\varepsilon)+y(T_D+E\theta-\varepsilon).
\]
Indeed the chord loses at most $\varepsilon y(1-y)$. This is positive, as is its counterpart with $C$. If $\Delta>0$ both exceed $.0166$, since $\varepsilon<.0078$, $\Delta<.00624$ and $E\theta>.26(.21)(.58574)$.

The only possible loss left in the bilinear interpolation is $\Delta rs$ at the double lift. When $rs>0$ both dots in \eqref{eq:basicbox} are still the initial dots. Thus $\lambda\le 2-.829g-c/g$ by the height bound. This concave function has value below $.58574$ and derivative between $0$ and $.254$ at $.74$. Since $1-g=a+.13w(r+s)\ge.13(r+s)$, one has
\[
 \Delta rs\le .5(.254)(.13)(2-r-s)rs
 \le .0166\bigl(r(1-s)+s(1-r)\bigr).
\]
The two single lifts cover this loss, proving the proposition. \hfill$\square$

This completes the proof of Lemma~\ref{lem:faces}.

\section{Hand calculations}\label{sec:methods}
All finite decimals in bounds are rational. This appendix describes how to reproduce the comparisons. A minimum quoted for a list of polynomial coefficients is a lower bound on each entry.
\subsection{Rational bounds for elementary functions}\label{num:round}\label{arithmetic}

A rational bound for a square root is verified by squaring nonnegative endpoints. To enclose an angle one can use its cotangent and the quadrant, or use
\[
 \arctan x=2\arctan\frac{x}{1+\sqrt{1+x^2}},\qquad
 \arctan z=\sum_{i=0}^{n-1}\frac{(-1)^i z^{2i+1}}{2i+1}+\varepsilon,
 \quad |\varepsilon|\le\frac{|z|^{2n+1}}{2n+1}
 \quad (|z|\le1).
\]
Account for the factor two at every halving. For cosine use consecutive Taylor sums once the terms decrease in magnitude.

Take $1.23095941734077$, $3.14159265358979$, $1.41421356237309$ as lower bounds on ${\alpha_0},\pi,\sqrt2$ respectively. Adding $10^{-14}$ to each gives an upper bound. For ${\alpha_0}$ use cosine through degrees 20 and 22 at the upper and lower endpoints, respectively. These follow by the alternating series and the decreasing cosine. For $\pi$ use $16\arctan(1/5)-4\arctan(1/239)$ with the alternating series through 12 and 13 terms for the former arctangent and 4 and 5 for the latter. The identity follows by tangent addition and the range $0<4\arctan(1/5)-\arctan(1/239)<\pi/2$. For $\sqrt2$ just square. Use the unfavorable endpoints in the volume comparisons.

In particular, with $\gamma_*:=2\pi-5\alpha_0$, I use
\[
 0.12838822047<\gamma_*<0.12838822048.
\]

\paragraph{Isolated numerical comparisons.}
For the individual estimates in Sections~\ref{sec:Volume}--\ref{sec:Consequences} one can use the preceding rational bounds throughout. Enclose square roots between consecutive multiples of $10^{-16}$ by squaring. For $\arccos t$ use $\pi/2-\arctan(t/\sqrt{1-t^2})$. Halve until the argument of the arctangent is at most $1/8$ in absolute value and use twenty terms with the displayed error.

\subsection{Polynomial comparisons}\label{app:bernstein}
For a polynomial $P(x)=\sum_{i=0}^n a_i x^i$ on $[0,1]$, set
\[
 b_j=\sum_{i=0}^j a_i\binom ji/\binom ni .
\]
Then $P(x)=\sum_{j=0}^n b_j\binom nj x^j(1-x)^{n-j}$ by the binomial theorem. Thus the least and greatest $b_j$ bound $P$. These are the degree-$n$ Bernstein coefficients, also called entries in the comparison tables. On another interval use an affine change of variable. For two variables apply the rule to each in turn. For example, $P(x)=a+bx+cx^2$ has degree-two entries $a,a+b/2,a+b+c$. One may leave a parameter in the entries and bound those functions separately.

For a subdivision at $u$ in $[0,1]$, replace neighboring entries $b_i,b_{i+1}$ by $(1-u)b_i+ub_{i+1}$ and repeat down to one entry. The left ends of the successive lists and the right ends in reverse order give the two new lists, by the binomial theorem. These operations use rational numbers whenever the initial entries and the interval endpoints do.

\subsection{One coefficient test for both degrees}\label{app:discriminant}
The $641$ final comparisons can all be made by the same formula, without the scale column. Use the coefficients of $P(t)=a+bt+et^2+ft^3+gt^4$ from \eqref{eq:squaresplit}, with $g=0$ for cubics. The two endpoint entries are positive. Put
\[
 h=\max(f,3g/2),\quad k=e-\frac{3(h-f)^2}{8h},\quad
 m=\pos{\min(b,k)},\quad B=b-m,\quad C=k-m .
\]
The test is
\begin{equation}\label{eq:cubic-discriminant}
 \boxed{\qquad (9ah-BC)^2>4(B^2-3aC)(C^2-3Bh).\qquad}
\end{equation}

Indeed $h>0$. To lower $P$ to a cubic $Q=a+Bt+Ct^2+ht^3$, first complete a square and then discard $mt(1+t)$. Explicitly,
\[
 P(t)-Q(t)=mt(1+t)+
 \begin{cases}
  gt^4,&h=f,\\
  gt^2\big(t-(h-f)/(2g)\big)^2,&h>f,
 \end{cases}
\]
since in the second case $h=3g/2$. If $Q$ had a positive root, then all three roots would be real, counting multiplicities. There is a negative root and the two remaining roots have positive product. But for roots $r_1,r_2,r_3$ the left side of \eqref{eq:cubic-discriminant} minus the right is $-3h^4\prod_{i<j}(r_i-r_j)^2$ by expansion. This proves $P(t)\ge Q(t)>0$ for $t\ge0$.

Subtracting $m$ avoids a case distinction. It changes only cubics with both middle entries positive, leaving one zero and the other nonnegative. Here is the arithmetic of \eqref{eq:cubic-discriminant} on all the rows. Write $L,R$ for its two sides.
\[
 \begin{array}{l|rrr}
 &R<0&R>0&\min_{R>0}L/R\ \text{exceeds}\\\hline
 \text{Quartics}&344&7&1.004\\
 \text{Cubics}&242&48&1.010
 \end{array}
\]
For hand calculation one can first omit the $534$ polynomials with nonnegative coefficients. All have $R<0$. Of the other $107$, another $52$ have $R<0$, so only $55$ require comparing two positive numbers. The closest ratio occurs in $\face{CEBA}$ at the switch with $z=.5$, worked out on sheet~S11 of the supplementary file.

\section{Face coefficients}\label{app:verification}
\subsection{Reading a row}\label{app:rows}
For each face type I give the constant $c_T$, three corner tuples and three opposite-edge tuples, in the order specified in Section~\ref{sec:face-rule}. All numerical entries are integers in units of $10^{-4}$. The allowance $a_*$ is added separately. The three letters identify the corners. In order, the five tables use the prefixes $\mathrm O,\mathrm S,\mathrm P,\mathrm I,\mathrm C$. The first family is basic and only the last uses the degree-five estimate \eqref{eq:five-edge-credit}. A permutation carries the opposite edge along with each corner.

\subsection{Complete coefficient tables}\label{app:tables}
In the first four families $g_i=l_i=0$. Here $c_T=0$ with the sole exception $c_{\mathrm I\face{FRR}}=600$ in the stated units. A line gives the corner letter, its entries $w,s,p$ and the entries $a,b,d,e$ of the opposite side. Equal letters on a face with equal entries share a line.

\begin{center}\scriptsize\setlength{\tabcolsep}{3.2pt}
\begin{tabular}[t]{@{}ll|rr|r|rrrr@{}}
\toprule
Face&&$w$&$s$&$p$&$a$&$b$&$d$&$e$\\\midrule
\multicolumn{9}{@{}l}{\textbf{Basic $\mathrm O$}}\\
$\face{HHH}$&$\face{H}$&$12142$&$561$&$5870$&$19608$&$913$&$0$&$0$\\
$\face{HHL}$&$\face{H}$&$12142$&$561$&$5148$&$0$&$5901$&$0$&$0$\\
&$\face{L}$&$10000$&$3857$&$6946$&$19608$&$913$&$0$&$0$\\
$\face{HLL}$&$\face{H}$&$12142$&$561$&$3727$&$5454$&$0$&$0$&$0$\\
&$\face{L}$&$10000$&$3857$&$5746$&$0$&$5901$&$0$&$0$\\
$\face{LLL}$&$\face{L}$&$10000$&$3857$&$4736$&$5454$&$0$&$0$&$0$\\
$\face{FLL}$&$\face{F}$&$14388$&$0$&$4950$&$5454$&$0$&$0$&$0$\\
&$\face{L}$&$10000$&$3857$&$7168$&$20899$&$8$&$0$&$0$\\
\multicolumn{9}{@{}l}{\textbf{Family $\mathrm S$}}\\
$\face{HHH}$&$\face{H}$&$14571$&$1685$&$4079$&$11400$&$4572$&$-2806$&$0$\\
$\face{HHL}$&$\face{H}$&$14571$&$1685$&$7114$&$17139$&$0$&$0$&$0$\\
&$\face{L}$&$10000$&$7335$&$9031$&$11400$&$4572$&$2806$&$0$\\
$\face{HLL}$&$\face{H}$&$14571$&$1685$&$4903$&$364$&$0$&$0$&$0$\\
&$\face{L}$&$10000$&$7335$&$9031$&$17139$&$0$&$0$&$0$\\
$\face{LLL}$&$\face{L}$&$10000$&$7335$&$5383$&$364$&$0$&$0$&$0$\\
$\face{HHM}$&$\face{H}$&$14571$&$1685$&$7000$&$13738$&$0$&$-5466$&$0$\\
&$\face{M}$&$10133$&$5297$&$3916$&$11400$&$4572$&$2806$&$0$\\
$\face{HMX}$&$\face{H}$&$14571$&$1685$&$7365$&$0$&$0$&$0$&$0$\\
&$\face{M}$&$10133$&$5297$&$10686$&$0$&$0$&$0$&$0$\\
&$\face{X}$&$6464$&$7545$&$8619$&$13738$&$0$&$5466$&$0$\\
\bottomrule\end{tabular}\hfill
\begin{tabular}[t]{@{}ll|rr|r|rrrr@{}}
\toprule
Face&&$w$&$s$&$p$&$a$&$b$&$d$&$e$\\\midrule
\multicolumn{9}{@{}l}{\textbf{Family $\mathrm P$}}\\
$\face{HHH}$&$\face{H}$&$14434$&$0$&$5027$&$4043$&$7234$&$-3234$&$0$\\
$\face{HHL}$&$\face{H}$&$14434$&$0$&$6337$&$12227$&$2510$&$0$&$0$\\
&$\face{L}$&$10000$&$3708$&$9814$&$4043$&$7234$&$3234$&$0$\\
$\face{HLL}$&$\face{H}$&$14434$&$0$&$3969$&$0$&$0$&$0$&$0$\\
&$\face{L}$&$10000$&$3708$&$7263$&$12227$&$2510$&$0$&$0$\\
$\face{LLL}$&$\face{L}$&$10000$&$3708$&$4712$&$0$&$0$&$0$&$0$\\
\multicolumn{9}{@{}l}{\textbf{Family $\mathrm I$}}\\
$\face{DDD}$&$\face{D}$&$10000$&$5328$&$4800$&$0$&$0$&$0$&$0$\\
$\face{DDF}$&$\face{D}$&$10000$&$5328$&$7550$&$21788$&$0$&$0$&$0$\\
&$\face{F}$&$14345$&$0$&$3850$&$0$&$0$&$0$&$0$\\
$\face{DFR}$&$\face{D}$&$10000$&$5328$&$7550$&$10496$&$0$&$0$&$0$\\
&$\face{F}$&$14345$&$0$&$6050$&$0$&$0$&$0$&$0$\\
&$\face{R}$&$10000$&$3611$&$9350$&$21788$&$0$&$0$&$0$\\
$\face{FRR}$&$\face{F}$&$14345$&$0$&$6050$&$10306$&$2689$&$-9199$&$1308$\\
&$\face{R}$&$10000$&$3611$&$4750$&$10496$&$0$&$0$&$0$\\
$\face{RRT}$&$\face{R}$&$10000$&$3611$&$6350$&$0$&$0$&$0$&$0$\\
&$\face{T}$&$2986$&$4673$&$8750$&$10306$&$2689$&$9199$&$-1308$\\
\bottomrule\end{tabular}
\end{center}

\noindent\textbf{The split icosahedron.} The only nonzero constant is $c_{\face{ACX}}=36$ in the same units. The prices follow the letters in each face. The last column counts faces in \eqref{eq:High13-F1}.
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}[t]{@{}lrrr@{}}
\toprule
Vertex & $w$ & $s$ & $g$\\\midrule
$A$&11645&0&0\\
$B$&12625&1270&2842\\
$C$&5467&6642&0\\
$D$&16207&3986&3954\\
$E$&15177&6220&3813\\
$X$&1900&7166&0\\
\bottomrule
\end{tabular}\qquad
\begin{tabular}[t]{@{}lrrrr@{}}
\toprule
Face & $p_1$ & $p_2$ & $p_3$ & $N_T$\\\midrule
$ACX$&3379&6418&7565&4\\
$ABC$&7500&5917&6912&4\\
$ABE$&9092&8385&7695&4\\
$BBC$&7334&7334&12486&2\\
$BDE$&9747&7266&7623&4\\
$BBD$&8454&8454&8141&2\\
$DDE$&8408&8408&8564&2\\
\bottomrule
\end{tabular}
\end{center}
Use $a$ on both faces at an edge. Use $d,e,l$ as printed for the first opposite letter and with reversed signs for the second. For $AE,AX,CX,DD$ use $a=13068,10258,0,9466$, respectively, with no transfers. All unlisted coefficients vanish. {\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{c|rrrrrrr}
 \text{edge}&AB&AC&BB&BC&BD&BE&DE\\
 \text{opposites}&CE&XB&CD&BA&BE&AD&BD\\\hline
 a&17847&12511&20265&0&8168&3649&14617\\
 d&4070&5153&4824&1676&1881&2966&1487\\
 e&2453&2085&2440&0&158&180&1571\\
 l&5176&7630&7287&0&0&0&733
\end{array}
\]
}

\section*{Acknowledgments}

I thank Thomas C. Hales for his revision of the arguments, in particular the claims around a critical bond and the common form of the face inequalities.

ChatGPT Astra and Claude Opus were used throughout this research.

I was working on a nearby problem with some colleagues, and had written up a few ideas and set an Astra on simplifying the proofs in its new ``persistent'' reasoning mode. It crashed at some point overnight, but buried in its sandbox was, among other things, an earlier and much uglier version of this proof.
\end{document}